\documentclass[11pt]{article}
\newcommand{\shorttitle}{Kashin decompositions and Walsh masks}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=160mm,top=22mm,bottom=23mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{booktabs,graphicx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,angles,quotes,fit,shapes.geometric}
\usepackage{caption,fancyvrb,fvextra}
\usepackage{titlesec,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{152C41}
\definecolor{Ocean}{HTML}{155698}
\definecolor{Ember}{HTML}{BC4815}
\definecolor{Pine}{HTML}{00756D}
\definecolor{Rose}{HTML}{AB2941}
\definecolor{Mist}{HTML}{E6EEF4}
\definecolor{Slate}{HTML}{496071}
\hypersetup{colorlinks=true,linkcolor=Ocean,urlcolor=Ocean,citecolor=Pine,pdfauthor={Ivan Litvak}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Pine}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .35ex minus .3ex}{.6ex}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{Ocean}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{example}[theorem]{Example}

\setlist{leftmargin=1.5em,topsep=3pt,itemsep=2pt,parsep=2pt}
\newcommand{\paperhead}[1]{\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}
\vspace{3pt}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}Independent researcher}\par
\vspace{2pt}\textcolor{Pine}{\rule{\linewidth}{1.1pt}}\par\vspace{2pt}}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Pine}#1}}
\newcommand{\leanlabel}[1]{\par\smallskip{\sffamily\small\bfseries\color{Ocean}Lean 4\enspace\textbar\enspace #1}\par\nobreak}
\fvset{fontsize=\small,frame=leftline,framerule=1.2pt,rulecolor=\color{Ocean},framesep=5pt,xleftmargin=6pt,tabsize=2,formatcom=\color{Ink}}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
guide/.style={draw=Slate!45,thin},flow/.style={->,draw=Pine,line width=1.1pt},
tag/.style={font=\sffamily\bfseries\footnotesize,text=Slate}}
\newcommand{\src}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1} (#2)}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2A05}{\ensuremath{\sqcap}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\sqcup}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{27EA}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27EB}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{03B6}{\ensuremath{\zeta}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{03C6}{\ensuremath{\varphi}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^{-}}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{^{1}}}
\DeclareUnicodeCharacter{2119}{\ensuremath{\mathbb{P}}}
\DeclareUnicodeCharacter{1D53C}{\ensuremath{\mathbb{E}}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\usepackage{needspace}
\newenvironment{plate}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\smallskip}
\AtBeginEnvironment{Verbatim}{\needspace{5\baselineskip}}
\fvset{samepage=true}
\DeclareUnicodeCharacter{1DA0}{\textsuperscript{f}}
\DeclareUnicodeCharacter{03B8}{\ensuremath{\theta}}
\hypersetup{pdftitle={How fast do Kashin sign steps converge, and what can edits to a Walsh mask change?}}
\begin{document}
\paperhead{How fast do Kashin sign steps converge,\\and what can edits to a Walsh mask change?}
\key{Abstract.} A vector is written as the sum of two vectors with small coordinates in different orthonormal bases. How much can we improve a random pair by editing it? For a Walsh sign mask of length $n=2^d$, the squared uniform Kashin constant has order $d\log d$ with high probability. We show that even the best $O(n/d)$ changes, chosen after seeing the mask, preserve this order. With at most $h$ changes the largest possible squared constant has order $d\log d+h$, simultaneously for all $h$. We count affine flats that survive deletions by truncating inclusion--exclusion at a specified rank. For general pairs we also determine the sharp leading decay rate of repeated $AABB$ sign steps. The factors cost at most three times the uniform benchmark on the unit ball, yet their ratio to the optimum for one input is unbounded.

{\small\color{Slate}Ivan Litvak posed the research task and provided resources. Codex (GPT-6.3 Astra, Persistent and Light) developed the arguments, checked sources, formalized the results in Lean, and prepared the text and figures. Ten recorded Light proof tasks used 180,684 uncached input and 80,999 output tokens in about 2,830 summed agent-seconds, including parallel work. Full article totals are unavailable. No human mathematical review has taken place.\par}

\section{Can one changed sign remove a slow input?}
Choose eight frequencies that form a three-dimensional binary subspace
in a Walsh transform of length $64$. Give them all a plus sign.
All other signs are free. Placing this diagonal sign matrix
between the Walsh transform and its inverse gives an orthogonal change of basis $P$
that fixes every signal supported in frequency on these eight points.

On eight of the $64$ sites set the input to $7$, and on the rest to $1$.
Use the sites where the eight waves agree. Both these levels and the
coordinate signs depend only on those frequencies, as shown in
Lemma~\ref{lem:walsh-tone}. A sign step subtracts the mean absolute
coordinate, here $7/4$, times each coordinate sign. It does the same
in either basis. The result is $3/4$ times the profile with levels
$7,-1$. At the next step the background turns positive again.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {0/{eight plus signs},5.1/{after one edit}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (1.52,1.71) {\lab};
 \foreach \row in {0,1}{\foreach \i in {0,...,3}{
   \pgfmathsetmacro{\a}{.35+.78*\i}
   \pgfmathsetmacro{\b}{.31+.72*\row}
   \draw[Ocean,fill=Ocean!8] (\a,\b) circle[radius=.267];
   \node[Ocean] at (\a,\b) {$+$};}}
 \end{scope}}
\draw[Ember,fill=Ember!12,thick] (6.23,.31) ++(-.27,-.27) rectangle ++(.54,.54);
\node[Ember] at (6.23,.31) {$-$};
\draw[Pine,line width=1.4pt,rounded corners=3pt] (5.09,.68) rectangle (8.17,1.38);
\draw[flow] (3.35,.68)--(4.81,.68);
\node[Slate,font=\scriptsize] at (1.54,-.32) {rows fix the third bit};
\node[Pine,font=\scriptsize] at (6.64,-.32) {an intact affine plane};
\draw[guide] (9,-.42)--(9,1.88);
\node[tag] at (11.71,1.71) {one step before the edit};
\node[Ocean,anchor=east] at (10.68,1.03) {peak $7$};
\node[Slate,anchor=east] at (10.68,.29) {rest $1$};
\foreach \y in {1.03,.29}{\draw[flow] (10.79,\y)--(12.02,\y);}
\node[Ocean,anchor=west] at (12.11,1.03) {$\frac34\cdot7$};
\node[Ember,anchor=west] at (12.11,.29) {$\frac34\cdot(-1)$};
\end{tikzpicture}
\captionof{figure}{One edit destroys the all-plus cube. Its other half is still
a plane of four plus signs. It supplies another slow input, now with norm
ratio $1/2$ per step. For a translated plane the two profiles acquire a common
pattern of signs.}
\label{fig:first-cube}
\end{plate}

A single flat gives little protection. We will need enough overlapping
flats that a small set of edits cannot meet them all. Before we count
them, we specify the cost they obstruct.

\clearpage
\section{Two ways to measure the effect of an edit}\label{sec:results}
For an orthogonal $P$ of order $n$ let $K_*(P)$ be the least $K$ for
which \emph{every} unit vector $x$ has a decomposition
\[
 x=u+Pv,\qquad
 \max(\|u\|_\infty,\|v\|_\infty)\le K/\sqrt n .
\]
One sign mask $\sigma$ defines $P_\sigma=F^{\mathsf T}\operatorname{diag}(\sigma)F$,
where $F$ is the normalized binary Walsh transform.
Draw the $n=2^d$ signs independently and fairly, or draw uniformly
among masks with exactly $n/2$ plus signs. After the draw,
$\mathcal B_h(\sigma)$ consists of all masks differing from $\sigma$
in at most $h$ positions. We impose no balance condition on the edited mask.

\begin{theorem}[Best and worst edits]\label{thm:edits}
Let $r=\lfloor(\log_2 d)/4\rfloor\ge10$, and set
\[
 C_h=(d+3)\log(d+3)+h,\qquad
 L_h=\max\left\{d,\min\left\{\left\lfloor\frac{rd}{64}\right\rfloor,
       \left\lfloor\frac{rn}{64(h+1)}\right\rfloor\right\}\right\}.
\]
With $\log$ denoting the natural logarithm, the following bounds hold
simultaneously for all integers $0\le h\le n$ with probability at least
\mbox{$1-4(6r+1)2^{-2^r}-2^{-d-3}$}.
\begin{align}
 \frac{L_h}{16}
 &<\min_{\zeta\in\mathcal B_h(\sigma)} K_*(P_\zeta)^2
 \le 2^{21} C_0, \label{eq:best}\\
 \frac{rd+h}{2048}
 &<\max_{\zeta\in\mathcal B_h(\sigma)} K_*(P_\zeta)^2
 \le 2^{21} C_h .\label{eq:worst}
\end{align}
\end{theorem}

\leanlabel{Kashin/EditMax.lean \quad Taking the extrema inside one mask event}
\begin{Verbatim}[fontsize=\footnotesize]
theorem Resilient.extrema (hs : Resilient d r σ) (hh : h ≤ 2^d) :
    let f := fun ζ => (Kstar (A X) (B ζ))^2
    ((lowerScale d r h:ℝ)/16 < (editBall σ h).inf' (editBall_nonempty σ h) f ∧
      (editBall σ h).inf' (editBall_nonempty σ h) f ≤ 2097152 * cost d 0) ∧
    (((r:ℝ)*d+h)/2048 < (editBall σ h).sup' (editBall_nonempty σ h) f ∧
      (editBall σ h).sup' (editBall_nonempty σ h) f ≤ 2097152 * cost d h) := by
\end{Verbatim}
The operations \texttt{inf'} and \texttt{sup'} take the minimum and maximum
of a nonempty finite set. The event \texttt{Resilient} supplies a hard
input as well as a uniform upper bound. Section~\ref{sec:resilience}
proves the theorem and gives its probability statements in Lean.

Write $s_0=d\log d$. The maximum has order $s_0+h$.
Even the minimum stays of order $s_0$ for $h=O(n/d)$.
For $h=O(s_0)$ the two bounds hold at order $s_0$ for \emph{every}
edited mask. These are asymptotic statements as $d\to\infty$.
The explicit constants serve to compare the proofs and their formal
statements. The hypothesis $r\ge10$ makes the finite version
unsuitable for numerical prediction in small dimensions.

The two directions of the proof address different choices. To control
the maximum we encode any unusually concentrated input by recording
the corrections to a predictor. To bound the minimum we find a flat
left untouched by \emph{arbitrary} deletions. A flat also forces slow
convergence in either basis. We first develop the underlying geometry
and determine the sharp asymptotic rate for the prescribed order of
sign steps in Theorem~\ref{thm:sharp-rate}.
\section{How large must the two factors be?}\label{sec:greedy}
Fix $n\ge1$ and a real orthogonal matrix $P$ of order $n$. We use the Euclidean
norm unless a subscript says otherwise. We seek two factors whose coordinates can all be kept small. At each stage write
\[
 x=u+Pv+r,\qquad M=\sqrt n\max\{\|u\|_\infty,\|v\|_\infty\}.
\]
Initially $u=v=0$ and the residual $r$ equals $x$. For an exact representation
the smallest possible amplitude and its uniform counterpart are
\[
 T(x)=\sqrt n\min_{u+Pv=x}\max\{\|u\|_\infty,\|v\|_\infty\},
 \qquad K_*=\sup_{\|x\|\le1}T(x).
\]
The minimum exists by compactness after restricting to amplitudes no larger
than that of $(x,0)$. To test which inputs fit a given amplitude, project
the two cubes onto a line, where their widths simply add. Put $Q=[-1/\sqrt n,1/\sqrt n]^n$ and define
\[
 f(z)=\frac{\|z\|_1}{\sqrt n},\qquad
 g(z)=\frac{\|P^{\mathsf T}z\|_1}{\sqrt n},\qquad
 \Phi(z)=f(z)+g(z).
\]
\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(1.45,0)}]
\draw[Ocean,very thick,fill=Ocean!8] (-.707,-.707) rectangle (.707,.707);
\draw[guide] (.707,-1.05)--(.707,1.05);
\draw[->,Ocean,thick] (0,0)--(.707,0);
\node[Ocean,below] at (0,-.84) {$Q$};
\end{scope}
\node at (3.15,0) {\Large $+$};
\begin{scope}[shift={(4.95,0)}]
\draw[Ember,very thick,fill=Ember!8] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\draw[guide] (1,-1.05)--(1,1.05);
\draw[->,Ember,thick] (0,0)--(1,0);
\node[Ember,below] at (0,-1.02) {$PQ$};
\end{scope}
\draw[flow] (6.55,0)--(7.55,0);
\begin{scope}[shift={(10.05,0)}]
\draw[Ink,thick,fill=Mist!55] (1.707,.707)--(.707,1.707)--(-.707,1.707)--
 (-1.707,.707)--(-1.707,-.707)--(-.707,-1.707)--(.707,-1.707)--(1.707,-.707)--cycle;
\draw[Pine,dashed,thick] (0,0) circle (1.707);
\draw[Ocean,line width=1.7pt] (0,0)--(.707,0);
\draw[Ember,line width=1.7pt,->] (.707,0)--(1.707,0);
\draw[guide] (1.707,-1.5)--(1.707,1.5);
\node[above,Pine] at (.6,.06) {$\tau$};
\draw[->,Slate] (1.707,0)--(2.7,0) node[right] {$z=e_1$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{For a $45^\circ$ rotation in the plane the horizontal support
distances $1/\sqrt2$ and $1$ add. The sum is a regular octagon. The dashed
disk touches its sides, so the least support distance is $1+1/\sqrt2$.}
\label{fig:sum-cubes}
\end{plate}
\begin{proposition}[Two-cube duality]\label{prop:dual}
For $K\ge0$, every input of norm at most one admits an exact decomposition with $M\le K$
if and only if $\|z\|\le K\Phi(z)$ for all $z$. Consequently
\[
 T(x)=\sup_{z\ne0}\frac{|\langle x,z\rangle|}{\Phi(z)},\qquad
 K_*=\frac1\tau,\qquad \tau=\min_{\|z\|=1}\Phi(z).
\]
\end{proposition}
\begin{proof}
The set of feasible inputs is the compact convex sum $K(Q+PQ)$.
Its support in direction $z$ equals $K\Phi(z)$ by choosing the coordinate
signs of $z$ and $P^{\mathsf T}z$ independently. A point outside is strictly
separated by some linear functional. Thus membership is equivalent to
$|\langle x,z\rangle|\le K\Phi(z)$ for every $z$, by symmetry. Maximizing
the numerator over the unit ball gives $\|z\|$. The sphere is compact
and $\Phi$ is continuous and positive there, so the bound is attained.
\end{proof}
The support argument is the cube projection principle of
\href{https://arxiv.org/pdf/math/0611343\#page=3}{Lyubarskii and Vershynin,
Observation 2.3}. For the pointwise dual formula see also
\href{https://www.csl.cornell.edu/~studer/papers/14TIT-linf-submitted.pdf\#page=11}{Studer et al.,
Theorem 4}, with $p=\infty$ and zero tolerance. Here the synthesis matrix
is $[I\ P]$ and each cube has coordinate radius $1/\sqrt n$.
\leanlabel{Kashin/Dual.lean \quad The endpoint is included}
\begin{Verbatim}
theorem duality (A B : BasisMap n E) (hK : 0 ≤ K) :
    Decomposes A B K ↔ ∀ z, ‖z‖ ≤ K * (mass A z + mass B z) := by
\end{Verbatim}

\clearpage
\subsection{Which distance does a sign step remove?}\label{sec:sign-pair}
The coordinate maps in the preceding Lean declaration are $A=I$ and $B=P^{\mathsf T}$ in our notation.
Lean stores the second summand in ambient coordinates, so its $B$-coordinates
are $v$. An orthogonal change of ambient coordinates gives the general pair.

For a current residual $x$, an $A$ step selects $d=\operatorname{sign}(x)/\sqrt n$
and subtracts $a d$, where $a=\langle x,d\rangle=f(x)$. Add the same vector
to $u$. A $B$ step selects $P\operatorname{sign}(P^{\mathsf T}x)/\sqrt n$
and uses $g(x)$, accumulating the removed vector in $v$ after applying
$P^{\mathsf T}$. Either sign is allowed at a zero. In particular $\|d\|=1$
even at a tie. The new residual $y=x-ad$ is perpendicular to $d$, hence
$\|x\|^2-\|y\|^2=a^2$.

\begin{plate}
\begin{tikzpicture}[x=.88cm,y=.88cm]
\draw[guide,->] (-.35,0)--(4.2,0);
\draw[guide,->] (0,-1.45)--(0,1.52);
\draw[Ocean,thick,->] (0,0)--(3,1) node[above right] {$x=(3,1)$};
\draw[Pine,very thick,->] (0,0)--(1,-1) node[below right] {$y=(1,-1)$};
\draw[Ocean,thick,dashed,->] (1,-1)--(3,1) node[midway,below right] {$ad=(2,2)$};
\draw[Slate] (.83,-.83)--(1,-.66)--(1.17,-.83);
\draw[flow] (5,0)--(6.6,0) node[midway,above] {$P^{\mathsf T}$};
\begin{scope}[shift={(9.1,.58)}]
\draw[guide,->] (-1.95,0)--(2.45,0);
\draw[guide,->] (0,-2.18)--(0,.72);
\draw[Pine,very thick,->] (0,0)--(0,-1.414) node[below left] {$P^{\mathsf T}y$};
\draw[Ember,very thick,->] (0,0)--(.707,-.707) node[right] {$d_+$};
\draw[Ember,very thick,dashed,->] (0,0)--(-.707,-.707) node[left] {$d_-$};
\draw[guide,dashed] (-.707,-.707)--(0,-1.414)--(.707,-.707);
\node[anchor=west,align=left] at (2.65,-.55) {$b=1$\\either way};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Use the same rotation as in Figure~\ref{fig:sum-cubes}.
The first projection removes $a^2=8$. The second sees $(0,-\sqrt2)$.
The solid and dashed choices both remove $b^2=1$, leaving squared norm $1$.}
\label{fig:projection-step}
\end{plate}
Define
\[
 \mu=\min_{\|z\|=1}\max\{f(z),g(z)\},\qquad \alpha_*=\mu^2 .
\]
Thus $\mu\le\tau\le2\mu$, by comparing maximum and sum pointwise
and then minimizing. These inequalities need not be equalities.
In Figure~\ref{fig:sum-cubes} the two sets of vertices together have one
unit atom every $45^\circ$. The worst direction lies halfway between
two atoms, giving $\mu=\cos(\pi/8)$ and $\tau=1+1/\sqrt2<2\mu$. If we can choose the better cube at every step,
we remove at least $\alpha_*$ of the squared norm. With a prescribed order
the two observations occur at different residuals.

\begin{theorem}[A mixed pair]\label{thm:mixed}
For either order $AB$ or $BA$, let $a,b$ be the two step lengths and $r$
the final residual from input $x$. Then
\[
 \|x\|^2-\|r\|^2=a^2+b^2\ \ge\
 \max\{4\mu^2/5,\ \tau^2/5\}\,\|x\|^2 .
\]
\end{theorem}

The weaker mixed-pair loss $\alpha_*/2$ already follows from
\cite[Theorem 17, (68), Example 24(d)]{krz}. Associate to each atom $d$
the hyperplane $d^\perp$. The remotest hyperplane in the prescribed group
gives exactly our projection. The common intersection is $\{0\}$ and
$\|x\|\le\mu^{-1}\max_d|\langle x,d\rangle|$, so the linear regularity
constant is $1/\mu$. With unit relaxation, a single selected projector
and two groups covered in two steps, (68) gives the stated loss. One may
start such a two-step argument at any mixed pair.

\clearpage
\subsection{Where can both correlations be small?}
\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Interchange the cubes if necessary so that $a=f(x)$, $y=x-ad$ and $b=g(y)$.
Both support functions are maxima of absolute inner products with unit
vectors, hence are $1$-Lipschitz. This gives
\[
 \tau\|x\|\le f(x)+g(x)\le 2a+b\le\sqrt{5(a^2+b^2)}.
\]
To use $\mu$, we need a direction where \emph{both} correlations are
controlled. Normalize $\|x\|=1$ by homogeneity. The cases $x=0$ or $y=0$
are immediate since $\mu\le1$. Put
\[
 \theta=\arcsin a,\qquad \varphi=\arcsin(b/\|y\|),\qquad
 \lambda=\arcsin\mu.
\]
The angle from $x$ to $y/\|y\|$ equals $\theta$ because
$\langle x,y\rangle=\|y\|^2$ and $\|y\|=\cos\theta$.
On the unit sphere $\arcsin|\langle z,d\rangle|$ is the angular distance
to the equator $d^\perp$. Thus it changes by at most the angle travelled.
Taking maxima gives the same bound for $\arcsin f$ and $\arcsin g$.
In dimension one the first step already gives $y=0$.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\endx/\height/\cross/\tagtext in
 {0/4/2.6/2.5/{Interior intersection},7.45/4/3/5.5/{Endpoint minimum}}{
\begin{scope}[shift={(\dx,0)}]
\node[tag,anchor=west] at (-.22,3.42) {\tagtext};
\draw[guide,->] (-.18,0)--(4.76,0) node[right] {$t$};
\draw[guide,->] (0,-.12)--(0,3.15);
\draw[guide,dashed] (4,0)--(4,3.04);
\node[below] at (0,0) {$0$};
\node[below] at (4,0) {$\theta$};
\end{scope}}
\draw[Ocean,thick] (0,1.2)--(4,2.4) node[right] {$\theta+t$};
\draw[Ember,dashed,very thick] (0,2.7)--(4,1.5) node[right] {$\varphi+\theta-t$};
\draw[Pine,thick,dotted] (0,1.95)--(2.5,1.95)--(2.5,0);
\fill[Pine] (2.5,1.95) circle(2.5pt);
\node[below] at (2.5,0) {$\varphi/2$};
\node[left,Pine] at (0,1.95) {$\lambda\le$};
\begin{scope}[shift={(7.45,0)}]
\draw[Ocean,thick] (0,.8)--(4,1.6) node[right] {$2\theta$};
\draw[Ember,dashed,very thick] (0,3)--(4,2.2) node[right] {$\varphi$};
\draw[Pine,thick,dotted] (0,2.2)--(4,2.2)--(4,0);
\fill[Pine] (4,2.2) circle(2.5pt);
\node[left,Pine] at (0,2.2) {$\lambda\le$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Along the arc the solid and dashed lines bound the two
angular correlations from above. Their larger value always dominates
$\lambda$. Minimize that larger value on the available interval. On the
right the crossing lies beyond the endpoint.}
\label{fig:angular-pair}
\end{plate}
After moving an angle $t\in[0,\theta]$ along the arc we have
$\lambda\le\max\{\theta+t,\varphi+\theta-t\}$. If $\varphi>2\theta$,
take $t=\theta$. Then $\lambda\le\varphi$ and
$\|r\|=\cos\theta\cos\varphi\le\cos\lambda$. This already gives loss
at least $\mu^2$.

Otherwise set $u=\varphi/2\le\theta$ and take $t=u$. If $\lambda\le\theta$,
the first step suffices. In the remaining case write $v=\lambda-\theta$,
so $0<v\le u\le\pi/4$. Since $\sin(2v)\le\sin\varphi$,
\[
 \mu=a\cos v+\cos\theta\,\frac{\sin(2v)}{2\cos v}
 \le a\cos v+\frac{b}{2\cos v}
 \le \sqrt{a^2+b^2}\sqrt{\cos^2v+\frac1{4\cos^2v}}.
\]
The last factor is at most $\sqrt5/2$ by convexity of $w+1/(4w)$ on
$[1/2,1]$. This proves the other bound.
\end{proof}
\leanlabel{Kashin/StepPair.lean \quad The angular estimate in squared form}
\begin{Verbatim}
theorem pair_mu (hm : MaxRadius f g μ) (hp : 0 ≤ μ)
    (h : Step f x y a) (j : Step g y r b) :
    4 * μ^2 * ‖x‖^2 ≤ 5 * (‖x‖^2 - ‖r‖^2) := by
\end{Verbatim}
Here \texttt{MaxRadius} accepts any certified lower bound on $\mu$.
Lean works in the plane of the first projection with
$\tan(\varphi/2)=b/(\|y\|+\|r\|)$ when the denominator is positive.
It tests the endpoint when $\|y\|\tan(\varphi/2)\ge a$.

\clearpage
\subsection{Two steps in the same cube}
In $(AABB)^k$ with $k\ge1$, grouping positions $2,3$ then $4,5$ and so on gives $2k-1$
disjoint mixed pairs. The unused end steps cannot increase the norm.
\begin{plate}
\begin{tikzpicture}[x=1.09cm,y=1cm]
\foreach \i in {1,...,12}{
\node[above,Slate,font=\sffamily\scriptsize] at (\i,.42) {\i};}
\foreach \i in {1,2,5,6,9,10}{
\node[draw=Ocean,fill=Ocean!8,text=Ocean,minimum size=7mm] at (\i,0) {$A$};}
\foreach \i in {3,4,7,8,11,12}{
\node[draw=Ember,fill=Ember!7,text=Ember,circle,minimum size=7mm] at (\i,0) {$B$};}
\foreach \i in {2,4,6,8,10}{
\draw[Pine,thick,decorate,decoration={brace,mirror,amplitude=4pt}]
 (\i-.35,-.46)--(\i+1.35,-.46);}
\node[Pine] at (6.5,-1.14) {five disjoint mixed pairs};
\end{tikzpicture}
\captionof{figure}{Three blocks provide five applications of
Theorem~\ref{thm:mixed}. A brace can cross a block boundary.
The first and last steps do not enter the estimate.}\label{fig:mixed-windows}
\end{plate}
In particular, each pair contracts squared norm by a factor at most
$1-4\mu^2/5$. Thus after $k\ge1$ blocks it is at most
$(1-4\mu^2/5)^{2k-1}\|x\|^2$.
To estimate a whole block directly in terms of $\tau$, we need to know how
much correlation with the first cube remains after $AA$.

\begin{lemma}[Two successive centerings]\label{lem:two-centerings}
In one basis let $a,b,c$ be the masses before, between and after two steps.
Then $0\le b\le2a$. For $a>0$,
\[
 c\le a\psi(b/a),\qquad
 \psi(t)=\begin{cases}2t-t^2&0\le t\le1,\\ t&1\le t\le2.\end{cases}
 \qquad 5c^2\le4(a^2+b^2).
\]
The square bound also holds if $a=0$.
\end{lemma}
\begin{proof}
Choose a coordinate uniformly. Its scaled magnitude $X=\sqrt n\,|x_i|$
has mean $a$. The step subtracts $a$ in its sign, giving $Y=|X-a|$
with mean $b$. Thus $b\le2a$ and $c=\mathbb E|Y-b|$. For $a=0$ all vanish.
To bound $c$, the identity
\[
 c=2b-2\mathbb E\min(Y,b)
\]
shows what is missing from the triangle inequality. The portion
$H=(a-X)_+$ satisfies $H\le Y$, $H\le a$ and $\mathbb E H=b/2$,
since $X-a$ has zero mean. Hence
$\min(Y,b)\ge H\min(1,b/a)$ and $c\le2b-b\min(1,b/a)$.
For $b\ge a$, use $c\le b\le2a$. For $b\le a$, use $c\le a$ and
$c\le2b$, so $5c^2=4c^2+c^2\le4a^2+4b^2$.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=1cm,y=.54cm]
\foreach \dx/\a/\b/\c/\d/\m/\titletext/\labeltext in
 {0/0/1/2/5/2/{$X$}/{$a=2$},5.3/2/1/0/3/1.5/{$Y=|X-a|$}/{$b=3/2$},
 10.6/.5/.5/1.5/1.5/1/{$|Y-b|$}/{$c=1$}}{
\begin{scope}[shift={(\dx,0)}]
\node[anchor=west,tag] at (-.15,5.95) {\titletext};
\draw[guide] (-.1,0)--(3.5,0);
\foreach \j/\val in {0/\a,1/\b,2/\c,3/\d}{
\draw[fill=Ocean!18,draw=Ocean,thick] (.82*\j+.1,0) rectangle (.82*\j+.61,\val);
\node[below,Ocean] at (.82*\j+.35,0) {\footnotesize $\val$};}
\draw[Ember,dashed,thick] (-.12,\m)--(3.2,\m);
\node[anchor=west,Ember,fill=white,inner sep=1pt] at (3.16,\m) {\labeltext};
\end{scope}}
\draw[flow] (3.4,4.2)--(5.05,4.2);
\draw[flow] (8.7,4.2)--(10.35,4.2);
\end{tikzpicture}
\captionof{figure}{Two steps on $x=(0,1/2,1,5/2)$. Each new bar is the
distance to the previous dashed mean. Either sign on a zero produces
the same heights. Here $H=(2,1,0,0)$ has mean $3/4=b/2$.}
\label{fig:two-centerings}
\end{plate}

\clearpage
\subsection{From the middle of a block to its total loss}
\begin{theorem}[One $AABB$ block]\label{thm:four-steps}
Let $a,b,c,d$ be the lengths in order, $y$ the residual after $AA$ and $r$
the final residual. With $E=a^2+b^2+c^2+d^2$,
\[
 \tau\|y\|\le \frac{2}{\sqrt5}\sqrt{a^2+b^2}+c,\qquad
 E=\|x\|^2-\|r\|^2\ge\frac{5\tau^2}{9+5\tau^2}\|x\|^2 .
\]
\end{theorem}
\begin{proof}
At $y$ the two cubes are measured on the same vector. The first has
$f(y)\le2\sqrt{a^2+b^2}/\sqrt5$ by Lemma~\ref{lem:two-centerings}.
The second has $g(y)=c$ by the choice of the next atom. Add the bounds
and apply Cauchy--Schwarz with coefficients $(2/\sqrt5,1)$ to obtain
\[
 \tau^2(\|x\|^2-E)=\tau^2\|r\|^2\le \tau^2\|y\|^2
 \le \frac95(a^2+b^2+c^2)\le\frac95 E .
\]
Solving for $E$ gives the claim. The energy identity follows by summing
the four one-step identities.
\end{proof}
\leanlabel{Kashin/StepBlock.lean \quad The same bound after clearing denominators}
\begin{Verbatim}
theorem block_tau (ht : SumRadius (cube A) (cube B) τ) (hp : 0 ≤ τ)
    (h : SignStep A x y a) (j : SignStep A y z b)
    (k : SignStep B z w c) (l : SignStep B w r d) :
    5 * τ^2 * ‖x‖^2 ≤ (9 + 5 * τ^2) * (‖x‖^2 - ‖r‖^2) := by
\end{Verbatim}
Here \texttt{SignStep} enforces both flat magnitude $1/\sqrt n$ and
coordinatewise agreement with a nonzero input sign. The identity
$\sqrt n\,|y_i|=|\sqrt n\,|x_i|-a|$ in the chosen basis still holds at
a zero. Thus the bar transformation in Figure~\ref{fig:two-centerings}
exactly describes every allowed update.

The middle residual $y$ of the theorem is \texttt{z} in the declaration.
After $k$ blocks, the squared residual is at most
$(9/(9+5\tau^2))^k\|x\|^2$. The size of the computed factors requires a
separate estimate. Energy controls squares of step lengths, whereas one
coordinate can accumulate their absolute sum.

\subsection{How much can one factor accumulate?}
\begin{theorem}[Amplitude of every prefix]\label{thm:amplitude}
Start with $x$ and use any finite prefix of $AABB\,AABB\cdots$.
For each cube separately, the sum of the lengths of its steps is at most
$3\|x\|/\tau$. In particular the computed factors satisfy
\[
 M\le 3K_*\|x\|.
\]
\end{theorem}
\leanlabel{Kashin/StepAmplitude.lean \quad Coordinate bounds for different indices}
\begin{Verbatim}
theorem amplitude (h : Prefix A B x u v r s t) (hp : 0 < τ)
    (ht : SumRadius (cube A) (cube B) τ) (i j : Fin n) :
    scale n * max |A u i| |B v j| ≤ 3*‖x‖/τ := by
\end{Verbatim}
Here \texttt{scale n} is $\sqrt n$, and \texttt{s,t} are the two sums of
lengths bounded by \texttt{Prefix.lengths}. The theorem uses the uniform
optimum $K_*$. A comparison with $T(x)$ for the particular input would
be a different assertion.

\clearpage
\begin{proof}
Fix the factor to be bounded. A pass consists of two consecutive steps
in the same cube. Write $I=1$ on passes of the chosen factor and $I=0$
on the others. Complete an unfinished pass, which only increases its cost.
Use $a,b,c$ as in Lemma~\ref{lem:two-centerings}, and let $R,S$ be the
norms at entry and exit. Thus $R^2-S^2=a^2+b^2$. At any junction, the
old exit mass $c_{\rm prev}$ and the new entry mass $a$ satisfy
$\tau R\le c_{\rm prev}+a$. This is the information lost if each pass
is estimated in isolation.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\colorname/\name/\cost in {0/Ember/{$BB$}/{$0$},5/Ocean/{$AA$}/{$2\tau(a+b)$},10/Ember/{$BB$}/{$0$}}{
\begin{scope}[shift={(\x,0)}]
\draw[\colorname,thick,fill=\colorname!7,rounded corners=2pt] (0,0) rectangle (3.4,1.25);
\node[\colorname] at (1.7,.92) {\name};
\node at (1.7,.38) {\cost};
\end{scope}}
\draw[flow] (3.4,.62)--(5,.62);
\draw[flow] (8.4,.62)--(10,.62);
\node[above,Pine] at (4.2,1.25) {$UR+2\tau c_{\rm prev}$};
\node[above,Pine] at (9.2,1.25) {$US+\tfrac12\tau c$};
\draw[Pine,dashed] (4.2,1.27)--(4.2,-.1) node[below] {$R$};
\draw[Pine,dashed] (9.2,1.27)--(9.2,-.1) node[below] {$S$};
\end{tikzpicture}
\captionof{figure}{Bounding the first factor. Only the blue pass adds to
its length. Each junction carries the same potential on both sides, so
every internal term cancels when the inequalities are summed.}
\label{fig:pass-potential}
\end{plate}
For now suppose $\tau\le3/2$. We seek a potential that decreases by at
least $2I\tau(a+b)$ on each pass and starts at $6\|x\|$. Use a common coefficient $U$ for the residual norm, and weights $h=h_I$
and $h'=h_{1-I}$ for the incoming and outgoing masses. The inequality
we want for a pass after the first is
\begin{equation}\label{eq:pass-potential}
 2I\tau(a+b)+US+h'\tau c \le UR+h\tau c_{\rm prev}.
\end{equation}
The term $h\tau c_{\rm prev}$ is useful precisely when the entry mass is
small. Substituting $c_{\rm prev}\ge\tau R-a$ reduces the problem to a
bound in the two variables $a,b$.
Set $T=\tau^2$ for this proof only. We will use
\[
 h_1=2,\quad h_0=\tfrac12,\qquad U=6-\tfrac{13}{12}T.
\]
The following two tests explain the choice. On an ordinary pass it
suffices to have
\begin{equation}\label{eq:local-pass}
 2I(a+b)+ha+h'c\le m\sqrt{a^2+b^2},
 \qquad m^2T+U^2\le (U+hT)^2 .
\end{equation}
Indeed, multiply the first inequality by $\tau$ and add $US$.
Cauchy--Schwarz on $(\sqrt{a^2+b^2},S)$ gives at most $(U+hT)R$.
Moving $h\tau a$ to the other side gives \eqref{eq:pass-potential}.
On the first pass there is no incoming mass, so omit $ha$ in the first
test and replace $(U+hT)^2$ by $36$ in the second.

To check the first test let $t=b/a$ when $a>0$. At $a=0$ the entire
pass is zero. For $t\le1$ we can bound the concave part of $\psi$
by any of its tangent lines,
\[
 c\le z^2 a+2(1-z)b,\qquad
 z^2+2(1-z)t-(2t-t^2)=(t-z)^2 .
\]
\begin{plate}
\begin{tikzpicture}[x=4.2cm,y=1.44cm]
\draw[guide,->] (0,0)--(2.22,0) node[right] {$t=b/a$};
\draw[guide,->] (0,0)--(0,2.34) node[above] {$c/a$};
\draw[guide,dotted] (1,0)--(1,1)--(0,1) node[left] {$1$};
\draw[guide,dotted] (2,0)--(2,2)--(0,2) node[left] {$2$};
\path[fill=Ocean!8] (0,0) plot[domain=0:1,samples=31] (\x,{2*\x-\x*\x})--(2,2)--(2,0)--cycle;
\draw[Ocean,line width=1.2pt] plot[domain=0:1,samples=31] (\x,{2*\x-\x*\x});
\draw[Ember,line width=1.2pt] (1,1)--(2,2);
\draw[Pine,thick,dashed] (0,.36)--(1,1.16);
\draw[Pine,dotted] (.6,0)--(.6,.84);
\fill[Pine] (.6,.84) circle (2.4pt);
\node[below,Pine] at (.6,0) {$z$};
\node[below] at (0,0) {$0$};
\node[below] at (1,0) {$1$};
\node[below] at (2,0) {$2$};
\node[above,Pine] at (.53,1.24) {tangent at $z=3/5$};
\node[Ember,above left] at (1.87,1.9) {$\psi(t)=t$};
\end{tikzpicture}
\captionof{figure}{The shaded region contains the possible pairs
$(b/a,c/a)$. On the curved branch a tangent replaces the exit mass
by a linear combination of the two measured lengths.}
\label{fig:moment-envelope}
\end{plate}

\clearpage
For $1\le t\le2$ use $c\le b$. The following table gives coefficients
$(p,q)$ bounding the left side by $pa+qb$ on each interval. The final
column bounds $p^2+q^2$ on both, so Cauchy--Schwarz proves the first test.
All decimals in the table are exact. For example, a chosen ordinary pass
has left side $4a+2b+c/2$. The tangent at $z=3/5$ adds $0.18a+0.4b$
to $4a+2b$, giving $4.18^2+2.4^2=23.2324<93/4$.
\begin{center}
\begin{tabular}{@{}llcllc@{}}
\toprule
Pass & $I$ & $z$ & $(p,q)$ for $t\le1$ & $(p,q)$ for $t\ge1$ & $m^2$\\
\midrule
ordinary & $1$ & $3/5$ & $(4.18,2.4)$ & $(4,2.5)$ & $93/4$\\
ordinary & $0$ & $3/4$ & $(1.625,1)$ & $(0.9,1.8)$ & $33/8$\\
first & $1$ & $4/5$ & $(2.32,2.2)$ & $(2,2.5)$ & $41/4$\\
first & $0$ & $1$ & $(2,0)$ & $(0,2)$ & $41/4$\\
\bottomrule
\end{tabular}
\end{center}
In the last row for $t\le1$, the numerator is $2c\le2a$.
On the second row for $t\ge1$, we used $\tfrac12a+2b\le0.9a+1.8b$
because $b\le2a$.

For the second test, on ordinary passes the available squared coefficient
is $2Uh+h^2T$. For $I=1$ this is $24-T/3\ge93/4$. For $I=0$ it is
$6-5T/6\ge33/8$. Both hold on $0<T\le9/4$. On a first pass,
\[
 \tfrac{41}4T+U^2=36-\tfrac{11}4T+\tfrac{169}{144}T^2\le36 .
\]
The potential is nonnegative. Sum the inequalities from the first pass
through the last and discard the final potential. This gives
$2\tau\sum_{I=1}(a+b)\le6\|x\|$, as required.

It remains to handle $\tau>3/2$. A coordinate vector gives
$\tau\le1+1/\sqrt n$, since $g\le\|\cdot\|$. Thus only $n=1,2,3$
remain. In either cube the mass is at least $R/\sqrt n$, so each step
leaves at most $\sqrt{1-1/n}$ of the entering norm. A pass therefore
satisfies $S\le qR$ with $q=1-1/n$.

Use potentials $6R$ before a chosen pass and $6qR$ before the other.
On the latter $6S\le6qR$. On the former, Cauchy--Schwarz gives
\[
 2\tau(a+b)+6qS
 \le 2\sqrt2\,\tau\sqrt{R^2-S^2}+6qS
 \le\sqrt{8\tau^2+36q^2}\,R\le6R .
\]
Indeed $\tau\le2,7/4,79/50$ for $n=1,2,3$, respectively, by the
coordinate test. Substitution gives $8\tau^2+36q^2\le36$ in each case.
Summation proves the same length bound. Each step of length $a$ adds
$\pm a/\sqrt n$ to each coordinate of its own factor. Taking absolute
values and then maxima proves the claim for $M$.
\end{proof}

\subsection{Do the two factors themselves converge?}\label{sec:lift-limit}

A vanishing residual alone would allow the two summands to grow and
cancel. The separate length bounds in Theorem~\ref{thm:amplitude}
exclude this possibility.

\begin{corollary}[An exact lift from an infinite run]\label{cor:infinite-lift}
Starting at any $x$, one can continue the schedule $AABB\,AABB\cdots$
indefinitely. For every such run, including arbitrary sign choices at
zeros, the two series of factor increments converge absolutely. Their
sums $u,v$ satisfy
\[
 x=u+Pv,\qquad
 \sqrt n\max\{\|u\|_\infty,\|v\|_\infty\}
 \le 3K_*\|x\|.
\]
\end{corollary}
\begin{proof}
At each step take the signs of the active coordinates, choosing, for
example, $+1$ at zeros. At a zero residual the step length is zero,
so this rule still gives a next step.

Now allow any legal choices. Let $r_t$ be the residual after $t$ steps,
$r_0=x$, and put $d_t=r_t-r_{t+1}$. The two partial sums in ambient
coordinates are
\[
 u_N=\sum_{\substack{0\le t<N\\t\bmod 4<2}}d_t,\qquad
 P v_N=\sum_{\substack{0\le t<N\\t\bmod 4\ge2}}d_t.
\]
A step subtracts its length times a unit vector. Hence each of the two
sums of $\|d_t\|$ is bounded by $3\|x\|/\tau$ for every $N$.
Monotone convergence of these real sums and completeness give limits
$u$ and $Pv$. Orthogonality of $P$ preserves absolute convergence in
the second factor's coordinates.

In particular $\|d_t\|\to0$. If $C$ is the active coordinate map,
then $\sqrt n\,\|d_t\|=\|Cr_t\|_1\ge\|r_t\|$. Thus $r_t\to0$ at every
step. Passing to the limit in $x=u_N+Pv_N+r_N$ and in the coordinate
bounds proves the claim by Proposition~\ref{prop:dual}.
\end{proof}

\leanlabel{Kashin/Limit.lean \quad Both limits are stored in ambient coordinates}
\begin{Verbatim}[commandchars=\\\{\}]
theorem Run.limit (h : Run A B r) (hp : 0 < τ)
    (ht : SumRadius (cube A) (cube B) τ) :
    ∃ u v : E, Tendsto (accum r true) atTop (\ensuremath{\mathcal{N}} u) ∧
      Tendsto (accum r false) atTop (\ensuremath{\mathcal{N}} v) ∧ r 0 = u+v ∧
      ∀ i j : Fin n, scale n * max |A u i| |B v j| ≤ 3*‖r 0‖/τ := by
\end{Verbatim}
Here $\mathcal N$ denotes the neighbourhood filter. The declaration
\texttt{exists\_run} supplies a trajectory, and \texttt{Run.absolute}
bounds the total variation by summing the two length estimates.
The conclusion concerns the factors before any subsequent rounding.

\subsection{Does reversing the schedule preserve the norm?}\label{sec:reversal}

At the end of \href{https://arxiv.org/pdf/2609.11687\#page=5}{Section~4.2,
p.~5}, Cherniuk, Rudikov, Kashin and Oseledets assert equality of
residual norms after each four-step block under reversal of the
schedule. The distinction is whether one also transforms the input.

Let $P=P^{\mathsf T}=P^{-1}$. Write $D$ for a single residual update
in the standard basis. In the second basis the update is $PDP$.
Conjugating a composition by $P$ exchanges these two operations.
Consequently, if $R_k$ and $S_k$ denote the residual maps after $k$
blocks starting with $AA$ and $BB$, respectively, then
\[
 S_k(x)=P R_k(Px).
\]
Here the tie choices are transported along with the steps. With free
choices the same argument identifies the two sets of possible residuals.
Since $P$ preserves the unit ball, the worst residual norms agree.
Equality at the same input would require an additional symmetry.

\begin{example}[One input, two residual norms]\label{ex:reverse}
In dimension four let $\mathbf 1=(1,1,1,1)^{\mathsf T}$ and take
\[
 P=I-\tfrac12\mathbf 1\mathbf 1^{\mathsf T},\qquad
 x=(1,1,1,-2)^{\mathsf T}.
\]
This reflection negates the constant mode. The first block gives
$\|R_1(x)\|=\sqrt3/16$ and $\|S_1(x)\|=\sqrt3/8$ without a tie.
\end{example}
\begin{proof}
Write $[c,d]=(c,c,c,d)^{\mathsf T}$. In these coordinates
\[
 P[c,d]=[c,d]-\tfrac{3c+d}{2}[1,1],\qquad
 D[c,d]=[c,d]-\tfrac{3|c|+|d|}{4}[\operatorname{sgn}c,\operatorname{sgn}d].
\]
In particular the first $A$ step subtracts
$\tfrac54[1,-1]$. The first $B$ step instead tests
$Px=[1,-5]/2$ and subtracts $P[1,-1]=[0,-2]$.
Iterating these formulas gives the following two paths.

\begin{center}
\begin{minipage}{.99\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 state/.style={inner sep=2pt,fill=white},
 astep/.style={->,Ocean,very thick},
 bstep/.style={->,Ember,very thick,dashed}]
\node[anchor=east,font=\footnotesize\sffamily,Slate] at (.4,1.58) {input};
\foreach \x/\t in {3/1,6.2/2,9.4/3,12.6/4}
 {\node[font=\footnotesize\sffamily,Slate] at (\x,1.58) {step \t};}
\node[state] (x) at (0,0) {$[1,-2]$};
\node[state] (a1) at (3,.85) {$\frac{[-1,-3]}4$};
\node[state] (a2) at (6.2,.85) {$\frac{[1,-3]}8$};
\node[state] (a3) at (9.4,.85) {$\frac{[1,0]}8$};
\node[state,draw=Pine,rounded corners=2pt] (a4) at (12.6,.85) {$\frac{[1,-3]}{32}$};
\node[state] (b1) at (3,-.85) {$[1,0]$};
\node[state] (b2) at (6.2,-.85) {$\frac{[1,-3]}4$};
\node[state] (b3) at (9.4,-.85) {$\frac{[-1,-3]}8$};
\node[state,draw=Pine,rounded corners=2pt] (b4) at (12.6,-.85) {$\frac{[1,-3]}{16}$};
\foreach \s/\t in {x/a1,a1/a2,b2/b3,b3/b4}
 {\draw[astep] (\s)--node[above] {$A$} (\t);}
\foreach \s/\t in {x/b1,b1/b2,a2/a3,a3/a4}
 {\draw[bstep] (\s)--node[above] {$B$} (\t);}
\draw[<->,Pine,thick] (a4.south)--node[right] {$\times 2$} (b4.north);
\end{tikzpicture}
\captionof{figure}{Each node is the residual in the original coordinates.
Solid arrows test the displayed coordinates. Dashed arrows test the
reflected vector. In particular both occurrences of $[1,0]$ up to scale
are followed by a reflection before the next sign choice.}
\label{fig:reverse-paths}
\end{minipage}
\end{center}

After two steps both residuals lie in the zero-sum line spanned
by $[1,-3]$ in this plane. The reflection fixes this line.
For the subsequent $B$ step on $[1,0]/8$ the tested vector is
$[-1,-3]/16$, and the earlier $B$ step on $[1,0]$ tests $[-1,-3]/2$.
All remaining tested coordinates are visibly nonzero from the two
formulas. Finally $\|[1,-3]\|=\sqrt{12}$ gives the two stated norms.
\end{proof}

\leanlabel{Kashin/LimitReverse.lean \quad Each block certifies all four sign tests}
\begin{Verbatim}
theorem reversal :
    ∃ r s, Block I U (vec 1 (-2)) r ∧ Block U I (vec 1 (-2)) s ∧
      ‖r‖ = Real.sqrt 3 / 16 ∧ ‖s‖ = Real.sqrt 3 / 8 ∧ ‖r‖ < ‖s‖ := by
\end{Verbatim}
Here \texttt{U} is the reflection $P$ and \texttt{vec} encodes $[c,d]$.
The example leaves the uniform contraction bounds intact.

\subsection{What changes when the order is prescribed?}\label{sec:greedy-context}

The best possible level for
one input is \(T(x)\). The worst of these levels on the unit ball is
\(K_*\). A prescribed algorithm returns a particular pair of factors,
whose level must be compared with these two benchmarks.
The geometric question goes back to Kashin's work on widths
of sets in $\ell_q^n$~\cite{greedy-kashin}. The dual tests in
Proposition~\ref{prop:dual} are classical.
Lyubarskii and Vershynin~\cite[Observation 2.3]{greedy-lv} formulate
the uniform problem as inclusion in a projected cube. For the Parseval
matrix \([I\ P]/\sqrt2\) with \(2n\) columns their level is \(2K_*\).
The dual program of Studer et al.~\cite[Theorem 4]{greedy-studer} gives
the pointwise optimum with zero residual tolerance and the coefficient
norm \(\ell_\infty\).

The choice of dictionary matters even before one estimates the factors.
Kashin and Romskii~\cite[Theorem 1]{greedy-kr} select a best vertex
from the union of the two cubes. Kashin, Oseledets and
Rudikov~\cite[Theorems 2--3]{greedy-kor} use a fixed good sign mask
and still select the better cube at each step. Both works control
residuals and accumulated coefficients. The general weak greedy
estimate of Borodin and Kopeck\'a~\cite[Theorem 1(i)]{greedy-bk}
also measures a choice against the best correlation in the union.
For a prescribed cube the available fraction of that correlation
can be small. Orlova~\cite[Theorems 5--6]{greedy-orlova} shows that
alternating two dictionaries can even change finite termination in
infinite-dimensional examples.

Cherniuk et al.~\cite[Section 4.2, Theorem 2 and (18)]{greedy-crko}
prescribe \(AABB\). Given their certificate \(\alpha\le\mu^2\),
they obtain a block energy loss of at least \(\beta=\alpha^2/36\)
and a level bound \(4/\beta\) on the unit ball.
For an isolated mixed pair the projection theorem of Kolobov, Reich
and Zalas~\cite[Theorem 17, (68), Example 24(d)]{krz} already gives
\(\mu^2/2\). Theorem~\ref{thm:mixed} raises this guarantee to
\(4\mu^2/5\). Theorem~\ref{thm:amplitude} bounds the actual level
on every prefix by \(3K_*\|x\|\), while Theorem~\ref{thm:pointwise}
shows why a universal multiple of \(T(x)\) cannot replace it.

Theorems~\ref{thm:trajectory} and~\ref{thm:window} exploit information
shared across successive blocks. For small radii the sharp leading
coefficients in the long-run decay exponent of the \emph{squared}
residual are \(2/H^2\) per \(k\tau^2\) and \(8/H^2\) per \(k\mu^2\),
respectively, where \(k\) counts blocks. Symmetric orthogonal matrices
already attain these limiting constants in the general class.
Theorem~\ref{thm:sharp-rate} realizes them with a uniformly bounded
eigenbasis. Sharpness for a prescribed Walsh or cosine basis
remains open.

\section{How much does every change of basis contribute?}\label{sec:trajectory}

In $AABB\,AABB$ there are three changes of basis. Applying
Theorem~\ref{thm:four-steps} twice uses only the two changes from $A$ to
$B$. The middle change from $B$ back to $A$ imposes the same constraint.
To use all three we must divide the energy removed by each interior
pass between its two neighbours.

\begin{theorem}[Alternating double passes]\label{thm:trajectory}
Let $t_0$ be the unique real root of $t_0^3+3t_0=2$, and put
\[
 \eta=2t_0-t_0^2,\qquad
 H^2=\frac{(1+\eta)^2}{1+t_0^2}=2.48947\ldots .
\]
For any pair of orthonormal bases, any input $x$ and any choices of
signs at zero, the residual $r_k$ after $k\ge1$ blocks $AABB$ satisfies
\begin{equation}\label{eq:trajectory}
 \|r_k\|_2^2\le
 \left(1+\frac{\tau^2}{H^2}\right)^{-(2k-1)}\|x\|_2^2 .
\end{equation}
Any nonnegative lower bound on $\tau$ may replace it.
\end{theorem}

\leanlabel{Kashin/Rate.lean \quad Each pass contains two actual sign steps}
\begin{Verbatim}
theorem trajectory (run : Passes A B x r (2*k)) (hk : 1 ≤ k)
    (ht : SumRadius (cube A) (cube B) τ) (hp : 0 ≤ τ) :
    (1+τ^2/H2)^(2*k-1) * ‖r‖^2 ≤ ‖x‖^2 := by
\end{Verbatim}

Number the passes from zero. Write $R_i$ for the norm at the start
of pass $i$, and $a_i,b_i,c_i$ for the masses in its own basis before,
between and after its two steps. At a switch, the same residual has
masses $c_{i-1}$ and $a_i$ in the two bases. Thus
\[
 E_i:=R_i^2-R_{i+1}^2=a_i^2+b_i^2,\qquad
 \tau R_i\le c_{i-1}+a_i\quad(i\ge1).
\]

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\foreach \i/\col/\name in {0/Ocean/AA,1/Ember/BB,2/Ocean/AA,3/Ember/BB}{
 \begin{scope}[shift={({3.5*\i},0)}]
 \draw[\col,fill=\col!6,rounded corners=3pt,thick] (-1.45,0) rectangle (1.45,1.12);
 \node[\col] at (0,.85) {$\mathsf{\name}\quad H^2 E_{\i}$};
 \draw[\col] (0,.1)--(0,.56);
 \node[\col] at (-.72,.32) {$u_{\i}$};
 \node[\col] at (.72,.32) {$v_{\i}$};
 \end{scope}}
\foreach \i/\j in {0/1,1/2,2/3}{
 \draw[Pine,thick,->] ({3.5*\i+.72},0)--({3.5*\i+1.58},-.67);
 \draw[Pine,thick,->] ({3.5*\j-.72},0)--({3.5*\i+1.92},-.67);
 \node[Pine] at ({3.5*\i+1.75},-.95) {$\tau^2R_{\j}^2$};}
\draw[Slate,dashed] (-.72,0)--(-.72,-.55) node[below] {unused};
\draw[Slate,dashed] (11.22,0)--(11.22,-.55) node[below] {unused};
\end{tikzpicture}
\captionof{figure}{Four passes give three inequalities. Each box supplies
two nonnegative terms. The arrows pair the output term of one pass
with the input term of the next. The middle pair uses the switch
between blocks.}\label{fig:pass-links}
\end{minipage}
\end{center}

For any $\eta>0$, weighted Cauchy gives
\[
 \tau^2R_i^2\le u_i+v_{i-1},\qquad
 u_i=(1+\eta)a_i^2,\qquad v_i=(1+1/\eta)c_i^2 .
\]
We need a bound on $u_i+v_i$ from the \emph{same} pass. To see how
to choose $\eta$, put $t=b_i/a_i$ when $a_i>0$. By
Lemma~\ref{lem:two-centerings} the ratio $(u_i+v_i)/E_i$ is at most
\[
 \frac{(1+\eta)(1+\psi(t)^2/\eta)}{1+t^2}.
\]
For each fixed $t$ with $\psi(t)>0$ this expression is smallest at
$\eta=\psi(t)$, by completing the square. On $[0,1]$ the derivative of
$(1+\psi(t))/\sqrt{1+t^2}$ is $(2-3t-t^3)/(1+t^2)^{3/2}$.
This suggests fixing $\eta=\psi(t_0)$ for \emph{all} passes. We now
verify that this single choice works.

\begin{lemma}[A joint bound for both ends of a pass]\label{lem:rate-price}
With the constants of Theorem~\ref{thm:trajectory},
$u_i+v_i\le H^2 E_i$.
\end{lemma}
\begin{proof}
The cubic is strictly increasing and changes sign after subtracting
$2$ between $0.59$ and $0.60$. Its equation gives
$1+\eta=(1+t_0^2)^2$, hence $H^2=(1+\eta)(1+t_0^2)$.
When $a_i=0$ the residual is zero and the claim follows.
Otherwise it suffices to prove
\[
 \psi(t)^2\le\eta t_0^2+\eta(1+t_0^2)t^2.
\]
For $0\le t\le1$ the right side minus the left side factors as
\[
 (t-t_0)^2\bigl[\eta+t(4-2t_0-t)\bigr]\ge0 .
\]
Expanding uses only $t_0^3+3t_0=2$. For $1\le t\le2$ we have
$\psi(t)=t$ and $\eta(1+t_0^2)>0.83(1+0.59^2)>1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trajectory}]
Write $w=1+\tau^2/H^2$. We retain the output term $v_{i-1}$ together
with the energy at each switch. By the lemma and the switch inequality,
for $i\ge1$,
\begin{align*}
 w(H^2R_{i+1}^2+v_i)
 &\le wH^2R_i^2-wu_i\\
 &\le H^2R_i^2+\tau^2R_i^2-u_i\\
 &\le H^2R_i^2+v_{i-1}.
\end{align*}
The middle line uses $w\ge1$ and $u_i\ge0$. Equivalently, after
multiplication by $w^{i-1}$ the quantities telescope. The first pass
has no incoming switch and gives $H^2R_1^2+v_0\le H^2R_0^2$.
After the remaining $2k-1$ passes, drop the nonnegative $v_{2k-1}$
and divide by $H^2$ to obtain \eqref{eq:trajectory}.
\end{proof}

\section{What if only the larger correlation is known?}
\label{sec:window}

Suppose our certificate says that every unit vector has at least one
correlation of size $\mu$. We could use $\tau\ge\mu$ in
Theorem~\ref{thm:trajectory}. That substitution allows the identity
of the better basis to change independently at every switch. Over a
short stretch of a trajectory the residuals stay close to their common
starting direction unless a substantial amount of energy has already
been removed. We exploit this alternative by choosing two linear
functionals once for the whole stretch.

\begin{theorem}[A finite window of double passes]\label{thm:window}
Let $L=2k$ with $k\ge1$. For any orthogonal pair of bases, suppose
$\max\{f(y),g(y)\}\ge\mu\|y\|$ for all $y$, where $\mu\ge0$.
With $H>0$ as in Theorem~\ref{thm:trajectory}, put
\[
 z=\frac{2\mu(L-1)}{H\sqrt{L(1+2\mu)}},\qquad
 e_L(\mu)=\left(\frac{2z}{1+\sqrt{1+4(L+1/2)z^2}}\right)^2 .
\]
For every input $x$ and every choice of signs in $\{-1,1\}$ at ties,
the residual $r_k$ after $k$ blocks $AABB$ satisfies
\[
              \|x\|^2-\|r_k\|^2\ \ge\ e_L(\mu)\|x\|^2 .
\]
\end{theorem}

\leanlabel{Kashin/WindowRateBound.lean \quad The length counts double passes}
\begin{Verbatim}
theorem window_rate {k : ℕ} {r : E} (run : Passes A B x r (2*k)) (hk : 1 ≤ k)
    (hm : MaxRadius (cube A) (cube B) μ) (hp : 0 ≤ μ) :
    windowLoss (2*k) μ * ‖x‖^2 ≤ ‖x‖^2-‖r‖^2 := by
\end{Verbatim}

\subsection{One pair of linear functionals for all switches}

We can take $\|x\|=1$ by positive rescaling, retaining the actual signs
chosen at zero. The zero input stays zero. The support function of
$\operatorname{conv}(Q\cup PQ)$ is $\max(f,g)$, since a linear
functional on a segment never exceeds its larger endpoint value.
The hull is compact, being the image of
$[0,1]\times Q\times PQ$ under $(p,u,v)\mapsto pu+(1-p)v$.
If $\mu x$ lay outside, strict separation would give a vector $y$ with
$\max(f(y),g(y))<\mu\langle x,y\rangle\le\mu\|y\|$.
Consequently we may fix
\begin{equation}\label{eq:window-split}
 U+V=\mu x,\qquad U\in pQ,\qquad V\in qPQ,\qquad
 p,q\ge0,\quad p+q=1 .
\end{equation}
Here $U,V$ act on residuals by inner products. As $Q$ and $PQ$ lie
in the unit ball, $\|U\|\le p$ and $\|V\|\le q$. The sum also gives
\[
 \|U\|\le s_A:=\min(p,q+\mu),\qquad
 \|V\|\le s_B:=\min(q,p+\mu).
\]
Thus the functional with the larger coordinate allowance can have
a much smaller Euclidean norm. We will need both bounds.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\begin{tikzpicture}[>=Stealth]
\begin{scope}[scale=1.65]
 \draw[Slate,thick,fill=Mist] (0:1) \foreach \i in {45,90,...,315}{--(\i:1)} --cycle;
 \draw[Ocean,thick] (-.707,-.707) rectangle (.707,.707);
 \draw[Ember,thick] (1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
 \draw[Pine,dashed] (0,0) circle (.92388);
 \draw[Ocean,very thick,->] (0,0)--(.35355,.35355) node[midway,above left] {$U$};
 \draw[Ember,very thick,->] (.35355,.35355)--(.85355,.35355)
   node[pos=.33,below,fill=Mist,inner sep=1pt] {$V$};
 \fill[Pine] (.85355,.35355) circle (1.5pt);
 \draw[Pine] (.85355,.35355)--(1.2,.61) node[right] {$\mu x$};
 \node[Ocean] at (-.96,-.58) {$Q$};
 \node[Ember] at (0,-1.23) {$PQ$};
\end{scope}
\begin{scope}[shift={(4.1,0)}]
 \foreach \i/\col/\name in {0/Ocean/AA,1/Ember/BB,2/Ocean/AA,3/Ember/BB}{
  \draw[\col,thick] (2*\i,0)--(2*\i+2,0) node[midway,above=2pt] {$\mathsf{\name}$};}
 \foreach \i in {0,...,4}{
  \fill[Ink] (2*\i,0) circle(1.8pt);
  \node[below=2pt] at (2*\i,0) {$y_{\i}$};}
 \foreach \i/\leftc/\rightc/\lv/\rv in {1/Ocean/Ember/U/V,2/Ember/Ocean/V/U,3/Ocean/Ember/U/V}{
   \draw[\leftc,->,thick] (2*\i-.52,1.02) node[above] {$\lv$}--(2*\i-.04,.08);
   \draw[\rightc,->,thick] (2*\i+.52,1.02) node[above] {$\rv$}--(2*\i+.04,.08);}
 \node[Pine] at (4,-1.13) {$\langle y_i,U\rangle+\langle y_i,V\rangle=\mu\langle y_i,x\rangle$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The circle lies inside the hull of two squares.
At the indicated contact point each vector contributes half a vertex.
Along the trajectory the same two vectors test every internal residual.
Assign the blue contribution to the adjacent $AA$ pass and the orange
one to the adjacent $BB$ pass, whichever comes first.}
\label{fig:window-split}
\end{minipage}
\end{center}

\subsection{What does a short functional see at the ends of a pass?}

For one pass let $u,v$ be its input and output. In its own basis,
let $D$ satisfy $\sqrt n\|D\|_\infty\le p$ and $\|D\|\le s\le p$.
Use $D=U$ for $AA$ and rotate $D=V$ into the second basis for $BB$,
replacing $(p,s)$ by $(q,s_B)$ there. Write $a,b,c$ for the three masses
as in Lemma~\ref{lem:two-centerings}.

\begin{lemma}[Two endpoint readings]\label{lem:window-pass}
Put $J=|\langle u,D\rangle|+|\langle v,D\rangle|$. Then
\begin{equation}\label{eq:window-pass}
 J^2\le H^2\left(p^2-\frac{(p-s)^2}{2}\right)(a^2+b^2).
\end{equation}
\end{lemma}

\begin{proof}
Choose a coordinate uniformly in this basis and put
\[
 X=\sqrt n\,|u_i|,\quad Y=|X-a|,\quad Z=|Y-b|=\sqrt n\,|v_i|,
 \qquad W=\sqrt n\,|D_i| .
\]
The means of $X,Y,Z$ are $a,b,c$. Also $0\le W\le p$ and
$\mathbb E W\le\sqrt{\mathbb E W^2}=\|D\|\le s$.
Taking absolute values coordinate by coordinate gives
$J\le\mathbb E[W(X+Z)]$. We estimate this average in two ways.

\emph{A lower bound shared by all coordinates.}
Since $Z\ge Y-b$ and $Y\ge a-X$, we have $X+Z\ge a-b$.
When $b\le a$, the shortfall $p-W$ therefore removes at least
$(p-s)(a-b)$ in expectation. This gives
\begin{equation}\label{eq:window-deficit}
 J\le p(a+c)-(p-s)(a-b) \qquad (b\le a).
\end{equation}

\emph{Separate the large coordinates.}
The term $X+Y-a=2(X-a)_+$ has mean $b$ and captures all unbounded
growth in $X+Z$. The remainder $R=a-Y+Z$ has a useful second moment.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\begin{tikzpicture}[x=2.6cm,y=1.05cm]
\foreach \j in {0,3.05}{
 \draw[guide,->] (\j,0)--(\j+2.39,0) node[right] {$X$};
 \draw[guide,->] (\j,0)--(\j,3.05);
 \foreach \i/\lab in {0.4/{a-b},1/a,1.6/{a+b}}{
   \draw[guide,densely dashed] (\j+\i,0)--(\j+\i,2.85);
   \node[below] at (\j+\i,0) {$\lab$};}}
\fill[Pine!12] (0,0) rectangle (2.17,.4);
\draw[Pine,dashed,thick] (0,.4)--(2.17,.4);
\draw[Ink,very thick] (0,.4)--(.4,.4)--(1,1.6)--(1.6,1.6)--(2.17,2.74);
\node[Ink] at (.64,2.44) {$X+Z$};
\node[Pine,above] at (1.75,.4) {$a-b$};
\begin{scope}[shift={(3.05,0)}]
 \fill[Ocean!10] (0,0)--(0,.4)--(.4,.4)--(1,1.6)--(1.6,.4)--(2.17,.4)--(2.17,0)--cycle;
 \draw[Ocean,very thick] (0,.4)--(.4,.4)--(1,1.6)--(1.6,.4)--(2.17,.4);
 \draw[Ember,very thick,dashed] (0,0)--(1,0)--(2.17,2.34);
 \node[Ocean,above] at (.82,1.58) {$R$};
 \node[Ember] at (1.52,2.78) {$2(X-a)_+$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Two ways to control the same quantity, shown for
$a=1$, $b=0.6$. On the left all coordinates contribute at least $a-b$.
On the right the dashed term has mean $b$. Subtracting it leaves a
bounded function even if the largest coordinate grows.}
\end{minipage}
\end{center}

For every $X\ge0$,
\[
 R^2\le 2a^2+2b^2-2b(Y-X+a).
\]
Indeed, if $X\le a$, then $R=X+|a-X-b|$. Its square is at most
$2X^2+2(a-X-b)^2$, and $X^2+(a-X)^2\le a^2$ gives the claim.
If $X\ge a$, then $Y=X-a$ and $|Z-Y|\le b$, so $|R|\le a+b$.
Taking means cancels $2b^2$ against $2b\,\mathbb E(Y-X+a)$.
Thus $\mathbb E R^2\le2a^2$. Using the coordinate bound on the first
term and Cauchy--Schwarz on the second gives
\begin{equation}\label{eq:window-short}
 J\le p\,\mathbb E(X+Y-a)+\sqrt{\mathbb E W^2\,\mathbb E R^2}
   \le pb+\sqrt2\,sa .
\end{equation}

\emph{Combine the two estimates.}
The bounds on $t_0$ in Lemma~\ref{lem:rate-price} give
$12/5\le H^2\le3$. If $4s\le3p$, the squared coefficient norm in
\eqref{eq:window-short} is $p^2+2s^2$. It is at most
$H^2(p^2-(p-s)^2/2)$, since using $12/5$ in place of $H^2$ leaves
a difference of $(p^2+4s(3p-4s))/5$.
Cauchy--Schwarz now proves \eqref{eq:window-pass}.

Otherwise put $\Delta=p-s\in[0,p/4]$. If $b\ge a$,
Lemma~\ref{lem:two-centerings} gives $c\le b$ and
$J\le p(a+b)$. The squared coefficient norm $2p^2$ is at most
$(12/5)(p^2-\Delta^2/2)$. For $b\le a$, the tangent to $2t-t^2$
at $t_0$ gives $c\le t_0^2 a+2(1-t_0)b$, including the zero pass.
Set $A_0=1+t_0^2$ and $B_0=2(1-t_0)$. Equation~\eqref{eq:window-deficit}
becomes
\[
 J\le(pA_0-\Delta)a+(pB_0+\Delta)b .
\]
The cubic gives $B_0=t_0 A_0$, hence $A_0^2+B_0^2=H^2$.
Also $A_0-B_0\ge1/2$ since $t_0\ge0.59$. The squared coefficient norm is
\[
 p^2 H^2-2p\Delta(A_0-B_0)+2\Delta^2
 \le p^2 H^2-2\Delta^2
 \le H^2(p^2-\Delta^2/2).
\]
A final Cauchy--Schwarz inequality proves the lemma.
\end{proof}

\subsection{Summing the readings and controlling the drift}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Write $y_0=x,y_1,\ldots,y_L=r_k$ for the residuals at pass boundaries,
and $E=1-\|y_L\|^2$ for the energy removed. Set
\[
 C_A=H^2\bigl(p^2-(p-s_A)^2/2\bigr),\quad
 C_B=H^2\bigl(q^2-(q-s_B)^2/2\bigr).
\]
The gain from using the Euclidean norm in Lemma~\ref{lem:window-pass}
is now explicit. With $d=|p-q|\le1$, only the larger allowance can
be reduced, and the reduction is $(d-\mu)_+$. Consequently
\[
 C_A+C_B=\frac{H^2}{2}\bigl(1+d^2-(d-\mu)_+^2\bigr)
           \le\frac{H^2}{2}(1+2\mu).
\]
Here $d-(d-\mu)_+\le\mu$ and $d+(d-\mu)_+\le2$.
This is why unequal weights do not double the leading coefficient.

At every internal $y_i$, assign the two terms from
\eqref{eq:window-split} as in Figure~\ref{fig:window-split}. Each pass
contributes at most its two endpoint readings. Writing $C_i=C_A$ or
$C_B$ according to the basis and $E_i=\|y_i\|^2-\|y_{i+1}\|^2$, we get
\begin{align*}
 \mu\sum_{i=1}^{L-1}\langle x,y_i\rangle
 &\le \sum_{i=0}^{L-1}\sqrt{C_i E_i}
 \le \sqrt{\tfrac L2(C_A+C_B)E}\\
 &\le \frac H2\sqrt{L(1+2\mu)E}.
\end{align*}
There are exactly $L/2$ passes of each type.

The displacement $x-y_i$ is a sum of $2i$ removed vectors.
Their squared lengths sum to $1-\|y_i\|^2\le E$. Hence
$\|x-y_i\|^2\le2iE$ by Cauchy--Schwarz. Polarization gives
\[
 \langle x,y_i\rangle
 =\tfrac12(1+\|y_i\|^2-\|x-y_i\|^2)
 \ge 1-(L+1/2)E.
\]
The two estimates imply $\sqrt E\ge z(1-(L+1/2)E)$.
The function $u\mapsto u+z(L+1/2)u^2$ increases on $[0,\infty)$.
Substituting $u=2z/(1+\sqrt{1+4(L+1/2)z^2})$ gives exactly $z$,
even when $z=0$. Therefore $\sqrt E\ge u$, proving the stated bound.
\end{proof}

\subsection{How long should the window be?}

For $N$ blocks and any even $L\ge2$, each complete window starts
with a fresh choice of functionals. Any remaining passes can only
decrease the norm. For $x\ne0$ the squared residual ratio is at most
$(1-e_L(\mu))^{\lfloor 2N/L\rfloor}$. At a fixed horizon we can
minimize this explicit bound over $L=2,4,\ldots,2N$.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\begin{tikzpicture}[x=.78cm,y=1cm]
\foreach \i in {0,...,15}{
 \ifodd\i\def\col{Ember}\def\pass{BB}\else\def\col{Ocean}\def\pass{AA}\fi
 \draw[\col,fill=\col!7,thick] (\i,0) rectangle ++(.93,.55);
 \node[\col,font=\scriptsize] at (\i+.465,.275) {$\mathsf{\pass}$};}
\foreach \i/\j in {0/1,6/2}{
 \draw[Pine,thick,decorate,decoration={brace,amplitude=4pt}]
   (\i,.69)--(\i+5.93,.69) node[midway,above=5pt] {window \j};
 \node[Pine] at (\i+2.965,-.39) {$\times(1-e_6)$};}
\draw[Slate,dashed] (11.92,-.12) rectangle (16.02,.67);
\node[Slate] at (14,1.01) {four passes left};
\node[Slate] at (14,-.39) {$\times 1$ or better};
\end{tikzpicture}
\captionof{figure}{Eight blocks give sixteen passes. With $L=6$ we use
two complete windows. Increasing $L$ includes more switches per window
but can leave a longer unused tail.}
\end{minipage}
\end{center}

Write $\ell=L/2$ for the number of blocks in a window. Two effects
compete. The first and last endpoints are unused, at a relative cost
of order $1/\ell$. The displacement estimate weakens as the window
grows, at a relative cost of order $\ell^2\mu^2$. Balancing the two
suggests $\ell$ near $\mu^{-2/3}$. We make both costs explicit.

\begin{corollary}[Repeated windows]\label{cor:window-exp}
Under the hypotheses of Theorem~\ref{thm:window}, let $0<t\le1$ and
$\mu=t^3$. For every number $N\ge0$ of blocks,
\[
 \|r_N\|^2\le
 \exp\!\left[-\frac8{H^2}(1-83t^2)N\mu^2+8t^4\right]\|x\|^2 .
\]
\end{corollary}

\leanlabel{Kashin/WindowRepeatExp.lean \quad Uniform in the number of blocks}
\begin{Verbatim}
theorem window_exp (run : Passes A B x r (2*N)) (t : ℝ)
    (ht : 0 < t) (ht' : t ≤ 1) (hm : MaxRadius (cube A) (cube B) (t^3)) :
    ‖r‖^2 ≤ Real.exp (-(8/H2)*(1-83*t^2)*N*(t^3)^2+8*t^4)*‖x‖^2 := by
\end{Verbatim}

\begin{proof}
Set $D=8\mu^2/H^2$, $Z=z^2$, $c=2\ell+1/2$ and $e=e_{2\ell}(\mu)$.
The formula for $z$ gives
\[
 Z(1+2\mu)\ell=D(\ell-1/2)^2,\qquad
 \ell D-D-2\mu\ell D\le Z\le\ell D .
\]
For the lower estimate expand the square, discard the positive
$D/4$, divide by $\ell$, and use $2\mu Z\le2\mu\ell D$.
The root equation $\sqrt e=z(1-ce)$ gives $ce\le1$ for $z>0$.
It follows that $0\le e\le1$, $e\le Z$, and
\[
 e=Z(1-ce)^2\ge Z-2cZe\ge Z-2cZ^2 .
\]
In particular the relative deduction from $\ell D$ due to this last
term is at most $2cZ\le5\ell^2D$.

Choose $\ell=\lceil1/t^2\rceil$. Then $1\le\ell t^2\le2$.
Since $H^2\ge12/5$, we have $D\le4t^6$. Hence
\[
 Z\le\ell D\le8t^4,\qquad
 2cZ\le5\ell Z\le80t^2 .
\]
Together with $1/\ell\le t^2$ and $2\mu\le2t^2$, this yields
\[
 \ell D(1-83t^2)\le e\le8t^4 .
\]
Finally $j=\lfloor N/\ell\rfloor$ satisfies
$je\ge Ne/\ell-e\ge ND(1-83t^2)-8t^4$.
Apply $(1-e)^j\le\exp(-je)$ to the repeated-window bound.
\end{proof}

Thus the coefficient of $-N\mu^2$ approaches $8/H^2$ with an explicit
error of order $\mu^{2/3}$. The additive term in the exponent is at most
$8\mu^{4/3}$, independently of $N$. When $83t^2\ge1$, the exponential
estimate gives no contraction. The finite-window bound remains available.

\section{Can the slowest pass repeat indefinitely?}\label{sec:peak}
The upper bounds have used two inequalities. The mass after one pass
can be large compared with the energy that pass removes, and the next
basis must supply the remaining mass. To test the rate we need a signal
that nearly saturates both requirements at \emph{every} switch.
We can choose a reflection that presents a scaled copy of the input
to the next pass. A separate issue will be to keep some other direction
from making the two radii much smaller.

\begin{theorem}[Sharp leading rates]\label{thm:sharp-rate}
Use $t_0,\eta,H^2$ from Theorem~\ref{thm:trajectory}. There are dimensions
$n\to\infty$, symmetric orthogonal $P$ with $\tau,\mu\to0$, and nonzero
inputs $X$ with no zero in any coordinate tested along their $AABB$
trajectories, such that the squared residual after $k$ blocks satisfies
\[
 \frac{-\log(\|r_k\|^2/\|X\|^2)}{k\tau^2}\longrightarrow \frac{2}{H^2},
 \qquad
 \frac{-\log(\|r_k\|^2/\|X\|^2)}{k\mu^2}\longrightarrow \frac{8}{H^2}.
\]
The ratios at each dimension are independent of $k\ge1$.
One may require $P=F^{\mathsf T}\operatorname{diag}(\varepsilon)F$ with
$\varepsilon_i=\pm1$, $F$ orthogonal and
$\sqrt n\max_{ij}|F_{ij}|$ bounded by one absolute constant.
Here the basis $F$ is part of the construction.
\end{theorem}

\leanlabel{Kashin/PeakSharp.lean \quad One family for both radii}
\begin{Verbatim}
theorem sharpness :
    ∃ p : ∀ j, Basis (length j), OptimalRates p ∧
      ∀ᶠ j in atTop, BoundedEigen (p j) flatConstant ∧
        Periodic (p j) (sample (sub j)).rad := by
\end{Verbatim}
Here \texttt{Basis} denotes an orthogonal map, \texttt{Periodic}
includes a single infinite strict run, and \texttt{OptimalRates} uses
the actual reciprocal of $K_*$ and the greatest admissible max radius.
The identity from \texttt{Kashin/PeakLimit.lean} makes the limit
independent of the number $k$ of blocks.
\begin{Verbatim}[fontsize=\footnotesize]
theorem Periodic.log_ratio (hp : Periodic P R) :
    ∃ f : ℕ → Signal n, f 0 ≠ 0 ∧ Infinite.Run (idBasis n) P f ∧
      (∀ j i, Infinite.atStep (idBasis n) P j (f j) i ≠ 0) ∧
      ∀ k : ℕ, 0 < k → ∀ θ : ℝ,
      -Real.log (‖f (4*k)‖^2/‖f 0‖^2) / ((k:ℝ)*θ^2) =
        -4 * Real.log R / θ^2 := by
\end{Verbatim}

\begin{proof}
\key{Two centerings with a prescribed ratio.}
Set $p=t_0/2$, $m=4^j$, and $n=1+m4^m$.
Keep one site $s$ separate and divide the rest into $m$ blocks of size
$4^m$. Take $\lfloor pm\rfloor$ blocks for $C$ and the rest for $D$.
Thus $|C|/n\to p$. Put
\[
 \delta=\frac1{m+2},\qquad
 G=|C|(1-\delta)+|D|\delta,\qquad b=\frac{2G}{n}.
\]
We use $G$ as a surplus on $s$ to make the mean exactly one.
Since $G/n\to p$, the mean absolute value after subtracting one is
$b\to t_0$. This is why the proportion of $C$ was chosen to be $t_0/2$.
The following table gives the successive residuals in basis $A=I$.
\[
\begin{array}{c|rrr}
 &s&C&D\\ \hline
 X&1+G&\delta&1-\delta\\
 Z&G&\delta-1&-\delta\\
 Y&G-b&\delta-1+b&b-\delta
\end{array}
\]
The first sign is positive everywhere. The second is positive only on
$s$. Hence $X\mapsto Z\mapsto Y$ are two genuine steps, with
amplitudes $\sqrt n$ and $b\sqrt n$ and no ties.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[tag] at (2.1,1.87) {one exceptional site};
\node[tag] at (9.73,1.87) {the two levels outside it};
\draw[guide] (4.91,-1.45)--(4.91,2.03);
\foreach \x/\nm in {0.15/X,2.1/Z,4.05/Y}{
 \node[tag] at (\x,-1.32) {$\nm$};}
\draw[Ocean,very thick] (.15,1.13)--(2.1,.02)--(4.05,-.73);
\foreach \x/\y/\val in {.15/1.13/{1+G},2.1/.02/G,4.05/-.73/{G-b}}{
 \fill[Ocean] (\x,\y) circle (2.5pt);
 \node[above=3pt,Ocean] at (\x,\y) {$\val$};}
\node[Slate,font=\scriptsize] at (2.1,-1.79) {scale shifted by $G$};
\foreach \x/\nm in {6.55/X,9.63/Z,12.71/Y}{
 \draw[guide] (\x,-1.23)--(\x,1.35);
 \node[tag] at (\x,-1.53) {$\nm$};}
\draw[Slate,->] (5.45,0)--(14.28,0);
\node[Slate,left] at (5.47,0) {$0$};
\draw[Ember,line width=1.45pt] (6.55,.233)--(9.63,-1.167)--(12.71,-.234);
\draw[Pine,line width=1.45pt,dashed] (6.55,1.167)--(9.63,-.233)--(12.71,.699);
\foreach \x/\y in {6.55/.233,9.63/-1.167,12.71/-.234}{
 \fill[Ember] (\x,\y) ++(-.073,-.073) rectangle ++(.146,.146);}
\foreach \x/\y in {6.55/1.167,9.63/-.233,12.71/.699}{
 \fill[Pine] (\x,\y) circle (2.8pt);}
\node[Ember,left] at (6.33,.36) {$C$};
\node[Pine,left] at (6.33,1.17) {$D$};
\node[Slate,font=\scriptsize] at (8.15,1.23) {subtract $1$};
\node[Slate,font=\scriptsize] at (11.18,1.23) {add $b$};
\end{tikzpicture}
\captionof{figure}{At $m=4$, one of the four blocks lies in $C$,
$\delta=1/6$ and $G=1024/3$. The two sign tests
use $X$ and $Z$, never zero. The large site loses $1+b$, while the
two levels outside it go down together and then back up.}
\label{fig:three-levels}
\end{plate}

\key{Making the next pass see the same input.}
Write $R=\|Y\|/\|X\|$. Orthogonal energy removal gives
\[
 \|X\|^2=(1+G)^2+|C|\delta^2+|D|(1-\delta)^2\sim p^2 n^2,\qquad
 1-R^2=\frac{n(1+b^2)}{\|X\|^2}.
\]
Thus $0<R<1$ eventually and $R\to1$.
Set $L=X+Y/R$ and $u=L/\|L\|$. The site $s$ makes $L$ nonzero.
Since $X$ and $Y/R$ have equal norms,
$2\langle X,u\rangle u=L$.

Take the orthogonal involution $Q$ of Lemma~\ref{lem:mix-flat} below.
It fixes all vectors constant on each of the three parts, including
$X,Y,u$ and the sign vector of $u$ with a common convention at zero.
Define
\[
 Pz=2\langle z,u\rangle u-Qz .
\]
This operator fixes $u$ and equals $-Q$ on $u^\perp$, which is invariant
under $Q$. Thus $P=P^{\mathsf T}=P^{-1}$ and $PX=Y/R$.
After the two $A$ steps, the second basis sees $PY=RX$.
It performs the same two steps at scale $R$ and ends at $RY$ in its
own coordinates, hence at $R^2X$ in the original coordinates.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[Slate,->] (.45,.1)--(4.35,.1) node[right] {$u$};
\draw[Ocean,->,line width=1.4pt] (.45,.1)--(3.6,1.29) node[right] {$X$};
\draw[Ember,->,line width=1.4pt,dashed] (.45,.1)--(3.6,-1.09) node[right] {$Y/R$};
\draw[guide,dashed] (3.6,-1.09)--(3.6,1.29);
\draw[Pine,->,thick] (2.72,.93) to[bend left=23] (2.72,-.73);
\node[Pine] at (2.43,.44) {$P$};
\draw[guide] (5.3,-1.4)--(5.3,1.61);
\foreach \x in {6.38,9.58,12.78}{
 \draw[guide] (\x,-.81)--(\x,1.09);}
\foreach \x/\lab in {6.38/X,9.58/Y,12.78/{R^2X}}{
 \node[fill=white,text=Ocean] at (\x,1.09) {$\lab$};}
\foreach \x/\lab in {6.38/{Y/R},9.58/{RX},12.78/{RY}}{
 \node[fill=white,text=Ember] at (\x,-.81) {$\lab$};}
\draw[Ocean,very thick,->] (6.82,1.09)--(9.13,1.09) node[midway,above] {$AA$};
\draw[Ember,very thick,dashed,->] (10.06,-.81)--(12.28,-.81) node[midway,below] {$BB$};
\draw[flow] (9.58,.82)--(9.58,-.53) node[midway,right] {$P$};
\draw[flow] (12.78,-.53)--(12.78,.82) node[midway,right] {$P$};
\node[Slate,anchor=west,font=\scriptsize,fill=white,inner sep=1pt] at (5.61,.23) {same vector};
\node[Slate,anchor=west,font=\scriptsize,fill=white,inner sep=1pt] at (5.61,-.06) {two bases};
\end{tikzpicture}
\captionof{figure}{On the plane spanned by $X,Y$ the map $P$ reflects
across the bisector. Each vertical pair on the right describes the same
residual. After two passes we return to the starting ray, so the squared
norm is multiplied by $R^4$ per block.}
\label{fig:repeat-peak}
\end{plate}

Induction now gives $r_k=R^{2k}X$ with strictly nonzero coordinates
at all sign tests. This identity determines the numerator in both ratios.

\key{Why the radii do not collapse elsewhere.}
The value of $P$ on our plane alone would not settle either ratio.
We use the small entries of $Q$ away from $s$ to control every
possible competing direction. First the three coordinates of $L$,
dividing only the first by $n$, converge to
\[
 \frac{L_s}{n}\to 2p,\qquad L_C\to t_0-1,\qquad L_D\to 1+t_0 .
\]
The two bounded levels contribute $O(n)$ to $\|L\|^2$. Consequently
$\|L\|/n\to2p$, $u_s\to1$, and
\[
 U:=\|u\|_1\ \longrightarrow\
 \frac{2p+p(1-t_0)+(1-p)(1+t_0)}{2p}
 =\frac{1+\eta}{2p}.
\]
The fixed unit vector $u$ gives $\sqrt n\,\tau\le2U$ and
$\sqrt n\,\mu\le U$.

For a unit vector $z$ put $J(z)=\|z\|_1+\|Pz\|_1$.
Only $J(z)\le2U$ can improve the first upper bound.
For such a competitor,
$\|Qz\|_1\le 2|\langle z,u\rangle|U+\|Pz\|_1\le4U$.
Write $\rho=2^{-m}$. Lemma~\ref{lem:mix-flat} gives
\[
 1-|z_s|^2
 =\sum_{i\ne s}|(Qz)_i|^2
 \le \rho\,\|z\|_1\|Qz\|_1
 \le 8\rho U^2=:a.
\]
For large $m$ this implies $|z_s|\ge1-a$. Cauchy--Schwarz on the
remaining coordinates gives $|\langle z,u\rangle|\ge(1-a)|u_s|-\sqrt a$.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\head in {0/{competitor $z$},5.12/{after mixing by $Q$},10.25/{test with $\operatorname{sign}(u)$}}{
 \node[tag] at (\x+1.95,1.95) {\head};}
\foreach \i/\h in {0/1.42,1/.3,2/.16,3/.41,4/.24,5/.07,6/.23,7/.32,8/.12,9/.05}{
 \pgfmathsetmacro{\a}{.23+.385*\i}
 \ifnum\i=0
   \fill[Ocean] (\a,0) rectangle ++(.22,\h);
   \fill[Ocean] (\a+5.12,0) rectangle ++(.22,\h);
 \else
   \fill[Slate!65] (\a,0) rectangle ++(.22,\h);
   \fill[Pine!85] (\a+5.12,0) rectangle ++(.22,{.04+.09*\h});
 \fi}
\draw[guide] (.02,0)--(4.12,0);
\draw[guide] (5.14,0)--(9.24,0);
\node[Ocean] at (.34,-.31) {$s$};
\node[Ocean] at (5.46,-.31) {$s$};
\draw[Pine,thick,dashed] (5.69,.17)--(9.21,.17);
\node[Pine] at (7.46,.63) {$\le\rho\|z\|_1$};
\draw[flow] (4.13,.8)--(4.98,.8);
\draw[flow] (9.35,.8)--(10.21,.8);
\node[align=center] at (12.33,1.05) {$\langle h,z+Pz\rangle$\\[3pt]$=2U\langle z,u\rangle$};
\node[Slate,font=\scriptsize] at (12.33,-.15) {the $I-Q$ term cancels};
\end{tikzpicture}
\captionof{figure}{Schematic coordinate magnitudes. Mixing fixes $s$
and preserves the total squared norm outside it. The other entries
are spread over many more sites than shown. If their sum of magnitudes
is bounded as well, almost all the energy must already be at $s$.}
\label{fig:protect-peak}
\end{plate}

Finally $h=\operatorname{sign}(u)$ is fixed by $Q$. Testing both
vectors by the \emph{same} $h$ cancels the part $z-Qz$, giving
\[
 J(z)\ge |\langle h,z+Pz\rangle|
 =2U|\langle z,u\rangle|\ge2U\big((1-a)|u_s|-\sqrt a\big).
\]
This bound also holds when $J(z)>2U$. Its last factor tends to one.
Together with $\tau\le2\mu$, these estimates give
\[
 \sqrt n\,\tau\to\frac{1+\eta}{p},\qquad
 \sqrt n\,\mu\to\frac{1+\eta}{2p}.
\]
By the energy identity, $n(1-R^2)\to(1+t_0^2)/p^2$. The inequalities
$1-z\le-\log z\le (1-z)/z$ for $0<z\le1$ give
$-4n\log R\to2(1+t_0^2)/p^2$.
Dividing by the two squared limits proves the stated rates.

We have $u_s>0$ eventually and may take
$M=1+(1+\eta)/(2p)$ as a uniform upper bound on $U$ on this tail.
Lemmas~\ref{lem:mix-flat} and~\ref{lem:peak-spread} below supply $Q$
and the claimed bounded eigenbasis, completing the construction.
\end{proof}

To see the optimality claim precisely, fix the dimension and take the
number of blocks to infinity first. A bounded prefactor in a proposed
exponential estimate contributes a vanishing term to the logarithm
per block. Theorem~\ref{thm:trajectory} gives a guaranteed exponent
$2\log(1+\tau^2/H^2)$ per block. The window estimate gives
$(8/H^2)(1-83\mu^{2/3})\mu^2$ for small $\mu$. Increasing either
leading coefficient would contradict the corresponding limit in
Theorem~\ref{thm:sharp-rate} along this sequence.

\subsection{How can the eigenvectors extend across all blocks?}
\label{sec:mix-flat}

We want an operator that mixes coordinates within each block while preserving
its constant vector. Diagonalizing the blocks separately would give
eigenvectors supported on just one block. Since every block carries
the same operator, we can combine corresponding eigenvectors across
blocks without changing their eigenvalues.

\begin{lemma}[A flat eigenbasis off the distinguished site]\label{lem:mix-flat}
Let $m=4^j$ for an integer $j\ge0$ and $n=1+m4^m$. There is a
symmetric orthogonal $Q$ fixing $e_s$ and the indicator of every
block. In particular it fixes all vectors constant on each of
$\{s\},C,D$. For every $z\in\mathbb R^n$,
\[
 |(Qz)_i|\le 2^{-m}\|z\|_1\qquad(i\ne s).
\]
There is an orthonormal eigenbasis $(w_i)$ of $Q$ with $w_s=e_s$ and
\[
 |w_i(x)|=\frac1{\sqrt{n-1}}\qquad(i\ne s,\ x\ne s).
\]
At least $n/8$ members of this basis have eigenvalue $-1$.
\end{lemma}

\begin{proof}
Use the four digits $\{0,1,2,3\}$. A coordinate other than $s$ has
address $(q,x)$, where the $j$ digits of $q$ specify a block and the
$m$ digits of $x$ specify a position in it. Put
\[
 R=\tfrac12\mathbf1\mathbf1^{\mathsf T}-I_4,\qquad
 W=\tfrac12
 \begin{pmatrix}
  1& 1& 1& 1\\
  1& 1&-1&-1\\
  1&-1& 1&-1\\
  1&-1&-1& 1
 \end{pmatrix}.
\]
Here $\mathbf1$ has four entries. The matrix $R$ fixes the constant
direction and negates its orthogonal complement. Thus $R$ is symmetric
and orthogonal. The columns of $W$ are orthonormal by inspection.
Column zero is constant and the other columns have sum zero, so
$RW=W\operatorname{diag}(1,-1,-1,-1)$.

Set $Qe_s=e_s$ and use $R^{\otimes m}$ on every block, with zero
entries between distinct blocks. Tensor products preserve symmetry
and orthogonality, and each row sum within a block is $1^m=1$.
Every entry within that block has magnitude $2^{-m}$.
The triangle inequality gives the claimed estimate even with the
sum of absolute values restricted to the block of $i$.

For a block frequency $p$ and an internal frequency $u$, of lengths
$j$ and $m$ respectively, take the column
\[
 w_{p,u}(s)=0,\qquad
 w_{p,u}(q,x)=
 \underbrace{\prod_{\ell=1}^j R_{q_\ell p_\ell}}_{\text{block coefficient}}
 \ \underbrace{\prod_{\ell=1}^m W_{x_\ell u_\ell}}_{\text{within-block eigenvector}} .
\]
The empty product for $j=0$ is one. Applying $Q$ multiplies each
block of this column by the same sign
$(-1)^{\#\{\ell:u_\ell\ne0\}}$. Summing the product of two columns
over all addresses factors into $j+m$ inner products of columns of
$R$ or $W$. The result is one for identical frequencies and zero
otherwise. Together with $e_s$ these $4^{j+m}=n-1$ columns form
the required basis, since $2^{-(j+m)}=1/\sqrt{n-1}$.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\node[anchor=west,Slate] at (0,2.17) {frequency digits};
\node[anchor=west,Slate] at (5.25,2.17) {block $q$};
\node[anchor=west,Slate] at (8.05,2.17) {first four signs in each block};
\node[Ocean] at (.55,1.57) {$p$};
\node[Ember] at (2.85,1.57) {$u$};
\draw[Ocean,thick,fill=Ocean!7] (.2,.5) rectangle (.9,1.2);
\node[Ocean] at (.55,.85) {$0$};
\foreach \x/\v in {1.45/1,2.15/2,2.85/0,3.55/3}{
 \draw[Ember,thick,fill=Ember!6] (\x,.5) rectangle ++(.7,.7);
 \node[Ember] at (\x+.35,.85) {$\v$};}
\draw[Ember,->,thick] (2.85,.45)--(2.85,-.15);
\node[Ember] at (2.85,-.45) {three nonzero digits};
\node[Ember] at (2.85,-.95) {eigenvalue $-1$};
\foreach \q/\coef/\sgn in {0/-/-1,1/+/1,2/+/1,3/+/1}{
 \pgfmathsetmacro{\y}{1.52-.77*\q}
 \node at (5.85,\y) {$\q$};
 \node[Ocean] at (7.1,\y) {$\coef$};
 \draw[guide,->] (7.4,\y)--(8,\y);
 \foreach \i/\v in {0/1,1/1,2/-1,3/-1}{
  \pgfmathtruncatemacro{\val}{\sgn*\v}
  \ifnum\val=1
   \draw[fill=Pine!10,draw=Pine] (8.65+.95*\i,\y) circle (.26);
   \node[Pine] at (8.65+.95*\i,\y) {$+$};
  \else
   \draw[fill=Rose!8,draw=Rose] (8.65+.95*\i-.26,\y-.26) rectangle ++(.52,.52);
   \node[Rose] at (8.65+.95*\i,\y) {$-$};
  \fi}
 \node[Slate] at (12.6,\y) {$\cdots$};}
\node[Ocean] at (7.1,-1.47) {$\operatorname{sgn}R_{q0}$};
\node[Slate] at (10.58,-1.47) {$x=(0,0,0,0),\ldots,(3,0,0,0)$};
\end{tikzpicture}
\captionof{figure}{One column for $j=1$, $m=4$. Varying the first
internal digit gives the pattern $+,+,-,-$ from column one of $W$.
The negative coefficient in block zero reverses all four signs.
Every nonzero entry has magnitude $1/32$. The operator acts within
each block, so all four copies retain the same eigenvalue.}
\label{fig:tensor-column}
\end{plate}

Finally fix $p$ and the last $m-1$ digits of $u$. If the latter digits have an even
number of nonzero entries, set $u_1=1$, and otherwise set $u_1=0$.
This selects a distinct negative column for each such choice. Their
number is $4^j4^{m-1}=(n-1)/4\ge n/8$.
\end{proof}

\leanlabel{Kashin/PeakMixFlat.lean \quad The two groups contain $a$ and $b$ blocks}
\begin{Verbatim}[breaklines=true,commandchars=\\\{\}]
theorem exists_mix_flat \{n m a b j : ℕ\} (hm : 1 ≤ m) (hj : a+b = 4^j) (hn : n = 1+(a+b)*4^m) :
    ∃ (s : Fin n) (C : Finset (Fin n))
      (Q : EuclideanSpace ℝ (Fin n) \ensuremath{\simeq_{\mathrm{li}}}[ℝ] EuclideanSpace ℝ (Fin n)),
      s \ensuremath{\notin} C ∧ C.card = a*4^m ∧ Mix s Q (1/2^m) ∧
      (∀ z : EuclideanSpace ℝ (Fin n),
        (∀ i j, i ≠ s → j ≠ s → (i ∈ C ↔ j ∈ C) → z i = z j) → Q z = z) ∧ Nonempty (TailBasis s Q) := by
\end{Verbatim}
Here \texttt{Mix} records the involution, the fixed coordinate and
the row bound. The field \texttt{numerous} of \texttt{TailBasis}
counts the negative columns. The declaration allows any $m\ge1$
independently of $a+b=4^j$. We use $a+b=m$.

\subsection{Can the exceptional coordinate be spread over an eigenbasis?}
\label{sec:peak-spread}

The direction $u$ determines the trajectory, so changing it would
change the example. There is still freedom to choose an orthonormal
basis inside each eigenspace of $P$. We use this freedom twice.
First we place $u$ in an eigenbasis while controlling all the other
vectors. Then we distribute its contribution over many vectors with
the same eigenvalue.

\begin{lemma}[A uniformly bounded eigenbasis]\label{lem:peak-spread}
Let $n\ge2$. Suppose the orthogonal involution $Q$ has an orthonormal
eigenbasis $(w_i)$ with $w_s=e_s$, $Qe_s=e_s$ and
$|(w_i)_j|=1/\sqrt{n-1}$ for $i,j\ne s$. Suppose at least $n/8$ of
these eigenvectors have eigenvalue $-1$. Let $Qu=u$, $\|u\|=1$,
$u_s\ge0$ and $\|u\|_1\le M$. Then
\[
 Pz=2\langle z,u\rangle u-Qz
\]
has an orthonormal eigenbasis $(b_i)$ satisfying
\[
 \sqrt n\, |(b_i)_j|\le 4+3(2+4M)\qquad\text{for every }i,j.
\]
In particular, taking the $b_i^{\mathsf T}$ as the rows of $F$ gives
$P=F^{\mathsf T}\operatorname{diag}(\varepsilon)F$ with
$\varepsilon_i\in\{-1,1\}$.
\end{lemma}

\needspace{11\baselineskip}
\leanlabel{Kashin/PeakEigen.lean \quad The data of the initial basis are in TailBasis}
\begingroup
\def\peakIso{\ensuremath{\simeq_{\mathrm{li}}}}
\begin{Verbatim}[commandchars=\\\[\]]
theorem bounded_peak {n : ℕ} {s : Fin n}
    {Q : EuclideanSpace ℝ (Fin n) \peakIso[][ℝ] EuclideanSpace ℝ (Fin n)}
    (W : TailBasis s Q) (u : EuclideanSpace ℝ (Fin n)) (hu : ‖u‖ = 1)
    (hs : 0 ≤ u s) (hi : Function.Involutive Q) (hf : Q u = u)
    (hn : 2 ≤ n) {M : ℝ} (hm : (∑ i, |u i|) ≤ M) :
    BoundedEigen (peakP u Q hu hi hf) (4+3*(2+4*M)) := by
\end{Verbatim}
\endgroup

\begin{proof}
\emph{Move the exceptional axis.}
Set $h=u+e_s$. Its squared norm is $2(1+u_s)$, so
\[
 Tz=\frac{\langle z,h\rangle}{1+u_s}\,h-z
\]
fixes the line through $h$ and negates its orthogonal complement.
This orthogonal reflection sends $e_s$ to $u$. Since $Qh=h$ and
$Q$ is orthogonal, $\langle Qz,h\rangle=\langle z,h\rangle$ and
$T$ commutes with $Q$. The vectors $v_i=Tw_i$ therefore retain their
$Q$-eigenvalues. Now $v_s=u$ is fixed by $P$, while $v_i\perp u$ for
$i\ne s$ gives $Pv_i=-Qv_i$. Thus
\[
 S=\{s\}\cup\{i:Qw_i=-w_i\}
\]
indexes vectors in the positive eigenspace of $P$, and $|S|\ge n/8$.

For $i\ne s$, orthogonality gives $(w_i)_s=0$. Hence
$\sqrt n\|w_i\|_\infty\le\sqrt{n/(n-1)}\le2$ and
\[
 \sqrt n\,|\langle w_i,h\rangle|
 =\sqrt n\,|\langle w_i,u\rangle|\le 2M .
\]
Since $1+u_s\ge1$ and $\|h\|_\infty\le2$, the formula for $T$ gives
$\sqrt n\|v_i\|_\infty\le 2+4M$ for every $i\ne s$.
Only the column $v_s$ still needs attention.

\emph{Choose the mixing matrix.}
Let $N=2^b$ be the largest power of two at most $|S|$. Choose $N$
indices of $S$ including $s$. In a linear combination of their
vectors we want the coefficient of $v_s$ to be $1/\sqrt N$, while
the other coefficients should have bounded sum of absolute values.
These are a row condition and a column condition on the same matrix.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\begin{tikzpicture}[x=.51cm,y=.48cm,font=\small,>=Stealth]
\foreach \i in {0,...,7}{
 \foreach \j in {0,...,7}{
  \draw[guide] (\j,-\i) rectangle ++(1,-1);}}
\foreach \row/\start/\width/\kind in
 {0/0/8/0,1/0/8/1,2/0/4/1,3/4/4/1,4/0/2/1,5/2/2/1,6/4/2/1,7/6/2/1}{
 \pgfmathtruncatemacro{\last}{\start+\width-1}
 \foreach \j in {\start,...,\last}{
   \pgfmathtruncatemacro{\negflag}{\kind*(2*(\j-\start)>=\width)}
   \ifnum\negflag=1
    \fill[Ember!14] (\j+.03,-\row-.03) rectangle ++(.94,-.94);
    \node[Ember] at (\j+.5,-\row-.5) {$-$};
   \else
    \fill[Ocean!12] (\j+.03,-\row-.03) rectangle ++(.94,-.94);
    \node[Ocean] at (\j+.5,-\row-.5) {$+$};
   \fi}}
\node[anchor=east,Ocean] at (-.2,-.5) {$v_s$};
\node[anchor=east,Slate] at (-.2,-1.5) {$8$};
\node[anchor=east,Slate] at (-.2,-3) {$4$};
\node[anchor=east,Slate] at (-.2,-6) {$2$};
\draw[Slate] (-.12,-2.08)--(-.12,-3.92);
\draw[Slate] (-.12,-4.08)--(-.12,-7.92);
\draw[Pine,very thick,rounded corners=1.2pt] (7,.08) rectangle (8,-8.08);
\node[Pine,above] at (7.5,.13) {one new vector};
\foreach \row/\lev in {0/8,1/8,3/4,7/2}{
 \draw[Pine,->] (8.05,-\row-.5)--(8.75,-\row-.5);
 \node[anchor=west,Pine] at (8.88,-\row-.5) {$1/\sqrt{\lev}$};}
\node[anchor=west,Ink] at (14,-1) {Column sum for $N=8$};
\node[anchor=west] at (14,-3) {$\displaystyle
 \frac{2}{\sqrt8}+\frac{1}{\sqrt4}+\frac{1}{\sqrt2}$};
\node[anchor=west,Slate] at (14,-5.2) {At the next doubling};
\node[anchor=west] at (14,-7) {$\displaystyle
 \frac1{\sqrt8}\ \longrightarrow\ \frac{2}{\sqrt{16}}$};
\end{tikzpicture}
\captionof{figure}{An eight-column Haar matrix, shown by signs with
zeros left blank. Below the constant row, the labels on the left give
the support sizes. At each size a column meets exactly one contrast.
Doubling replaces the old constant entry by two smaller entries and
keeps all its earlier contrasts.}
\label{fig:peak-haar}
\end{minipage}
\end{center}

Build an orthogonal matrix $H_N$ with constant first row $1/\sqrt N$
and column sums of absolute values at most $3-2/\sqrt N$.
For $N=1$ take $[1]$. For the doubling step put two copies of $H_N$
on the diagonal. Replace the two constant rows by their sum and
difference, each divided by $\sqrt2$. This orthogonal row operation
creates a constant row of size $1/\sqrt{2N}$ and a contrast of the
same magnitude with opposite signs on the two halves.
In any one column the sum of absolute values increases by
$2/\sqrt{2N}-1/\sqrt N$. Its new bound is therefore
\[
 3-\frac{3}{\sqrt N}+\frac{2}{\sqrt{2N}}
 \le 3-\frac{2}{\sqrt{2N}},
\]
where the inequality is $2\sqrt2\le3$. This proves both conditions
at every size.

\emph{Mix within a single eigenspace.}
List the selected indices as $i_1=s,i_2,\ldots,i_N$ and set
$b_{i_j}=\sum_{a=1}^N(H_N)_{aj}v_{i_a}$. Keep $b_i=v_i$ elsewhere.
The new vectors are orthonormal by column orthogonality of $H_N$
and remain orthogonal to every untouched vector. Each mixed vector
is fixed by $P$. The constant row and $\|u\|_\infty\le1$ give
\[
 \sqrt n\,\|b_{i_j}\|_\infty
 \le \sqrt{\frac nN}+(2+4M)\sum_{a=2}^N |(H_N)_{aj}|
 \le 4+3(2+4M),
\]
because $n\le8|S|<16N$. The untouched vectors already satisfy the
smaller bound $2+4M$. This proves the claim for the entire basis.
\end{proof}

\section{Can the greedy factors compete with the best code for this input?}
\label{sec:pointwise}

A bound in terms of \(K_*\|x\|\) allows the worst input to set the price
of every decomposition. Can we instead use the price \(T(x)\) of the
particular input? The distinction persists even when the algorithm runs
to convergence.

\begin{theorem}[Pointwise separation]\label{thm:pointwise}
For every \(B>0\) and \(N\ge1\) there are \(n\ge N\), a symmetric
orthogonal \(P\) of order \(n\), and a nonzero input \(x\) such that the
limiting \(AABB\) factors satisfy
\[
 M(u_\infty,v_\infty)> B\,T(x).
\]
The same strict inequality holds at every sufficiently late block boundary.
One can require that every coordinate used to select a sign be nonzero
at every finite step. Alternatively, with the convention
\(\operatorname{sign}(0)=+1\), the comparison code can have the form
\(x=z-Pz\), \(z_i\in\{0,h\}\), with \(M(u_\infty,v_\infty)>B\sqrt n\,h\).
\end{theorem}

\leanlabel{Kashin/PointNoTies.lean \quad The version without ties}
\begin{Verbatim}[breaklines=true]
theorem pointwise_strict (B : ℝ) (N : ℕ) :
    ∃ d : ℕ, ∃ _ : NeZero d, N ≤ d ∧
      ∃ (P : Pair d) (x z w : Vec d) (h : ℝ) (X U V : ℕ → Vec d) (f g : Vec d) (i : Fin d),
        StrictExample P x z w h X U V f g i B := by
\end{Verbatim}
Here Lean's \(d\) denotes the ambient dimension \(n\).
The predicate \texttt{StrictExample} includes the following fields.
The field parameter \texttt{C} is bound to \(B\), and \texttt{g} denotes the limit of the second factor \(V\).
\begin{Verbatim}[breaklines=true]
  code : ∀ j, |z j| ≤ h ∧ |w j| ≤ h
  joint : x = z + P w
  greedy : AABB P x X U V
  no_ties : Strict P X U V
\end{Verbatim}
\begin{Verbatim}[breaklines=true]
  large : C*h < |g i|
\end{Verbatim}

\subsection{One coordinate where many directions agree}

Start with the first three rows of the following orthogonal matrix.
Each displayed sign stands for \(1/2\) or \(-1/2\).
All three selected rows have a plus in the last column.

\begin{plate}
\begin{tikzpicture}[x=.76cm,y=.66cm]
\foreach \i in {0,1,2,3}{
 \foreach \j in {0,1,2,3}{
  \ifnum\i=3
   \node[Slate] at (\j,-\i) {\ifnum\i=\j $-$\else $+$\fi};
  \else
   \ifnum\i=\j
    \fill[Ember!15] (\j-.43,-\i-.43) rectangle (\j+.43,-\i+.43);
    \node[Ember] at (\j,-\i) {$-$};
   \else
    \fill[Ocean!10] (\j-.43,-\i-.43) rectangle (\j+.43,-\i+.43);
    \node[Ocean] at (\j,-\i) {$+$};
   \fi
  \fi
 }
}
\draw[Pine,very thick] (2.51,.5) rectangle (3.49,-2.5);
\draw[flow] (3.9,-1)--(5.2,-1);
\node[above,tag] at (4.55,-.8) {add};
\foreach \j/\h in {0/.5,1/.5,2/.5,3/1.5}{
 \filldraw[fill=Ocean!12,draw=Ocean] (5.8+\j,-2.5) rectangle ++(.76,2*\h);
 \node[below] at (6.18+\j,-2.5) {\ifnum\j=3 $\tfrac32$\else $\tfrac12$\fi};
}
\draw[thick,dashed,Ember] (5.5,-.5)--(10.1,-.5);
\node[right,Ember] at (10.1,-.5) {all-ones code};
\draw[->,thick,Pine] (10.1,.42)--(9.62,.42);
\node[anchor=west,Pine] at (10.1,.42) {common peak};
\node[align=left,anchor=west] at (10.1,-2.05) {after \(k\) tensor factors\\the peak is \((3/2)^k\)};
\end{tikzpicture}
\captionof{figure}{The sum of the three selected rows and the all-ones
vector have the same inner product with each selected row, namely one.
Their difference is perpendicular to all three. Tensor products amplify
the discrepancy at the outlined coordinate.}
\label{fig:point-table}
\end{plate}

Take all \(k\)-fold tensor products of the selected rows, \(k\ge1\).
This gives \(m=3^k\) orthonormal vectors \(r_i\) in \(W=\mathbb R^d\),
\(d=4^k\), indexed from \(0\) to \(m-1\). Each has entries
\(\pm1/\sqrt d\), sum one, and value \(1/\sqrt d\) at the all-last
coordinate \(*\). All three properties follow by multiplying the
corresponding one-factor identities. For \(z_0=\mathbf1\in W\),
\[
 \langle z_0,r_i\rangle=1,\qquad
 w=e_*-\frac1{\sqrt d}\sum_i r_i,\qquad
 w\perp r_i,\quad \|w\|\le1 .
\]
Thus \(w\) measures the part of the peak that the \(r_i\) alone cannot
predict. We will force the greedy second factor to have large negative
coefficients on all the \(r_i\), while keeping its component against
\(w\) bounded by one.

\subsection{Realizing the two full cubes}

Adjoin \(m\) orthonormal vectors \(e_i\) perpendicular to \(W\).
For \(0<s_i<1\) set \(c_i=\sqrt{1-s_i^2}\).
On each plane \(\operatorname{span}(r_i,e_i)\) define
\[
 P_0 r_i=c_i r_i+s_i e_i,\qquad P_0 e_i=s_i r_i-c_i e_i .
\]
Take \(P_0=I\) on the remaining directions. In these reduced coordinates
our input is \(x_0=z_0-P_0 z_0\). Its \(e_i\) coordinate is \(-s_i\).
The equality \(x_0=(I-P_0)\sum_i r_i\) exhibits a second exact code
whose peak is already \((3/2)^k\).

To control how the algorithm chooses between these codes, replace each
visible coordinate in \(W\) by \(L\) equal copies divided by \(\sqrt L\).
Keep each extra coordinate single. This defines an isometry \(J\)
into dimension \(n=dL+m\). Put
\[
 P=I+J(P_0-I)J^{\mathsf T}.
\]
It acts by \(P_0\) on the copy-constant subspace and by the identity on
its orthogonal complement, so it is symmetric and orthogonal.
The input \(Jx_0=Jz_0-PJz_0\) admits the two-level comparison code
with \(h=1/\sqrt L\).

\begin{plate}
\begin{tikzpicture}[x=.86cm,y=.7cm]
\foreach \i/\lab/\col in {0/1/Ocean,1/2/Ocean,2/3/Ocean,3/4/Ocean,4/{e_i}/Ember}{
 \node[draw=\col,fill=\col!8,minimum width=8mm,minimum height=5mm] at (0,-\i) {\(\lab\)};
 \ifnum\i<4
  \draw[flow] (.65,-\i)--(2,-\i);
  \foreach \j in {0,1,2,3}{
   \draw[Ocean,fill=Ocean!10] (2.25+.72*\j,-\i-.32) rectangle ++(.6,.64);
  }
 \else
  \draw[flow] (.65,-\i)--(2,-\i);
  \draw[Ember,fill=Ember!18] (2.25,-\i-.32) rectangle ++(.6,.64);
 \fi
}
\node[above,tag] at (3.63,.38) {\(L\) equal copies};
\node[right,Ember] at (3.15,-4) {one copy};
\draw[Ocean,thick,decorate,decoration={brace,amplitude=4pt}] (5.2,.3)--(5.2,-3.3);
\node[anchor=west,Ocean] at (5.52,-1.5) {sign weight \(\sqrt{L/n}\)};
\begin{scope}[shift={(12.55,-2)},x=.7cm,y=.7cm]
 \draw[->,Ink] (-.4,0)--(2.3,0) node[right] {\(r_i\)};
 \draw[->,Ink] (0,-1.9)--(0,2.1) node[above] {\(e_i\)};
 \draw[->,very thick,Ocean] (0,0)--(1.6,1.2) node[right] {\(P_0r_i\)};
 \draw[->,very thick,Ember] (0,0)--(1.2,-1.6) node[right] {\(P_0e_i\)};
 \draw[dashed,Pine] (1.6,1.2)--(1.6,0) node[midway,right] {\(s_i\)};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Left, a sign step on the full cube pulls back to a
visible weight \(\sqrt{L/n}\) and a single-coordinate weight \(1/\sqrt n\).
Right, the reflection couples a visible row to its extra coordinate.
A small \(s_i\) makes this coordinate hard to read through the other cube.}
\label{fig:point-copy}
\end{plate}

At zero choose the plus sign. All copies therefore receive identical
signs, so every step remains in the image of \(J\). In the current
dictionary frame let \(y\) denote the reduced residual. Its sign atom has
visible entries \(\pm1/\lambda\) and extra entries \(\pm1/\sqrt n\), where
\(\lambda=\sqrt{n/L}\). Its norm is one and its greedy coefficient is
\[
 a=\lambda^{-1}\|y_W\|_1+n^{-1/2}\sum_i|\langle y,e_i\rangle|.
\]
The change of frame after each pair of steps is \(P_0\).
Write \(R=\|y\|\) at a block boundary and \(\ell\) for the sum of all
preceding step lengths. Use \(u,v\) for the reduced factors, so
\(x_0=u+P_0v+y\) at that boundary. We allow a slightly perturbed start
\(y_0\) with \(\|y_0\|\le\|x_0\|\) and \(\|x_0-y_0\|\le\delta\).
For this bookkeeping only, initialize \(u=x_0-y_0\), \(v=0\).
The actual first factor is \(u-(x_0-y_0)\).

\subsection{A block must reveal one scale}

Choose \(\delta\le1\) and \(L\) so that \(m/L\le\delta\) and
\(1/\sqrt n\le\delta\). We will decrease \(\delta\) after fixing the
\(s_i\). At each block boundary
\[
 \|v\|\le\ell,\qquad
 |u_{e_i}|+|v_{e_i}|\le\delta(1+\ell).
\]
Here subscripts denote coordinates in the indicated direction.
Assuming \(\delta(1+\ell)\le s_i/8\), the \(e_i\) coordinate of the
reconstruction gives
\begin{equation}\label{eq:point-hidden}
 |-s_i-s_i\langle v,r_i\rangle-y_{e_i}|
  =|u_{e_i}-c_i v_{e_i}|\le s_i/8 .
\end{equation}
Consequently \(|y_{e_i}|\le4(1+\ell)s_i\).

Let \(a_1,\ldots,a_4\) be the step lengths of this block, \(a=\sum a_j\),
and \(R'\) the next norm. Set
\[
 D_0=d+m+1,\qquad W_0=8+2\sqrt d,\qquad D=8D_0W_0.
\]
Every visible coordinate of \(y\) is at most \(W_0a\) in absolute value,
since \(\lambda\le2\sqrt d\).
Moreover, \(|\langle y,r_i\rangle|\le2a_1\) by flatness of \(r_i\).
The third step tests \(P_0 y\) after a displacement of norm at most
\(a_1+a_2\). Hence \(|\langle P_0y,r_i\rangle|\le2a_3+a_1+a_2\).
Subtracting \(c_i\langle y,r_i\rangle\) gives
\begin{equation}\label{eq:point-see}
 s_i |y_{e_i}|\le6a .
\end{equation}

Assume \(s_0\ge s_i\) for all \(i\). There is an index \(i\) with
\begin{equation}\label{eq:point-drive}
 R\le D(1+\ell)s_i,\qquad 8s_i R\le Da,\qquad
 a s_i\le D(R-R').
\end{equation}
Indeed, use \(R\le D_0\|y\|_\infty\). If an extra coordinate is largest,
choose its index and use the last two bounds on that coordinate.
If a visible coordinate is largest, choose \(i=0\). Then \(R\le D_0W_0a\)
and \(R\le\|x_0\|\le 2ms_0\), since each \(r_i-P_0r_i\) has norm
at most \(2s_i\). For the last inequality in~\eqref{eq:point-drive},
use \(a^2\le4(R^2-R'^2)\le8R(R-R')\) and cancel \(R\) when positive.
At \(R=0\) the block is stationary.

\subsection{Bounding the total length without counting the blocks}

The first bound in~\eqref{eq:point-drive} involves \(\ell\) itself.
To close the estimate, assign each scale a finite allowance \(H_i\).
The later scales can have much larger allowances, but they become
available only at smaller residual norms. Set
\[
 H_i=[D^2(m+1)]^{i+1},\qquad H=\sum_i H_i,
 \qquad U(R)=\sum_i\bigl(H_i-\min\{H_i,DR/s_i\}\bigr).
\]
Then \(H_i\ge D^2(1+\sum_{j<i}H_j)\), by bounding each earlier term
by \([D^2(m+1)]^i\). Choose the \(s_i\) decreasing so fast that
\(H_i s_i\) is nonincreasing, and require
\(\delta(1+H)\le\min_i s_i/8\).

\begin{lemma}\label{lem:point-length}
At every block boundary \(\ell\le U(R)\le H\).
\end{lemma}
\begin{proof}
Initially \(\ell=0\). Assume the claim at the current boundary.
Then~\eqref{eq:point-hidden} applies. Take \(i\) from~\eqref{eq:point-drive}.
If \(DR>H_i s_i\), all summands of \(U\) from \(i\) onward vanish.
This would give
\(DR\le D^2(1+\sum_{j<i}H_j)s_i\le H_i s_i\), a contradiction.
Thus \(DR\le H_i s_i\). As \(R\) falls to \(R'\), the \(i\)-th summand
increases by \(D(R-R')/s_i\ge a\). All other summands are nondecreasing.
This proves the induction.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=1cm,y=.72cm]
 \draw[->,Ink] (-.2,0)--(8.1,0) node[right] {\(R\)};
 \draw[->,Ink] (0,-.15)--(0,4.05);
 \draw[Ocean,very thick] (0,3.5)--(6.8,0)--(7.8,0);
 \draw[Ember,very thick,dashed] (0,3.9)--(2.8,0)--(7.8,0);
 \node[below,Ocean] at (6.8,0) {\(H_i s_i/D\)};
 \node[below,Ember] at (2.8,0) {\(H_{i+1}s_{i+1}/D\)};
 \draw[guide,dashed] (4,0)--(4,1.441);
 \draw[guide,dashed] (5.7,0)--(5.7,.566);
 \draw[flow] (5.7,.566)--(4,1.441);
 \draw[Pine,thick] (4,1.441)--(5.7,1.441)--(5.7,.566);
 \node[above,Pine] at (4.85,1.44) {\(R-R'\)};
 \node[right,Pine] at (5.7,1.1) {\(\ge a\)};
 \node[anchor=west,Ocean] at (8.65,3.23) {scale \(i\)};
 \node[anchor=west,Ember] at (8.65,2.43) {next scale \(i+1\)};
 \node[anchor=west,align=left] at (8.65,1.08) {Moving left adds\\to \(U(R)\).};
\end{tikzpicture}
\captionof{figure}{Two summands of \(U\), drawn schematically.
The current block moves left along a sloping segment. The vertical gain
covers its whole length while the dashed summand is still zero.}
\label{fig:point-allowance}
\end{plate}

\subsection{How much can a step change the unexplained part of the peak?}

For a fixed plane \(i\) track the energy outside it,
\[
 F_i(y)=\|y\|^2-\langle y,r_i\rangle^2-\langle y,e_i\rangle^2.
\]
It is nonnegative and unchanged by \(P_0\).
Consider one step \(y\mapsto y'\) in its own frame, of length \(t\).
Write \(p=\langle y,r_i\rangle\), \(p'=\langle y',r_i\rangle\),
\(z=|\langle y-y',w\rangle|\), and \(\sigma=8\sqrt d\,\delta\).
We claim
\begin{equation}\label{eq:point-trans}
 E_i:=F_i(y)-F_i(y')+2\sigma t\ge(p')^2,\qquad
 z^2\le E_i+2pp'.
\end{equation}
Indeed, \(\sqrt d\,|p|\le\|y_W\|_1\le\lambda t\) gives
\(|p|\le2t\) and \(p^2\le t^2+\sigma t\), using
\(\lambda^2=d+m/L\), \(m/L\le\delta\), and
\(t\le\|y\|\le\|x_0\|\le2\sqrt d\).
The extra coordinate changes by at most \(\delta t\), so its squared
value decreases by at most \(4\sqrt d\,\delta t\).
Substitution of \(\|y\|^2-\|y'\|^2=t^2\) gives the first inequality.
For the second, \(w\perp r_i\) and \(\|w\|\le1\) give
\(z^2\le t^2-(p-p')^2\), which implies the stated bound.

Fix \(0<\varepsilon\le1\). If \(z>\varepsilon t\), then
\[
 E_i\ge(\varepsilon^2/8)^2 t^2.
\]
Otherwise a smaller \(E_i\) would imply \(|p'|<\varepsilon^2t/8\),
and~\eqref{eq:point-trans} would force \(z^2<\varepsilon^2t^2\).
This estimate holds for every plane, even while the algorithm changes
frames.

At a block boundary put \(G_i=F_i(y)+2\sigma(H-\ell)\). These quantities
are nonnegative by Lemma~\ref{lem:point-length}, and the drop
\(G_i-G_i'\) equals the sum of the four \(E_i\)'s.
Let \(Z=|\langle v'-v,w\rangle|\). Only the last two steps change \(v\).
If \(Z>2\varepsilon a\), one of those two steps has \(z>\varepsilon a\).
Since \(z\le t\le a\), this implies \(t>\varepsilon a\) and hence
\begin{equation}\label{eq:point-expensive}
 G_i-G_i'\ge\gamma a^2\quad\text{for every }i,\qquad
 \gamma=(\varepsilon^2/8)^2\varepsilon^2 .
\end{equation}

\subsection{Separating the scales}

Our target is \(|\langle v,w\rangle|\le1\) on every prefix ending at a
block boundary. The blocks with \(Z\le2\varepsilon a\) contribute at
most \(2\varepsilon H\). We will pay for each remaining block using one
of three decreasing quantities, with at most \(b\) available per quantity
and per plane. Take
\[
 \varepsilon=\frac1{4(1+H)},\qquad b=\frac1{6(m+1)},\qquad
 K=\frac{(1+H)^2}{b},\qquad l=\frac{b}{D^2}.
\]
Thus \(2\varepsilon H+3mb\le1\).
First choose \(q>0\) so small that
\[
 [D(4K+1+H)q]^2\le b\gamma l/2.
\]
Choose the scales \(s_i\le q\) with \(s_j\le q s_i\) for \(i<j\).
We can enforce all previous requirements by taking \(s_i=\xi^{i+1}\)
with
\[
 0<\xi\le\min\{q,\,[D^2(m+1)]^{-1},\,[2(m+1)]^{-1}\}.
\]
Finally decrease \(\delta>0\) to satisfy the previous bounds and
\(2\sigma H\le b\gamma l\,s_i^2/2\) for every \(i\), and take \(L\)
large enough. These choices depend only on \(k\), apart from the freedom
to increase \(L\).

\begin{lemma}\label{lem:point-off}
If \(a\le4K s_i^2\), then \(G_i\le b\gamma l\,s_i^2\).
\end{lemma}
\begin{proof}
Write \(U_0=4K+1+H\). Every coordinate of \(y\) except \(y_{e_i}\)
has absolute value at most \(W_0U_0q s_i\).
For visible coordinates use \(W_0a\) and \(s_i\le q\).
For \(j>i\) use \(4(1+H)s_j\le4(1+H)q s_i\).
For \(j<i\),~\eqref{eq:point-see} gives
\[
 |y_{e_j}|\le6a/s_j\le24K s_i^2/s_j\le24Kq s_i.
\]
Deleting the \(e_i\) coordinate therefore leaves norm at most
\(D_0W_0U_0q s_i\le DU_0q s_i\). Its square bounds \(F_i\).
The definitions of \(q\) and \(\delta\) bound this square and the
correction \(2\sigma(H-\ell)\) by \(b\gamma l\,s_i^2/2\) each.
\end{proof}

\begin{lemma}\label{lem:point-witness}
At every block boundary, \(|\langle v,w\rangle|\le1\).
\end{lemma}
\begin{proof}
For each \(i\), cap each of the following three quantities at \(b\),
using \(t\mapsto\min(b,t)\). Before capping they are
\[
 \frac{DR}{s_i},\qquad
 \frac{R^2}{K s_i^2},\qquad
 \frac{G_i}{\gamma l s_i^2}.
\]
All are nonincreasing. For a block with \(Z>2\varepsilon a\), choose
\(i\) from~\eqref{eq:point-drive}. We show that one quantity starts
below or at its cap and drops by at least \(a\ge Z\).

If \(R\le Dl s_i\), the first quantity is at most \(D^2l=b\) and
the last inequality in~\eqref{eq:point-drive} gives its drop.
If \(a>4K s_i^2\), use the second quantity. It starts at most
\(H_i^2/K\le b\) by the proof of Lemma~\ref{lem:point-length},
and \(R^2-R'^2\ge a^2/4\) gives the drop.
In the remaining case \(R>Dl s_i\) and \(a\le4K s_i^2\).
The third quantity starts below its cap by Lemma~\ref{lem:point-off}.
Since \(a\ge s_i R/D\ge l s_i^2\),~\eqref{eq:point-expensive}
gives the required drop.

Each capped quantity can decrease by at most \(b\) in total.
Adding the small contributions \(2\varepsilon a\) from the other blocks
bounds \(\sum Z\) by \(3mb+2\varepsilon H\le1\). Initially \(v=0\),
which proves the claim.
\end{proof}

\subsection{The peak and the removal of ties}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise}]
The total length is bounded by \(H\), so both factors converge and
the block lengths tend to zero. The second inequality
in~\eqref{eq:point-drive} gives \(R\to0\) because the finitely many
\(s_i\) have positive minimum. The intermediate residuals have
nonincreasing norm, so the entire run gives an exact limiting decomposition.
Passing to the limit in~\eqref{eq:point-hidden} yields
\(\langle v_\infty,r_i\rangle\le-7/8\) for every \(i\).
Lemma~\ref{lem:point-witness} now controls the only remaining contribution
at the distinguished coordinate. We obtain
\[
 |(v_\infty)_*|
 =\left|\langle v_\infty,w\rangle+
      \frac1{\sqrt d}\sum_i\langle v_\infty,r_i\rangle\right|
 \ge \frac{7m}{8\sqrt d}-1
 =\frac78(3/2)^k-1 .
\]
Here \(v_\infty\) is still in reduced coordinates.
Choose \(k\) large enough that the right side exceeds \(2B\) and \(m\ge N\).
Each physical copy of the peak has magnitude greater than \(2B/\sqrt L\).
For \(y_0=x_0\) this already proves the two-level version.
By convergence, the same strict threshold holds after every sufficiently
late block.

For the version without ties, we use the freedom to increase \(L\).
There are only finitely many reduced sign patterns. Before normalization
their atoms are
\[
 a_\sigma(L)=\sqrt L\,p_\sigma+q_\sigma ,
\]
where \(p_\sigma\) has signs on \(W\) and zeros elsewhere, and
\(q_\sigma\) has signs on the extra coordinates and zeros on \(W\).
Let \(S\) be either \(I\) or \(P_0\). For any two patterns,
\(\langle a_\tau(L),S a_\sigma(L)\rangle\) is a quadratic polynomial
in \(\sqrt L\). Its constant term is a sum of \(m\) signs for \(S=I\),
or a signed sum of \(c_i\) for \(S=P_0\). The first sum has absolute
value at least one by oddness of \(m\). In the second, replacing each
\(c_i\) by one changes the sum by at most
\(\sum_i(1-c_i)\le\sum_i s_i\le m/(2(m+1))\).
Both constant terms are therefore nonzero. Likewise the \(e_i\)
coordinate of \(S a_\sigma(L)\) is linear in \(\sqrt L\), with constant
term \(\pm1\) or \(\pm c_i\).
Avoiding finitely many roots ensures that every such inner product
and every such extra coordinate is nonzero. In particular no transformed
atom is parallel to any coordinate axis, since \(m\ge3\).

For a prescribed sequence of signs, each step is projection onto the
orthogonal complement of its unit atom followed by a frame change \(S\).
After any nonempty word the image of this linear map is the full last
hyperplane in the new frame. For the induction, let the preceding
hyperplane have normal \(b\) and the next unit atom be \(a\).
For any \(y\perp a\) the vector
\[
 y-\frac{\langle y,b\rangle}{\langle a,b\rangle}a
\]
lies in \(b^\perp\) and projects to \(y\). The denominator is nonzero
by the polynomial argument. The next frame change preserves the assertion.
Thus no coordinate functional vanishes identically on the image, including
for the empty word. Each possible tie excludes a proper linear hyperplane
of initial vectors. The Baire category theorem makes the complement of
their countable union dense.

Choose a vector \(y_0\) in that complement with
\(\|y_0\|<\|x_0\|\) and
\(\|y_0-x_0\|<\min(\delta,1/\sqrt L)\).
Such vectors exist since \(x_0\ne0\) and the indicated open balls
intersect. Every physical coordinate of \(Jy\) is a positive multiple
of a reduced coordinate. Hence all sign comparisons on this trajectory
are strict. The preceding estimates apply with the perturbed start.
Finally,
\[
 Jy_0=\bigl[Jz_0+J(y_0-x_0)\bigr]+P(-Jz_0)
\]
has both factors bounded by \(2/\sqrt L\) in maximum norm.
The physical peak exceeds \(2B/\sqrt L\) at the limit and at every
sufficiently late block boundary. Multiplying by \(\sqrt n\) proves
the two assertions for \(T(Jy_0)\).
\end{proof}

The example concerns the ratio to the best code for a given input.
Its growing dimension and separated scales allow \(K_*\) to grow,
so the uniform amplitude bound remains applicable.

\clearpage
\section{Which Walsh masks force large factors?}\label{sec:walsh-lower}

Four frequencies can already force the same slow step in either basis.
Take \(n=16\), label the frequencies by four bits, and suppose
\(0000,1000,0100,1100\) all have the same sign. Adding their four
Walsh waves produces a signal supported on just four sites. Changing
basis preserves this signal up to an overall sign. The same holds for
a constant background, since frequency zero is among the four.
We will use the localized signal to test the size of the factors and
then add a background to test the speed of the algorithm.

Let \(X=\mathbb F_2^d\), \(n=2^d\), and identify the physical sites
with the dual space \(X^*\). The normalized Walsh matrix and our pair
of dictionaries are
\[
 F_{\xi u}=n^{-1/2}(-1)^{u(\xi)},\qquad
 D_\sigma=\operatorname{diag}(\sigma_\xi),\qquad
 [\,I\ \ P\,],\quad P=F^{\mathsf T}D_\sigma F ,
\]
where \(\xi\in X\), \(u\in X^*\), and each \(\sigma_\xi\in\{-1,1\}\).
Two distinct rows of \(F\) are orthogonal. Indeed, translating the
summation variable by a functional taking value one on the difference
of the row labels negates the inner product. The rows have norm one,
so \(P=P^{\mathsf T}=P^{-1}\). In \texttt{Kashin/Walsh.lean} the ambient
vector is the spectrum \(\widehat z=Fz\). The two coordinate maps
\(A=F^{\mathsf T}\), \(B=F^{\mathsf T}D_\sigma\) then return \(z\)
and \(Pz\). This orthogonal change of coordinates preserves every norm
and sign step used in Section~\ref{sec:greedy}.

\begin{plate}
\begin{tikzpicture}[x=.62cm,y=.62cm]
\foreach \x/\ttl in {0/{Frequencies $\xi$},8.6/{Sites $u$},17.2/{After $P$}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (1.5,1.25) {\ttl};
 \foreach \j/\bits in {0/00,1/10,2/01,3/11}{
    \node[font=\scriptsize] at (\j,.67) {\bits};
    \node[font=\scriptsize] at (-.88,-\j) {\bits};
    \foreach \i in {0,...,3} \draw[guide] (\j-.48,-\i-.48) rectangle ++(.96,.96);
 }
 \end{scope}}
\foreach \j in {0,...,3}{
 \fill[Ocean!13] (\j-.45,-.45) rectangle ++(.9,.9);
 \node[Ocean] at (\j,0) {$+$};
 \fill[Pine!14] (8.15,-\j-.45) rectangle ++(.9,.9);
 \node[Pine] at (8.6,-\j) {$1$};
 \fill[Pine!14] (16.75,-\j-.45) rectangle ++(.9,.9);
 \node[Pine] at (17.2,-\j) {$1$};}
\draw[Ocean,thick] (-.48,-.48) rectangle (3.48,.48);
\draw[Pine,thick] (8.12,-3.48) rectangle (9.08,.48);
\draw[Pine,thick] (16.72,-3.48) rectangle (17.68,.48);
\draw[flow] (4,-1.5)--(6.7,-1.5) node[midway,above] {$F^{\mathsf T}$};
\draw[flow] (12.6,-1.5)--(15.3,-1.5) node[midway,above] {$P$};
\node[below] at (1.5,-3.6) {$H$};
\node[below] at (10.1,-3.6) {$H^\perp$};
\node[below] at (18.7,-3.6) {same four sites};
\end{tikzpicture}
\captionof{figure}{Columns index the first two bits and rows the last
two. On the left only the four indicated signs are prescribed. The
other mask bits are free. In the two signal grids blank entries are
zero. Choosing four minus signs instead negates the last grid.}
\label{fig:walsh-four}
\end{plate}

\begin{lemma}[A localized test]\label{lem:walsh-tone}
Suppose the mask is constant on \(a+H\), where \(H\le X\) has size
\(s\). Then
\[
 \mu\le1/\sqrt s,\qquad \tau\le2/\sqrt s,\qquad K_*\ge\sqrt s/2 .
\]
\end{lemma}
\begin{proof}
Synthesize \(z=F^{\mathsf T}\mathbf1_{a+H}\). Translating the sum
over \(H\) by an element on which \(u\) is nonzero cancels it in pairs.
Otherwise every term agrees. Thus
\[
 z(u)=(-1)^{u(a)}\,\frac{s}{\sqrt n}\,\mathbf1_{H^\perp}(u),
 \qquad H^\perp=\{u:u|_H=0\}.
\]
There are \(n/s\) such sites, by extending a basis of \(H\) to one
of \(X\). Hence \(\|z\|=\sqrt s\), \(f(z)=1\), and \(Pz=\sigma_a z\)
gives \(g(z)=1\). Normalize \(z\) and use Proposition~\ref{prop:dual}.
\end{proof}

\clearpage
\subsection{One input for every order of sign steps}\label{sec:walsh-slow}

The localized test has many zero coordinates. These would allow
different sign choices. A small background removes every zero.
For a linear monochromatic \(H\) we can add a constant while keeping
the entire spectrum on \(H\). The following choice makes the background
reverse sign and the whole profile shrink by exactly the same factor
after each step.

\begin{proposition}[A slow trajectory]\label{prop:walsh-slow}
If \(H\le X\) is monochromatic and \(s=|H|>2\), there is a unit input
\(x_0\) such that for every sequence of \(A\) and \(B\) steps, including
adaptive choices, the residual has no zero coordinate in either basis and
\[
 \|x_t\|=(1-2/s)^t,\qquad
 \|x_t\|\le\varepsilon\ \Longrightarrow\
 t\ge\frac{s-2}{2}\log(1/\varepsilon)\quad(\varepsilon>0).
\]
\end{proposition}
\begin{proof}
Use the two profiles \(z_\pm\) with value \(s-1\) on \(H^\perp\)
and value \(\pm1\) elsewhere. Both are linear combinations of
\(\mathbf1_{H^\perp}\) and the constant function, hence \(Pz_\pm=\sigma_0z_\pm\).
Their coordinate signs have the same property. Consequently
\(P\operatorname{sign}(Pz_\pm)=\operatorname{sign}(z_\pm)\),
so either step subtracts the same vector in physical coordinates.
Its coordinate magnitude is the mean absolute value
\[
 \frac1s(s-1)+\frac{s-1}{s}=\frac{2(s-1)}s .
\]
On the distinguished sites the new value is \((s-1)(1-2/s)\).
Off those sites it is \(\mp(1-2/s)\). Thus either choice sends
\(z_\pm\) to \((1-2/s)z_\mp\). Positive rescaling commutes with the
step, so start at \(z_-/\|z_-\|\) and iterate. The two profiles have equal
norm, since they agree in absolute value at every site. Finally \(-\log(1-2/s)=\log(1+2/(s-2))\le2/(s-2)\),
which gives the time bound.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=.67cm,y=.65cm]
\foreach \x/\a/\b/\ttl in {0/3/-1/{Start},7/1.5/.5/{One step},14/.75/-.25/{Two steps}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (1.5,3.95) {\ttl};
 \draw[->,Ink] (-.72,0)--(3.9,0);
 \draw[guide,dashed] (-.72,3)--(3.72,3);
 \fill[Pine!25,draw=Pine,thick] (-.36,0) rectangle (.36,\a);
 \foreach \j in {1,2,3}
  \fill[Ember!13,draw=Ember,dashed,thick] (\j-.36,0) rectangle (\j+.36,\b);
 \node[above,Pine] at (0,\a) {$\a$};
 \ifdim\b pt<0pt
   \node[below,Ember] at (2,\b) {$\b$};
 \else
   \node[above,Ember] at (2,\b) {$+\b$};
 \fi
 \end{scope}}
\foreach \x in {4.1,11.1}
 \draw[flow] (\x,1.6)--++(1.85,0) node[midway,above] {$A$ or $B$};
\end{tikzpicture}
\captionof{figure}{The same \(s=4\) as in Figure~\ref{fig:walsh-four}.
Each bar represents one coset of \(H^\perp\), before normalization.
The solid bar stays positive. The dashed bars alternate in sign.
Both magnitudes halve at every step, independently of the chosen basis.}
\end{plate}

\leanlabel{Kashin/MaskLower.lean \quad The input precedes the choice of word}
\begin{Verbatim}
def Slow (σ : X → Bool) (s : ℝ) : Prop :=
  ∃ z : Space X, ‖z‖ = 1 ∧ ∀ word : ℕ → Bool,
    (∃ x, x 0 = z ∧ Run σ word x) ∧
    ∀ x, x 0 = z → Run σ word x → ∀ t,
      (∀ b i, choice σ b (x t) i ≠ 0) ∧ ‖x t‖ = (1-2/s)^t ∧
      ∀ ε : ℝ, 0 < ε → ‖x t‖ ≤ ε → (s-2)/2 * Real.log (1/ε) ≤ t
\end{Verbatim}
The formal trajectory in \texttt{WalshSlow.lean} also proves existence
for each word. A tie between the two basis scores is harmless here.
The statement about nonzero coordinates concerns the signs within each basis.

\clearpage
\subsection{What every choice of mask must pay}\label{sec:walsh-any}

A designer may choose the coloring in advance. One color must still
occupy at least half the frequencies. To find a large flat patch in that
color, build the directions one at a time and retain \emph{all} possible
origins. A good translation will pair many of them.

\begin{theorem}[Every mask]\label{thm:walsh-any}
For \(d\ge2\), every mask contains a monochromatic affine subspace of
size \(s>d/4\). In particular \(K_*>\sqrt d/4\), including for an
optimal choice of mask.
\end{theorem}

\begin{plate}
\begin{tikzpicture}[x=.87cm,y=.65cm]
\foreach \x in {0,5.5,11}{
 \begin{scope}[shift={(\x,0)}]
 \foreach \j in {0,1,2,3} \foreach \i in {0,1,2,3}
   \draw[guide] (\j, -\i) circle (2pt);
 \end{scope}}
\foreach \i/\j in {0/0,0/1,1/0,1/1,2/0,2/1,3/0,3/1,0/2,0/3}{
 \fill[Ocean] (\j,-\i) circle (2.5pt);}
\foreach \i in {0,1,2,3}{
 \draw[Ocean,line width=1.1pt] (5.5,-\i)--(6.5,-\i);
 \foreach \j in {0,1} \fill[Ocean] (5.5+\j,-\i) circle (2.5pt);}
\draw[Ocean,line width=1.1pt] (7.5,0)--(8.5,0);
\foreach \j in {7.5,8.5} \fill[Ocean] (\j,0) circle (2.5pt);
\foreach \i in {0,2}{
 \fill[Pine!12,draw=Pine,thick] (11,-\i) rectangle (12,-\i-1);
 \foreach \j in {0,1} \foreach \k in {0,1}
   \fill[Pine] (11+\j,-\i-\k) circle (2.5pt);}
\draw[dashed,Ember,thick] (13,0)--(14,0);
\foreach \x in {13,14} \draw[Ember] (\x-.12,-.12)--(\x+.12,.12);
\draw[flow] (3.5,-1.5)--(5,-1.5) node[midway,above] {$h_1$};
\draw[flow] (9,-1.5)--(10.5,-1.5) node[midway,above] {$h_2$};
\node[tag] at (1.5,.8) {10 candidate origins};
\node[tag] at (7,.8) {5 complete pairs};
\node[tag] at (12.5,.8) {2 complete planes};
\end{tikzpicture}
\captionof{figure}{Use the bit order in Figure~\ref{fig:walsh-four}.
The first translation swaps adjacent columns, the second swaps adjacent
rows. The isolated horizontal pair lacks a partner under the second
translation. Eight origins survive, each giving a full affine plane.}
\label{fig:walsh-extend}
\end{plate}

\begin{proof}
Let \(C\) be the larger color class, \(H_0=\{0\}\),
\(S_i=\{x:x+H_i\subseteq C\}\), and \(u_i=|S_i|/n\).
We maintain \(\dim H_i=i\) and \(u_i\ge 2^{1-2\cdot2^i}\)
while \(2\cdot2^i\le d\). At \(i=0\) this is the majority bound.

To pass to \(i+1\), assume \(4\cdot2^i\le d\). Since
\(i+2\cdot2^i<d\), the invariant gives \(|S_i|>2|H_i|\).
Each ordered pair in \(S_i^2\) has a unique difference \(h\), so
\[
 \sum_{h\in X}|S_i\cap(S_i+h)|=|S_i|^2 .
\]
The terms with \(h\in H_i\) account for at most \(|H_i||S_i|\),
less than half the sum. Thus some \(h\notin H_i\) has intersection
size at least \(|S_i|^2/(2n)\). Put \(H_{i+1}=H_i+\langle h\rangle\).
Its two cosets of \(H_i\) give \(S_{i+1}=S_i\cap(S_i+h)\).
Consequently \(u_{i+1}\ge u_i^2/2\), exactly the stated invariant.
Stop at the largest \(i\) with \(2\cdot2^i\le d\).
Then \(S_i\ne\varnothing\) and \(4\cdot2^i>d\).
Apply Lemma~\ref{lem:walsh-tone} to any surviving origin.
\end{proof}

\leanlabel{Kashin/Mask.lean \quad No probability hypothesis}
\begin{Verbatim}
theorem arbitrary_mask (hd : finrank F X = d) (hd2 : 2 ≤ d) (σ : X → Bool) :
    Real.sqrt d / 4 < Kstar (A X) (B σ) := by
\end{Verbatim}
Inside this declaration \texttt{F} denotes the field of two elements.
The proof in \texttt{RandomAffine.lean} permits a translated subspace.
For example, a mask that is negative only at zero has no monochromatic
linear subspace of positive dimension. Yet every hyperplane of the form
\(u(\xi)=1\), with \(u\ne0\), is a monochromatic affine set of size
\(n/2\). The modulation factor in Lemma~\ref{lem:walsh-tone} is what
lets the same test work on such a translated set.

The two random models below give a larger guaranteed order with high
probability, even with the extra requirement that the subspace pass
through zero.

\clearpage
\subsection{A family of candidates we can count}\label{sec:walsh-graphs}

We now draw one mask, then choose the test input. In the
\emph{independent} model each sign is a fair coin. In the
\emph{balanced} model the set of plus signs is uniform among all
\(n/2\)-element subsets. Green's proof of Proposition~27
in~\cite{green} already finds a subspace of order \(d\log d\)
whose nonzero points lie in a random half-density set. Conditioning
on the color of zero gives the independent-sign application here.
B\l{}asiok et al.~\cite{blasiok}, Lemma~2.1 and Theorem~3.1, use
the same Walsh support identity and a second moment for missed
subspaces. Their theorem assumes \(\min(k,d-k)\ge12\log d\)
in our dimension notation. Our smaller dimension is asymptotic to
\(\log_2 d\), so we give direct finite counts for both laws.

\begin{theorem}[Two sampling laws]\label{thm:walsh-laws}
For \(1\le\ell\le d\), put \(s=2^\ell\) and
\(m=\lfloor(d-2\ell)/2\rfloor\) whenever \(2\ell\le d\).
The probability of having no monochromatic linear subspace of dimension
\(\ell\) is at most \(\ell\,2^{-m}\) under the following conditions,
each of which implies \(2\ell\le d\).
\[
\begin{array}{ll}
 \text{independent signs} & 2s\le \ell(d-2\ell),\\[2pt]
 \text{balanced signs} & 4s\le\min\{n,\ell(d-2\ell)\}.
\end{array}
\]
\end{theorem}

Choose a splitting \(X=U\oplus W\), where \(\dim U=\ell\) and
\(\dim W=w=d-\ell\). For each linear map \(L:U\to W\) take its graph
\(G_L=\{(u,Lu):u\in U\}\). There are \(M=2^{\ell w}\) such graphs.
Their intersections are easy to locate. A point belongs to both
\(G_L\) and \(G_{L'}\) precisely when its first coordinate lies in
\(\ker(L-L')\) and the second is the common image.

\begin{plate}
\begin{tikzpicture}[x=.75cm,y=.68cm]
\foreach \x/\ttl in {0/{$L=0$},7/{$L'(u_1,u_2)=(u_1,0)$},14/{$G_L\cap G_{L'}$}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (1.5,1.48) {\ttl};
 \foreach \j/\bits in {0/00,1/10,2/01,3/11}{
   \node[font=\scriptsize] at (\j,.65) {\bits};
   \node[font=\scriptsize] at (-.75,-\j) {\bits};
   \foreach \i in {0,...,3}\draw[guide] (\j,-\i) circle (1.25pt);}
 \end{scope}}
\foreach \j in {0,...,3} {
 \fill[Ocean] (\j,0) circle (3pt);
 \ifodd\j
   \draw[Ember,fill=Ember!13,thick] (7+\j-.14,-1.14) rectangle ++(.28,.28);
 \else
   \draw[Ember,fill=Ember!13,thick] (7+\j-.14,-.14) rectangle ++(.28,.28);
   \draw[Pine,thick] (14+\j,0) circle (4.4pt);
   \fill[Pine] (14+\j,0) circle (1.65pt);
 \fi}
\node[below] at (1.5,-3.32) {four graph points};
\node[below] at (8.5,-3.32) {four graph points};
\node[below,Pine] at (15.5,-3.32) {two shared points};
\end{tikzpicture}
\captionof{figure}{Columns are inputs in \(U\), rows outputs in \(W\).
The maps agree on inputs \(00,01\), a one-dimensional kernel.
Both graphs contain the origin, so just one additional color constraint
is shared.}
\label{fig:walsh-graphs}
\end{plate}

\begin{lemma}[Counting intersections]\label{lem:walsh-count}
Fix \(L\) and choose \(L'\) uniformly among the \(M\) maps.
For \(J=\dim\ker(L-L')\) and \(0\le j\le\ell\),
\[
              \Pr(J=j)\le2^{-j(d-2\ell)} .
\]
\end{lemma}
\begin{proof}
The difference ranges over all maps once. Each \(j\)-dimensional
kernel can be specified by an ordered basis, among at most \(2^{\ell j}\)
tuples. For each kernel the map factors through a quotient of dimension
\(\ell-j\), with at most \(2^{(\ell-j)w}\) choices for its images on a
basis. Divide the product by \(M\). This overcount avoids any need for
the exact number of subspaces.
\end{proof}

\clearpage
\subsection{What changes when the color classes have fixed size?}
\label{sec:walsh-balance}

Let \(E_L\) mean that every point of \(G_L\) has the color of zero.
All graphs have the same success probability \(p\). If
\(|G_L\cap G_{L'}|=r=2^j\), their union contains \(2s-r\) points.
With independent signs, first reveal the sign of zero. Among the
remaining points we have \(s-1\) tests for one graph and \(2s-r-1\)
for the union. Thus
\[
 p=2^{1-s},\qquad
 \frac{\Pr(E_L\cap E_{L'})}{p^2}=2^{r-1}.
\]
For a balanced mask these tests are dependent. It is simpler to count
the points that must stay \emph{outside} the graphs.

\begin{plate}
\begin{tikzpicture}[x=.74cm,y=.72cm]
\foreach \x/\ttl in {0/{One graph},10/{Two graphs}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (3.5,1.04) {\ttl};
 \foreach \j in {0,...,7} \foreach \i in {0,1}
  \draw[guide,fill=Mist!45] (\j,-\i) circle (4pt);
 \foreach \j in {0,...,3} \fill[Ocean] (\j,0) circle (4pt);
 \draw[Pine,line width=1.2pt] (0,0) circle (6.3pt);
 \end{scope}}
\foreach \j in {0,1,2,3}
 \draw[Ember,thick] (10+\j,{-(mod(\j,2))}) ++(-.22,-.22) rectangle ++(.44,.44);
\foreach \j in {11,13}\fill[Ember] (\j,-1) circle (2pt);
\node at (3.5,-1.97) {$\binom{12}{8}$ choices};
\node at (13.5,-1.97) {$\binom{10}{8}$ choices};
\draw[flow] (7.7,-.5)--(9.25,-.5);
\end{tikzpicture}
\captionof{figure}{Flatten the 16 frequencies of Figure~\ref{fig:walsh-graphs}
into two rows, with the first two output rows placed one above the other
on the left of each panel. The ring marks zero. All eight points of
the opposite color must be selected from the unmarked sites. The second
graph rules out just two more sites.}
\label{fig:walsh-half}
\end{plate}

Write \(k=n/2\) and \(W(t)=\binom{n-t}{k}\).
A balanced coloring is uniquely specified by the sign at zero and
the \(k\) sites of the opposite color, chosen away from zero.
Of the \(2W(1)\) possibilities, \(2W(s)\) work for one graph and
\(2W(2s-r)\) work for both. In particular \(p>0\) when \(4s\le n\).
The joint-to-product ratio is
\[
              \frac{W(2s-r)W(1)}{W(s)^2}.
\]
The successive ratios \(W(t+1)/W(t)=1-k/(n-t)\) decrease with \(t\)
as long as the denominator \(W(t)\) is positive. A block of \(s-r\)
such ratios starting at \(s\) therefore has smaller or equal product
than one starting at \(1\). It follows that
\[
 \frac{W(2s-r)}{W(s)}
 \le\frac{W(1+s-r)}{W(1)},\qquad
 \frac{W(2s-r)W(1)}{W(s)^2}
 \le\frac{W(s-(r-1))}{W(s)}\le4^{r-1}.
\]
Indeed every factor \(W(t+1)/W(t)\) with \(t<s\le n/4\)
is at least \(1/3\), hence at least \(1/4\).
The weaker dyadic bound is convenient for summing over dimensions.
When \(r=1\) it still gives exactly what we need, a ratio at most one.

\leanlabel{Kashin/RandomHyper.lean \quad Fixed-size sampling}
\begin{Verbatim}
theorem joint_bound {N k s r : ℕ} (hN : N = 2*k) (hs : 4*s ≤ N)
    (hr : 1 ≤ r) (hr' : r ≤ s) :
    ways N k (s+s-r)*ways N k 1 ≤ (ways N k s)^2 * 4^(r-1) := by
\end{Verbatim}
Here \texttt{ways N k t} is \(W(t)\). The bijection with an opposite
color class and the two choices for the sign at zero is formalized
in \texttt{RandomBalanced.lean}.

\clearpage
\subsection{From the second moment to a finite error probability}
\label{sec:walsh-moment}

\begin{proof}[Proof of Theorem~\ref{thm:walsh-laws}]
Let \(Z=\sum_L\mathbf1_{E_L}\). If no monochromatic linear subspace
of the specified dimension exists then \(Z=0\). The converse is
unnecessary, since we counted only graphs. With \(\mathbb EZ=Mp>0\),
\[
 \Pr(Z=0)\le\frac{\mathbb E(Z-\mathbb EZ)^2}{(\mathbb EZ)^2}
 =\frac1{M^2}\sum_{L,L'}\frac{\Pr(E_L\cap E_{L'})}{p^2}-1 .
\]
Fix the first graph. The pairs with \(J=0\) have ratio at most one,
so the subtraction of one pays for their full contribution.
For \(j\ge1\) combine Lemma~\ref{lem:walsh-count} with the two
joint-probability calculations. Put \(c=1\) for independent signs and
\(c=2\) for balanced signs. The remainder is at most
\[
       \sum_{j=1}^{\ell}
       2^{-j(d-2\ell)+c(2^j-1)} .
\]
The cost \(2^j/j\) per shared dimension is nondecreasing for \(j\ge1\).
Both hypotheses give \(2c\,2^\ell\le\ell(d-2\ell)\), so
\(c2^j\le j(d-2\ell)/2\). Each summand is at most \(2^{-m}\).
Averaging over the first graph proves the bound.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=.68cm,y=.52cm]
 \node[tag,anchor=west] at (0,1.27) {Intersection dimension $j$};
 \node[tag,anchor=west] at (6.3,1.27) {Bits saved by rarity, before and after overlap};
 \foreach \j/\cost/\saved in {1/2/14,2/6/26,3/14/34,4/30/34}{
  \pgfmathsetmacro{\yy}{1.1-1.35*\j}
  \node[anchor=east] at (1,\yy) {$\j$};
  \node[anchor=west] at (1.45,\yy) {$r=2^{\j}$};
  \fill[Pine!32,draw=Pine] (6.3,\yy-.36) rectangle ++({.17*\saved},.72);
  \fill[pattern=north east lines,pattern color=Ember,draw=Ember]
    ({6.3+.17*\saved},\yy-.36) rectangle ++({.17*\cost},.72);
  \node[anchor=west] at ({6.3+.17*(\saved+\cost)},\yy) {$\saved+\cost$};
 }
 \draw[Slate,dashed] (7.66,.4)--(7.66,-4.9) node[below] {$m=8$};
\end{tikzpicture}
\captionof{figure}{Balanced example with \(d=24,\ell=4\).
Each full bar has length \(j(d-2\ell)\) in bits. Hatching deducts
\(2(2^j-1)\) bits for shared tests. Even the shortest solid remainder
exceeds \(m\). The bound only needs the part left of the dashed line.}
\label{fig:walsh-bits}
\end{plate}

\begin{corollary}[Explicit dimensions]\label{cor:walsh-size}
For \(d\ge64\), put \(k=\lfloor\log_2 d\rfloor\). The following choices
satisfy Theorem~\ref{thm:walsh-laws}.
\[
\begin{array}{lll}
 &\text{dimension}&\text{size}\\
 \text{independent}&\ell_1=k+\lfloor\log_2 k\rfloor-2&
             dk/16\le 2^{\ell_1}\le dk/4\\
 \text{balanced}&\ell_2=\ell_1-2&
             dk/64\le 2^{\ell_2}\le dk/16 .
\end{array}
\]
In either model the failure probability tends to zero as \(d\to\infty\).
\end{corollary}
\begin{proof}
Multiplying \(2^k\le d<2^{k+1}\) and the analogous inequalities for
\(k\) gives the size bounds. Since \(k\ge6\), induction gives
\(8k\le2^k\le d\). Hence \(k\le\ell_1\le2k\le d/4\).
Thus \(2\cdot2^{\ell_1}\le dk/2\le\ell_1(d-2\ell_1)\).
For \(\ell_2\), use \(2\ell_2\ge\ell_1\) and
\(4\cdot2^{\ell_2}=2^{\ell_1}\le n\).
In both cases \(m\ge\ell\) and \(m\to\infty\), so
\(\ell\,2^{-m}\le m\,2^{-m}\to0\).
\end{proof}

\clearpage
\subsection{One mask, two sides of the estimate}\label{sec:walsh-together}

For either sampling law set \(\ell=\ell_1\) or \(\ell_2\) as appropriate,
\(s=2^\ell\), and \(\Delta=\ell\,2^{-\lfloor(d-2\ell)/2\rfloor}\).
Combining the counted event with Lemma~\ref{lem:walsh-tone} and
Proposition~\ref{prop:walsh-slow} gives, with probability at least
\(1-\Delta\), the simultaneous conclusions
\[
 K_*\ge\frac{\sqrt s}{2},\qquad \tau\le\frac{2}{\sqrt s},
 \qquad \alpha_*\le\frac1s,\qquad
 \exists x_0,\ \|x_0\|=1:\quad \|x_t\|=(1-2/s)^t
\]
for every order of steps on that input. These inequalities and the
full trajectory statement are bundled as \texttt{Obstruction}.
In particular, the random lower bound on \(K_*\) has order
\(\sqrt{\log n\,\log\log n}\). The deterministic argument for the
best mask gives only order \(\sqrt{\log n}\) as a lower bound.

\leanlabel{Kashin/MaskProbability.lean \quad Uniform balanced law}
\begin{Verbatim}
theorem uniform_half (hd : finrank F X = d) (h : 64 ≤ d) :
    d * Nat.log 2 d ≤ 64*2^halfChosen d ∧ 16*2^halfChosen d ≤ d * Nat.log 2 d ∧
    1 - halfChosen d / (2:ℝ)^((d-2*halfChosen d)/2) ≤
      probability (balanced X (2^d/2)) (fun σ => Obstruction σ (halfChosen d)) := by
\end{Verbatim}
Here \texttt{halfChosen} is \(\ell_2\). Its counterpart \texttt{chosen}
is \(\ell_1\) in the theorem \texttt{independent}. Both probability
spaces count masks uniformly on the indicated finite set.

For the upper bound it suffices to rule out spectral concentration
of signals with even smaller normalized \(\ell_1\) norm. Write
\(\operatorname{Split}(\sigma,\kappa)\) for the condition that every
nonzero \(z\) with \(f(z)\le\kappa\|z\|\) has positive Walsh energy on
\emph{both} colors. Suppose \(\kappa>0\). The two signals \(z+Pz\)
and \(z-Pz\) have spectra supported on opposite color classes.
Applying the condition to each, allowing either to vanish, gives
\[
 \kappa\|z\pm Pz\|\le f(z\pm Pz)\le f(z)+g(z).
\]
The squared norms on the left before scaling sum to \(4\|z\|^2\).
Thus \(\tau\ge\sqrt2\,\kappa\), so Proposition~\ref{prop:dual}
and Theorem~\ref{thm:four-steps} give the two conclusions called
\texttt{Fast} in \texttt{Kashin/MaskUpper.lean},
\[
 K_*\le\frac1{\sqrt2\,\kappa},\qquad
 \|x_{4j}\|^2\le
 \left(\frac9{9+10\kappa^2}\right)^j\|x_0\|^2
 \quad\text{for every \(AABB\) trajectory}.
\]
Using \(1-u\le e^{-u}\), a sufficient number of four-step blocks
for relative error \(0<\varepsilon<1\) is
\(\left\lceil(9+10\kappa^2)\log(1/\varepsilon)/(5\kappa^2)\right\rceil\).
The earlier lower bound counts individual steps.

\leanlabel{Kashin/MaskTogether.lean \quad No independence between events}
\begin{Verbatim}
theorem together (S : Finset (X → Bool)) (hp : 0 < κ)
    (hl : 1-δ ≤ probability S (fun σ => Obstruction σ l)) :
    1-δ-probability S (fun σ => ¬Split σ κ) ≤
      probability S (fun σ => Obstruction σ l ∧ Fast σ κ) := by
\end{Verbatim}
Every obstructed mask either fails the split condition or satisfies
both conclusions. Counting this union leaves just one term to bound,
the probability of a failed split. The next argument estimates this
term uniformly over the input signals.

\clearpage
\section{How much can changing the mask increase the cost?}\label{sec:walsh-upper}

Suppose a set of ten frequencies has eight plus signs and two minus
signs. Two changes suffice to turn the entire set positive. We could
try to list all pairs of changes. Instead, we count how many signs on
a given set disagree with the proposed color. This lets us test all
edits at once. The harder question is which sets to test. A signal
chosen after the mask may have any real coefficients. We describe
its large Walsh coefficients by a word over just \(2n+1\) letters.

Write \(P_\zeta=F^{\mathsf T}D_\zeta F\), and let
\(\operatorname{dist}(\sigma,\zeta)\) count unequal signs. Throughout
this section \(\log\) denotes the natural logarithm. Put
\[
 a=d+3,\qquad C_h=a\log a+h,\qquad
 \kappa_h=\frac1{2048\sqrt{C_h}}.
\]

\begin{theorem}[One draw, all edits]\label{thm:walsh-upper}
Let \(n=2^d\) and draw \(\sigma\) under either law in
Section~\ref{sec:walsh-graphs}. An exact half requires \(d\ge1\).
Except with probability at most \(2^{-2d-4}\) for independent signs
or \(2^{-d-3}\) for a uniform half, the following holds simultaneously
for every integer \(0\le h\le n\) and every \(\zeta\) at distance at
most \(h\) from \(\sigma\):
\[
 K_*(P_\zeta)\le\frac{1}{\sqrt2\,\kappa_h},
 \qquad
 \|x_{4j}\|^2\le
 \left(\frac9{9+10\kappa_h^2}\right)^j\|x_0\|^2 .
\]
The second inequality holds for every \(AABB\) trajectory and \(j\ge0\).
If \(d\ge64\) and only the unedited mask is required, the same
failure bounds hold with \(\kappa_0\) doubled.
\end{theorem}

\leanlabel{Kashin/RobustUpper.lean \quad The two quantifiers inside the event}
\begin{Verbatim}
def StableUpper (σ : X → Bool) (d : ℕ) : Prop :=
  ∀ h, h ≤ Fintype.card X → ∀ ζ, distance σ ζ ≤ h → Fast ζ (editRadius d h)

theorem stable_half (hd : Fintype.card X = 2^d) :
    probability (balanced X (2^d/2)) (fun σ => ¬ StableUpper σ d) ≤ 1/(2:ℝ)^(d+3) :=
  (bad_edits hd _).trans (robust_half _ hd)
\end{Verbatim}
Here \texttt{Fast} is the pair of inequalities from
Section~\ref{sec:walsh-together}. Only the original mask must
be balanced in the second model.

The order of this upper bound also follows from Burstein, Iosevich
and Krause~\cite[Theorems 1.4 and 1.6]{bik}. Indeed, with \(n/2\) rows
and fixed distortion their estimate gives a positive constant lower
bound on the normalized energy in each color, uniformly over unit
vectors with \(\|x\|_1^2\le c n/(d\log d)\) for large \(d\) and small
absolute \(c\). A row of \(F\) contributes at most
\(\|x\|_1^2/n\). Thus even \(h\) deletions leave positive energy
if \(\|x\|_1^2\le c' n/(d\log d+h)\) for small enough \(c'\).
We give a direct finite proof using the prediction and compression
ideas of~\cite{bik,bik-online}. We need only a nonzero coefficient
of each color. This permits a proof by tracking truncated energy.

\subsection{Which sets can a short word turn monochromatic?}

For each \(h\) fix a rule taking a word \(w\) to a set of frequencies
\(J_h(w)\). The rule can depend on \(h\) and \(F\), but it must be
fixed before drawing \(\sigma\). The word itself can be chosen later.
Our alphabet consists of one halving instruction and pairs
\((i,b)\) with \(i\in X\) and \(b\in\{-1,1\}\). Write \(l\) for the
length of the word.

\begin{lemma}[Counting descriptions]\label{lem:word-event}
With the failure bounds of Theorem~\ref{thm:walsh-upper}, whenever
\(\zeta\) differs from \(\sigma\) in at most \(h\le n\) places and
is constant on \(J_h(w)\), we have
\begin{equation}\label{eq:word-limit}
 |J_h(w)|\le 8a(l+2)+8h .
\end{equation}
For one fixed rule with no edits, a separate event with the same
failure bounds gives \(a(l+2)\) in place of the right side.
Here a set is monochromatic if all its elements have the prescribed
color, a condition also satisfied by the empty set.
\end{lemma}

\begin{plate}
\begin{tikzpicture}[x=.83cm,y=.78cm]
\node[tag,anchor=east] at (-.7,1.35) {draw};
\node[tag,anchor=east] at (-.7,0) {after edits};
\foreach \i in {0,...,9}{
  \fill[Pine!11] (\i-.38,-.35) rectangle ++(.76,.7);
  \node[Pine] at (\i,0) {$+$};
  \ifnum\i=2\relax
  \else\ifnum\i=7\relax
  \else
   \fill[Ocean!10] (\i-.38,1) rectangle ++(.76,.7);
   \node[Ocean] at (\i,1.35) {$+$};
  \fi\fi
}
\foreach \i in {2,7}{
  \draw[Ember,thick,fill=Ember!8] (\i,1.35) circle (.36);
  \node[Ember] at (\i,1.35) {$-$};
  \draw[->,Ember,thick] (\i,.92)--(\i,.4);
}
\draw[decorate,decoration={brace,mirror,amplitude=4pt},Pine,thick]
 (-.38,-.5)--(9.38,-.5) node[midway,below=5pt] {$J_h(w)$};
\node[align=left,anchor=west] at (10,1.35) {$W=2$};
\node[align=left,anchor=west] at (10,0) {$h\ge2$};
\end{tikzpicture}
\captionof{figure}{A fixed word specifies the ten positions before
the draw. Circles mark the disagreements with the proposed plus sign.
Counting masks with at most \(h\) disagreements already includes every
choice of the edited positions.}\label{fig:walsh-wrong}
\end{plate}

\begin{proof}
First use independent signs. Fix \(h,w\) and a target color. With
\(s=|J_h(w)|\), write \(W\) for the number of disagreements there.
Each position independently contributes \(1\) or \(1/4\) to the
product \(4^{-W}\), with equal probabilities. Thus
\[
 \Pr(W\le h)\le 4^h\,\mathbb E\,4^{-W}
 =4^h(5/8)^s\le 2^{-L}
 \quad\text{if }s\ge2(L+2h),
\]
since \((5/8)^2\le1/2\). Take \(L=a(l+2)+d+1\).
A violation of~\eqref{eq:word-limit} implies this size condition and
\(W\le h\). For each \(h,l\) the number of word and color pairs is
\(2(2n+1)^l\le2^{(d+2)l+1}\). Their combined failure probability
is at most \(2^{-l-3d-6}\). Sum over \(0\le l<n\) and the
\(n+1\le2^{d+1}\) choices of \(h\) to get \(2^{-2d-4}\).
Longer words already satisfy the bound since \(s\le n\).

For the single unedited rule the probability of a prescribed color
on \(s\) positions is \(2^{-s}\). In case of failure this is at most
\(2^{-a(l+2)}\). The same count gives \(2^{-l-2d-5}\) at length
\(l\), so summation again gives \(2^{-2d-4}\).

Finally, the central binomial coefficient is maximal, as seen by
dividing successive coefficients. Under independent signs the central
count therefore has probability at least \(1/(n+1)\). Conditioning on
it gives the uniform half and increases either failure bound by at most
\(2^{d+1}\).
\end{proof}

\subsection{A predictor for the large coefficients}

Fix the budget \(h\) and a positive number \(K\), to be chosen from
\(d,h\) alone. Write \(H=\sqrt n F\). For a unit signal \(x\)
with \(\|x\|_1\le K\), put \(p=Hx\). The identities
\[
 |H_{ij}|\le1,\qquad |p_i|\le K,\qquad \sum_i p_i^2=n
\]
also show that \(K\ge1\) whenever such a signal exists.
The decoder will approximate \(p/K\) by a weighted average of signed
columns of \(H\). The sign allows positive weights even for negative
entries of \(x\). The columns are indexed by physical sites in
\(X^*\). As in \texttt{Kashin/Flat.lean}, fix a bijection with \(X\)
to use the same index type for columns and rows.

An atom \(u=(j,s)\) represents column \(j\) with sign \(s=\pm1\).
Write \(v_i(u)=sH_{ij}\). For a positive probability distribution
\(q\) on the \(2n\) atoms define
\[
 m_i(q)=\sum_u q(u)v_i(u),\qquad y_i=K m_i(q).
\]
Start with scale \(t=K\) and the uniform distribution \(q_0\).
The halving letter replaces \(t\) by \(t/2\) and keeps \(q\).
A correction letter \((i,b)\) keeps \(t\) and applies the
multiplicative weights update~\cite[Section 2]{ahk} with signed
payoff \(b v_i(u)\) and a scale-dependent learning rate,
\begin{equation}\label{eq:walsh-update}
 q'(u)=q(u)\frac{1+\eta b v_i(u)}{1+\eta b m_i(q)},
 \qquad \eta=\frac{t}{32K}.
\end{equation}
Since \(\eta\le1/32\), the weights stay positive. The denominator
is the sum of the new unnormalized weights. These instructions
determine \(t,q\) from the word alone. Our promised rule is
\[
 J_h(w)=\{i:|y_i|\ge t/2\}.
\]
In Lean a list stores the newest letter first. The call on the tail
recovers the state before that letter.

\leanlabel{Kashin/Hitting.lean \quad Decoding without the signal}
\begin{Verbatim}
def decode (H : I → I → ℝ) (K : ℝ) : Message I → ℝ × (Atom I → ℝ)
  | [] => (K, q0 I)
  | none :: w => ((decode H K w).1 / 2, (decode H K w).2)
  | some m :: w =>
    ((decode H K w).1, nextQ H K (decode H K w).1 (decode H K w).2 m)
\end{Verbatim}

The encoder knows \(x\). If some \(|p_i-y_i|>t/16\), it sends the
index \(i\) and the sign \(b\) of \(p_i-y_i\). Otherwise it sends a
halving letter. Just before halving,
\begin{equation}\label{eq:walsh-sandwich}
 \{i:|p_i|\ge t\}\subseteq J_h(w)\subseteq\{i:p_i\ne0\}.
\end{equation}
Indeed the prediction on the first set has magnitude at least
\(15t/16\), whereas at a zero its magnitude is at most \(t/16\).
If \(p\) has only one color on its support, each such \(J_h(w)\)
inherits that color. This is where the count of words will enter.

\begin{plate}
\begin{tikzpicture}[x=1.08cm,y=1.75cm]
\foreach \x in {2,3,5,7}{
 \fill[Pine!9] (\x-.38,0) rectangle (\x+.38,1.63);
 \draw[Pine,line width=1pt] (\x-.35,-.07)--(\x+.35,-.07);}
\foreach \y/\labeltext in {.5/{t/2},1/{t}}{
 \draw[Slate,dashed] (.4,\y)--(8.65,\y);
 \node[left] at (.4,\y) {$\labeltext$};}
\foreach \x/\p/\pred in {1/0/.04,2/1.42/1.38,3/.76/.81,4/.28/.23,5/1.14/1.19,6/0/.05,7/.47/.52,8/.32/.36}{
 \draw[Ocean,line width=3pt] (\x-.08,0)--(\x-.08,\p);
 \fill[Ocean] (\x-.08,\p) circle (1.6pt);
 \draw[Ember,thick,fill=white] (\x+.1,\pred) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
 \node[below,font=\scriptsize] at (\x,-.11) {\x};}
\draw[Ink] (.4,0)--(8.65,0);
\draw[Ocean,line width=3pt] (9.15,1.4)--(9.47,1.4);
\node[right] at (9.6,1.4) {$|p_i|$};
\draw[Ember,thick,fill=white] (9.31,.98) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[right] at (9.6,.98) {$|y_i|$};
\draw[Pine,line width=1pt] (9.15,.56)--(9.47,.56);
\node[right] at (9.6,.56) {$i\in J_h(w)$};
\end{tikzpicture}
\captionof{figure}{A threshold test at scale \(t\). In this schematic
slice the eight prediction errors are at most \(t/16\). The selected
set contains both bars above \(t\) and misses both zeros. It can
include smaller nonzero values, as at position 7. We need no exact
reconstruction of the support.}\label{fig:walsh-predict}
\end{plate}

\subsection{Why a correction makes measurable progress}

The decoder never sees the following comparison distribution. Give
the atom with the sign of \(x_j\) weight \(|x_j|/K\), then divide
the remaining mass equally among all atoms. With \(r=\|x\|_1/K\),
this gives
\[
 \lambda(j,s)=\frac{|x_j|+s x_j}{2K}+\frac{1-r}{2n}.
\]
The common part cancels between signs. Thus
\(\sum_u\lambda(u)v_i(u)=p_i/K\).
The initial weights before adding the common part have sum \(r\)
and sum of squares \(\|x\|^2/K^2\). Expanding the squares gives
\[
 2n\sum_u\lambda(u)^2=2n\|x\|^2/K^2+1-r^2\le1+2n/K^2.
\]
This bound controls how much the predictor can improve.

\begin{lemma}[Progress per correction]\label{lem:walsh-progress}
Put
\[
 \Psi(q)=\sum_u\lambda(u)\log(2nq(u)),
 \qquad D=\log(1+2n/K^2).
\]
Then \(\Psi(q_0)=0\), \(\Psi(q)\le D\), and every correction
chosen by the encoder increases \(\Psi\) by at least
\(t^2/(1024K^2)\).
\end{lemma}
\begin{proof}
The initial value follows from uniformity. Put \(B=1+2n/K^2\).
For \(\lambda(u)>0\), apply \(\log z\le z-1\) to \(q(u)/\lambda(u)\)
and \(2n\lambda(u)/B\). Suppressing the argument \(u\), this yields
\[
 \lambda\log(2nq)\le\lambda\log B+(q-\lambda)
                         +(2n\lambda^2/B-\lambda).
\]
For \(\lambda=0\) the inequality reads \(0\le q\).
Summation gives the upper bound by the preceding square estimate.

For \(|z|\le1/4\), \(z-z^2\le\log(1+z)\le z\).
The lower bound follows since the derivative of
\(\log(1+z)-z+z^2\) equals \(z(1+2z)/(1+z)\), giving a minimum
at zero. Apply the lower bound to the numerator multiplier
in~\eqref{eq:walsh-update} and the upper bound to its denominator.
Using the two means of \(v_i\) gives
\[
 \Psi(q')-\Psi(q)
 \ge\eta b\bigl(p_i/K-m_i(q)\bigr)-\eta^2
 >\frac{\eta t}{16K}-\eta^2=\frac{t^2}{1024K^2}.
 \qedhere
\]
\end{proof}

\subsection{A finite induction for all scales}\label{sec:walsh-clipped}

A single scale controls only a part of the energy. To combine
scales, clip the squared coefficients at \(4t^2\):
\[
 R(t)=\sum_i\min\{p_i^2,4t^2\}.
\]
At a halving, the new cap is \(t^2\). Only entries larger than \(t\)
in magnitude can lose energy. By~\eqref{eq:walsh-sandwich} this gives
\begin{equation}\label{eq:walsh-clip}
 R(t)-R(t/2)\le4t^2|J_h(w)|.
\end{equation}

\begin{plate}
\begin{tikzpicture}[x=.94cm,y=.72cm]
\foreach \x/\v in {1/.55,2/3.2,3/1.8,4/.3,5/5.1,6/.78,7/2.55}{
 \pgfmathsetmacro{\bottomv}{min(\v,1)}
 \pgfmathsetmacro{\topv}{min(\v,4)}
 \fill[Pine!75] (\x-.29,0) rectangle (\x+.29,\bottomv);
 \fill[Ember!70] (\x-.29,\bottomv) rectangle (\x+.29,\topv);
 \draw[Ocean,thick] (\x-.29,0) rectangle (\x+.29,\v);}
\draw[Ink] (.4,0)--(7.6,0);
\foreach \y/\capname in {1/{t^2},4/{4t^2}}{
 \draw[dashed,Slate] (.4,\y)--(7.6,\y);
 \node[left] at (.4,\y) {$\capname$};}
\draw[decorate,decoration={brace,amplitude=3pt},Ember,thick]
 (7.8,4)--(7.8,1) node[midway,right=6pt,align=left]
 {loss at one halving\\at most $3t^2$ per bar};
\fill[Pine!75] (8.1,.15) rectangle ++(.38,.4);
\node[right] at (8.6,.35) {kept in $R(t/2)$};
\draw[Ocean,thick] (8.1,4.65) rectangle ++(.38,.4);
\node[right] at (8.6,4.85) {full $p_i^2$};
\end{tikzpicture}
\captionof{figure}{The unfilled top of the tallest bar was already
above the old cap. Only the orange portions disappear at this
halving. All four affected bars belong to the predicted set, so
its cardinality bounds their combined loss. The proof rounds \(3t^2\)
up to \(4t^2\).}\label{fig:walsh-clipped}
\end{plate}

\begin{lemma}[Energy of a one-color spectrum]\label{lem:walsh-account}
Suppose every word whose predicted set has one color under \(\zeta\)
satisfies \(|J_h(w)|\le c(l+2)+u\), with \(c\ge1\) and \(u\ge0\).
If \(p=Hx\) is supported on one color, then
\begin{equation}\label{eq:walsh-split-cost}
 n\le 8K^2\left[c\bigl(2+1024\log(1+2n/K^2)\bigr)+u\right].
\end{equation}
\end{lemma}

\begin{proof}
For the state reached after \(l\) letters, define
\[
 B(t,q,l)=8c\left[t^2(l+2)+1024K^2(D-\Psi(q))\right]+8ut^2.
\]
The first term accounts for the word already sent. The second pays
for future corrections. The last term accounts for the edits at the
current scale. We show \(R(t)\le B(t,q,l)\) by backward induction
from length \(n\). At length \(n\) the cap alone gives
\(R(t)\le4nt^2\le B(t,q,n)\), since \(D-\Psi(q)\ge0\).

At a correction, Lemma~\ref{lem:walsh-progress} gives
\[
 B(t,q',l+1)-B(t,q,l)
 \le8c\bigl[t^2-1024K^2\cdot t^2/(1024K^2)\bigr]=0.
\]
The clipped energy stays unchanged, so the bound at the next state
implies the bound at this state.

At a halving \(\Psi(q)\) stays unchanged because the distribution
is carried over to the next scale. The budget decreases by
\[
 B(t,q,l)-B(t/2,q,l+1)
 =t^2\bigl[2c(3l+5)+6u\bigr]
 \ge4t^2\bigl[c(l+2)+u\bigr].
\]
By~\eqref{eq:walsh-sandwich}, \(J_h(w)\) is monochromatic. The
hypothesis and~\eqref{eq:walsh-clip} now bound the loss of \(R\)
by the decrease of \(B\). This proves the inductive step in both cases.
At the empty word \(R(K)=n\) since \(|p_i|\le K\), and
\(\Psi(q_0)=0\). Substitution proves~\eqref{eq:walsh-split-cost}.
\end{proof}

\leanlabel{Kashin/HitBound.lean \quad The halving step with the edit term}
\begin{Verbatim}
theorem half_cost (hc : 1 ≤ c) (hu : 0 ≤ u) (x : I → ℝ) (K t : ℝ) (q : Atom I → ℝ)
    (l : ℕ) {s : ℕ} (hs : (s:ℝ) ≤ c*(l+2:ℝ) + u) :
    budget x K c (t/2) q (l+1) + 8*u*(t/2)^2 + 4*t^2*(s:ℝ)
     ≤ budget x K c t q l + 8*u*t^2 := by
\end{Verbatim}
Here \texttt{budget} omits \(8ut^2\), which is added explicitly.
The proof of \texttt{clipped\_bound} inducts on the number of
remaining letters. It needs no assertion that the decoder ever
identifies the whole support.

\subsection{Choosing the radius and returning to the two factors}

\begin{proof}[Proof of Theorem~\ref{thm:walsh-upper}]
For each \(h\) choose \(K=\sqrt n\,\kappa_h\). These choices fix
the rules in Lemma~\ref{lem:word-event}. On its simultaneous event
use \(c=8a\) and \(u=8h\) in Lemma~\ref{lem:walsh-account}. If
\(K<1\) no unit signal meets the \(\ell_1\) constraint. Otherwise
a one-color spectrum would imply
\[
 2^{22} C_h\le64\left[a\bigl(2+1024\log(1+2^{23}C_h)\bigr)+h\right].
\]
For \(a\ge3\) we have \(1+2^{23}C_h\le a^{25}(1+h/a)\).
Indeed \(2^{23}\le a^{23}\) and \(\log a\le a-1\) bound the constant
and linear terms separately. Thus
\[
 a\log(1+2^{23}C_h)\le25a\log a+h.
\]
Since \(\log a\ge1\), the right side of the previous necessary
inequality is at most \(64(2+1024\cdot25)C_h<2^{22}C_h\), a
contradiction.

For the single unedited rule put \(K^2=n/(2^{20}a\log a)\), \(c=a\),
\(u=0\). Here \(a\ge67\) and
\(1+2^{21}a\log a\le a^{24}\), using \(\log a\le a\) and
\(2^{22}\le a^{22}\). Now~\eqref{eq:walsh-split-cost} would imply
\(2^{20}\le8(2+1024\cdot24)\), again impossible.

In either case the spectrum of every eligible unit \(x\) meets
both colors. Homogeneity gives \(\operatorname{Split}(\zeta,K/\sqrt n)\).
For clarity, the two signals \(z\pm P_\zeta z\) lie in the respective
color spaces, since applying \(F\) gives \((I\pm D_\zeta)Fz\).
For \(z\ne0\) the larger of their norms is at least \(\sqrt2\|z\|\)
by the parallelogram identity. The corresponding signal \(v\) is
nonzero and misses one color, so the contrapositive of the split
condition gives
\[
 f(z)+f(P_\zeta z)\ \ge f(v)>\frac{K}{\sqrt n}\|v\|
 \ge \frac{\sqrt2 K}{\sqrt n}\|z\|.
\]
Consequently \(\tau\ge\sqrt2 K/\sqrt n\). The duality and block
estimates in Section~\ref{sec:walsh-together} give both assertions.
\end{proof}

Combining the single-mask estimate with Corollary~\ref{cor:walsh-size}
costs only the sum of the two failure probabilities. In particular,
for either law, with probability tending to one,
\[
 K_*^2\asymp d\log d,\qquad
 \alpha_*^{-1}\asymp d\log d .
\]
Here \(\mu\le\tau\le2\mu\) gives the second comparison. The joint
events are \texttt{sharp\_independent} and \texttt{sharp\_half}
in \texttt{Kashin/Sharp.lean}. The lower estimate uses a subspace
witness as in Green~\cite[Proposition 27]{green} and
Mrazovi\'c~\cite[Section 6]{mrazovic}. For an arbitrary mask the
affine witnesses of~\cite[Lemma 4]{gmpt} and
\cite[Proposition 6.1]{bastioni} guarantee the smaller order
\(d\) as a lower bound for \(K_*^2\). The upper estimate proved here
controls every edited mask. Whether an affine witness survives the
edits is a separate lower-bound question.

\section{How many changes can the best repair exploit?}\label{sec:resilience}

Return to Theorem~\ref{thm:edits}. The upper bound there applies to
every edit at once. To make the cost large we can just paint a flat
one color. To make it small we would need to destroy \emph{every}
large monochromatic flat. We prove that even a set of deletions selected
after seeing all signs misses at least one large all-plus flat.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[Slate!10] (7.8,2.11)--(12.85,2.11)--(12.85,.67)--(10.75,.67)--cycle;
\draw[Slate,->] (1.1,.18)--(13.57,.18) node[right] {$h$};
\draw[Slate,->] (1.1,.18)--(1.1,4.21) node[above] {$K_*^2$};
\foreach \x/\lab in {3.5/{s_0},7.8/{n/d},10.75/{n\log d/d},12.85/{n}}{
 \draw[guide,dashed] (\x,.18)--(\x,2.11);
 \node[below=2pt] at (\x,.18) {$\lab$};}
\draw[guide] (1.1,.67)--(12.85,.67);
\node[left] at (1.1,.67) {$d$};
\node[left] at (1.1,2.11) {$s_0$};
\draw[Ember,line width=1.6pt] (1.1,2.19)--(3.5,2.19)--(12.85,4.04);
\draw[Pine,line width=1.45pt,dashed] (1.1,2.04)--(7.8,2.04)--(10.75,.67)--(12.85,.67);
\draw[Ocean,densely dotted,very thick] (7.8,2.11)--(12.85,2.11);
\node[Ember,above] at (8.36,3.21) {worst edit};
\node[Pine,below] at (4.23,1.97) {best edit};
\node[align=center,font=\scriptsize,Slate] at (11.41,1.43) {bounds for the\\best edit differ};
\node[tag] at (3.18,3.58) {order of magnitude};
\end{tikzpicture}
\captionof{figure}{The two effects of changing up to $h$ signs.
Here $s_0=d\log d$. The solid curve has order $s_0+h$.
The dashed lower bound for the minimum starts to fall at $n/d$.
Keeping the original mask gives the dotted upper bound. Positions of
the transitions are schematic, with separate scales on the two axes.}
\label{fig:repair-orders}
\end{plate}

\subsection{A deletion set chosen after the draw}
Let $G=\mathbb F_2^d$, $n=2^d$, $S=\{x:\sigma_x=+1\}$ and
$H\subseteq S$. We use the same letters for the two sets and their
indicators. Put $\alpha=|H|/n$. Write $r=\lfloor(\log_2 d)/4\rfloor$,
$N=2^r$ and $\lambda=2^{-8N}$. In this section $r\ge10$.
We call $k$ admissible when
\begin{equation}\label{eq:admissible}
 2r\le k\le6r,\qquad 64\cdot2^k\le rd .
\end{equation}
The next result is the part of the argument in which the order of
the choices matters most.

\begin{theorem}[Surviving flats]\label{thm:survival}
For independent fair signs, outside an event of probability at most
$2(6r+1)2^{-N}$, the following holds for every admissible $k$ and
every $H\subseteq S$. If $s=2^k$ and $64\alpha s\le r$, there is
an affine $k$-flat in $S\setminus H$. For a uniform half, at most
twice the displayed failure probability suffices.
\end{theorem}
\needspace{10\baselineskip}
\leanlabel{Kashin/Survival.lean and Resilience.lean \quad Quantifiers over the holes}
\begin{Verbatim}[fontsize=\footnotesize]
def Holds (k h : ℕ) (σ : X → Bool) : Prop :=
  ∀ H : X → Bool, (∀ x, H x = true → σ x = true) →
    (univ.filter (fun x => H x = true)).card ≤ h →
    ∃ g : Trial k X, Function.Injective (fun a => g (liftPt a)) ∧
      ∀ a, σ (g (liftPt a)) = true ∧ H (g (liftPt a)) = false

def Protect (d r : ℕ) (σ : X → Bool) : Prop :=
  ∀ k, Window d r k → Holds k (budget d r k) σ
\end{Verbatim}
Here the Boolean value \texttt{true} means membership, and
$\texttt{budget}\ d\ r\ k=\lfloor rn/(64s)\rfloor$.
The hypotheses about $d,r$ in \texttt{Window} are $r\ge10$ and
$2^{4r}\le d$, in addition to~\eqref{eq:admissible}.

Why is one more logarithm available? A count of incidences between
points and flats can certify survival by bounding the sum of the
degrees of the deleted points. Even in a perfectly regular family
this test only works when $s|H|<|S|$. We need to allow $s|H|/n$
of order $r$. A pointwise sum counts a flat hit in several places
several times. We will measure joint hits up to a rank threshold.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\ttl in {0/{count incidences},7.45/{count the union}}{
 \begin{scope}[shift={(\x,0)}]
 \node[tag] at (3.06,2.45) {\ttl};
 \foreach \y/\h in {1.72/{H_1},.98/{H_2},.24/{H_3}}{
   \node[Ember,left] at (.53,\y) {$\h$};
   \draw[guide] (.74,\y)--(5.54,\y);}
 \foreach \i in {0,...,5}{
    \node[Slate,font=\scriptsize] at ({.93+.85*\i},-.29) {$F_{\i}$};}
 \ifdim\x pt>0pt
  \foreach \i in {0,1,2,3}{
    \fill[Ember!12,rounded corners=2pt] ({.64+.85*\i},-.02) rectangle ++(.58,2.01);}
  \foreach \i in {4,5}{
    \draw[Pine,rounded corners=2pt,thick] ({.64+.85*\i},-.02) rectangle ++(.58,2.01);}
 \fi
 \foreach \i/\j in {0/0,1/0,2/0,1/1,2/1,3/1,1/2,3/2}{
   \fill[Ember] ({.93+.85*\i},{1.72-.74*\j}) ++(-.082,-.082) rectangle ++(.164,.164);}
 \end{scope}}
\draw[flow] (5.92,1.02)--(6.98,1.02);
\end{tikzpicture}
\captionof{figure}{Three individual holes $H_i$ make eight incidences
with six candidate flats $F_i$ in this schematic table. Only four
columns are hit. The two outlined flats survive. The proof uses
joint hit probabilities to recover this distinction.}
\label{fig:hit-union}
\end{plate}

\subsection{Keep one coordinate of every point as a label}
Fix an admissible $k$ and write $A=\mathbb F_2^k$. Choose a uniform
linear map $g:\mathbb F_2^{k+1}\to G$, and write $e_a=(1,a)$ and
$\phi a=g(e_a)$. Thus $\phi$ ranges over all affine maps, including
degenerate ones. Split $G$ into two coordinate blocks of dimensions
$v=\lfloor d/2\rfloor$ and $w=d-v$. Write
$\phi a=(t_a,y_a)$ in these blocks.
Keep a map only when all the first components $t_a$ are distinct.
Indeed, each nonzero difference of two input points maps to zero in
the first block with probability $2^{-v}$, and there are at most
$2^k-1$ such differences. The discarded fraction is at most $2^{k-v}$.
The extra requirement makes it possible to compare two extensions
point by point.

For a given draw $S$ use the nonnegative weight
\[
 W(\phi)=\mathbf1_{\{a\mapsto t_a\text{ injective}\}}
          \prod_{a\in A}2S(\phi a).
\]
We do not divide by its random average. Positive weight means an
embedded flat entirely in $S$. Put $Z_a=H(\phi a)$ and
$Z_J=\prod_{a\in J}Z_a$. To prove Theorem~\ref{thm:survival} we need
$\mathbb E_\phi W\prod_{a\in A}(1-Z_a)>0$.
The comparison that will make this possible is
\begin{equation}\label{eq:low-moments}
 \left|\mathbb E_\phi W Z_J-
          2^{|J|}\mathbb E_\phi Z_J\right|
 \le E_r:=2^N(1+N)\lambda
 \quad(\operatorname{rk}J\le r).
\end{equation}
Here $\operatorname{rk}J=\dim\operatorname{span}\{e_a:a\in J\}$.
The price $2^{|J|}$ is forced by $H\subseteq S$. A vertex in a hole
automatically passes its plus test. We next prove the comparison on
an event that only refers to the original mask.

\subsection{Varying the map outside a fixed affine span}
Let $J$ have rank $j\le r$. Put $V=\operatorname{span}\{e_a:a\in J\}$,
$B=\{a:e_a\in V\}$, and $b=k+1-j$. A quotient map
$\pi:\mathbb F_2^{k+1}\to\mathbb F_2^b$ with kernel $V$ exists by
extending a basis. We have $|B|\le2^j$. On $A\setminus B$ the labels
$\pi e_a$ are nonzero and each occurs at most $2^j$ times.
For $J=\varnothing$ this says $B=\varnothing$ and $b=k+1$.

Choose an independent uniform linear map
$f:\mathbb F_2^b\to\mathbb F_2^w$ and replace $\phi$ by
\[
 \phi_f a=(t_a,y_a+f(\pi e_a)).
\]
For fixed $f$ this is a translation on the space of all $g$.
It preserves the law, the first components, and the values on $B$.

\begin{plate}
\begin{tikzpicture}[x=.92cm,y=.83cm]
\node[tag] at (1.76,3.78) {input labels};
\node[tag] at (8.54,3.78) {two completions at fixed first coordinates};
\foreach \i in {0,...,5}{
 \pgfmathsetmacro{\c}{4.66+1.58*\i}
 \draw[Slate!35] (\c,.18)--(\c,3.16);
 \node[Slate,below] at (\c,.13) {$t_{\i}$};}
\draw[guide,->] (4.12,.13)--(13.45,.13);
\draw[guide,->] (4.12,.13)--(4.12,3.32) node[left] {$y$};
\fill[Pine!11,rounded corners=2pt] (4.28,.27) rectangle (6.65,3.08);
\foreach \i/\ya/\yb in {0/1.08/1.08,1/2.07/2.07,2/.72/2.46,3/2.63/1.18,4/1.52/1.52,5/1.08/2.83}{
 \pgfmathsetmacro{\c}{4.66+1.58*\i}
 \draw[Ocean,very thick,fill=Ocean!13] (\c,\ya) circle(.13);
 \draw[Ember,line width=1pt] (\c,\yb) ++(-.14,-.14) rectangle ++(.28,.28);}
\foreach \i in {0,1,2,3,4,5}{
 \pgfmathtruncatemacro{\xx}{mod(\i,2)}
 \pgfmathtruncatemacro{\yy}{int(\i/2)}
 \node[circle,draw=Slate,inner sep=2pt] at ({.8+1.58*\xx},{2.74-1.04*\yy}) {$a_{\i}$};}
\draw[Pine,rounded corners=3pt,very thick] (.29,2.28) rectangle (2.93,3.19);
\node[Pine,font=\scriptsize] at (1.59,2.74) {$B$};
\node[Pine,font=\scriptsize] at (5.48,2.76) {$\pi e_a=0$};
\node[Slate,above,font=\scriptsize] at (10.98,1.79) {overlap};
\draw[flow] (3.15,1.34)--(3.89,1.34);
\end{tikzpicture}
\captionof{figure}{Six selected vertices illustrate the comparison.
The circle and square represent two choices of $f$. On $B$ they
must coincide. Elsewhere, distinct first components ensure that
an overlap can only occur within one column, as at $t_4$.}
\label{fig:extensions}
\end{plate}

Let $D_J(g)$ be zero if the first components repeat and otherwise put
\[
 D_J(g)=\mathbb E_f\prod_{a\notin B}2S(\phi_f a).
\]
The quantity $D_J$ depends on $S$, never on $H$. Averaging the
translation and using $S H=H$ gives the identity
\begin{align}
 \mathbb E_\phi WZ_J
 &=\mathbb E_g D_J(g)\,V_J(g),\label{eq:transport}\\
 V_J(g)&=2^{|B|}Z_J\prod_{a\in B\setminus J}S(\phi a).\nonumber
\end{align}
Thus the cost of replacing $D_J$ by one is at most
$2^{|B|}\Gamma_J$, where $\Gamma_J=\mathbb E_g |D_J(g)-1|$.
This deterministic inequality holds for every choice of the holes.

\begin{lemma}[Cost of the extension]\label{lem:extension-cost}
Under independent signs, for $m_0=\lfloor d/8\rfloor$,
\[
 \mathbb E_S\Gamma_J \le 2^{k-v}+\sqrt{(k+1)2^{-m_0}}.
\]
\end{lemma}
\begin{proof}
Fix $g$ with distinct first components. The factor in the average
defining $D_J$ has expectation one, since all sampled signs are
distinct. In its second moment use two maps $f,f'$. Each common
sample contributes a factor two, because $\mathbb E(2S)^2=2$.
Every other sample contributes one. By construction a common point
requires $(f-f')(\pi e_a)=0$ at the \emph{same} $a$. If the kernel of
$f-f'$ has dimension $i$, there are at most $2^j(2^i-1)$ such vertices.

For fixed $f$, the difference is uniform among linear maps to
$\mathbb F_2^w$. An ordered independent list of $i$ vectors is
annihilated with probability $2^{-iw}$, since we may extend the list
to a basis. There are at most $2^{bi}$ lists.
The nullity-zero term contributes at most one to the second moment.
Subtracting the square of the mean gives
\[
 \mathbb E_S(D_J(g)-1)^2
 \le \sum_{i=1}^b 2^{-i(w-b)+2^j(2^i-1)} .
\]
The saving in the exponent must pay for all the repeated vertices.
Here $b\ge r$ and $w-b\ge d/4$ since $k\le6r$ and $d\ge2^{4r}$.
In particular
\[
 2\cdot2^j2^b=4s\le rd/16\le b(w-b),\qquad 2m_0\le w-b.
\]
For $1\le i\le b$, $2^i/i\le 2^b/b$, as seen by comparing two
consecutive terms. Hence $2^j(2^i-1)\le i(w-b)/2$. The sum is
at most $b2^{-m_0}$. Cauchy--Schwarz gives the square root bound
on the mean absolute deviation. Finally average over $g$, using
$b\le k+1$ and the bound $2^{k-v}$ on repeated first components.
\end{proof}

\needspace{9\baselineskip}
\leanlabel{Kashin/TransportMean.lean \quad The two dimension inequalities}
\begin{Verbatim}
theorem gapJ_mean (J : Finset (V k))
    (h : 2*2^(rankJ J)*2^(bdim J) ≤ bdim J*(w-bdim J)) (hm : 2*m ≤ w-bdim J) :
    (𝔼 σ : SplitSpace v w → Bool, gapJ σ J) ≤
      (2:ℝ)^k/2^v + Real.sqrt (((k:ℝ)+1)/2^m) := by
\end{Verbatim}
In this declaration \texttt{m} is the auxiliary integer $m_0$.
We still have to replace the internal plus tests in $V_J$ by their
averages. The values on $B$ cannot be randomized while fixing $J$,
so we change the argument.

\subsection{Removing the remaining signs inside the affine span}\label{sec:cube-mix}

Inside \(B\) we still ask that every vertex outside \(J\) land on
a plus sign. Its indicator is \(S=(1+\sigma)/2\). We want to replace
each of these indicators by \(1/2\), even though the values of an
affine map on \(J\) already determine its values on \(B\).
The difference at one vertex is \(\sigma/2\). We will isolate this
one sign by repeated Cauchy--Schwarz, with one application per
coordinate of the linear span. This works for every choice of the
other bounded factors, including a deletion set chosen after the draw.

\paragraph{Two uses of the same cube.}
For a real function \(f\) on \(G\) define
\[
 \Delta_y f(x)=f(x)f(x+y),\qquad
 C_0(f)=\mathbb E_x f(x),\qquad
 C_{t+1}(f)=\mathbb E_y C_t(\Delta_y f).
\]
All averages are uniform, with independent variables unless specified.
Unfolding this recursion gives
\begin{equation}\label{eq:mixed-cube}
 C_t(f)=\mathbb E_{x,y_1,\ldots,y_t}
 \prod_{a\in\mathbb F_2^t}f\left(x+\sum_{i=1}^t a_i y_i\right).
\end{equation}
Indeed, the extra bit in dimension \(t+1\) indexes the two copies of
the smaller cube, one translated by the new \(y\). The parameters
\(x,y_1,\ldots,y_t\) are precisely the images of a basis under a
uniform linear map \(g:\mathbb F_2\times\mathbb F_2^t\to G\).
Thus the argument of \(f\) is \(g(1,a)\), including when some
directions are linearly dependent.

For \(t\ge1\),
\begin{equation}\label{eq:cube-mean}
 |\mathbb E f|^{2^t}\le C_t(f).
\end{equation}
To see this, first omit the absolute value. At order zero this gives
equality. For the induction step, the pair \((x,x+y)\) is uniform on
\(G^2\), so \((\mathbb E f)^2=\mathbb E_y\mathbb E_x\Delta_y f(x)\).
For any real \(D\), repeated Cauchy--Schwarz gives
\((\mathbb E D)^{2^t}\le\mathbb E D^{2^t}\): square the mean, bound
by the mean square, and iterate on \(D^2\). Therefore
\[
 (\mathbb E f)^{2^{t+1}}
 \le\mathbb E_y(\mathbb E_x\Delta_y f(x))^{2^t}
 \le\mathbb E_y C_t(\Delta_y f)=C_{t+1}(f).
\]
The positive-order exponent is even, proving~\eqref{eq:cube-mean}.
In particular \(C_t(f)\ge0\), and we write
\(\|f\|_{U^t}=C_t(f)^{1/2^t}\) for \(t\ge1\).
Applied to \(f=1-2H\) and \(k\ge1\), this gives the lower bound
needed for the signed product,
\begin{equation}\label{eq:holes-cube}
 \mathbb E_\phi\prod_{a\in A}(1-2H(\phi a))
 = C_k(1-2H)\ge |1-2\alpha|^s .
\end{equation}

For the original independent signs, the same cube admits an
\emph{upper} bound in expectation. Put \(N=2^r\), \(r\ge1\).
Hold \(g\) fixed in~\eqref{eq:mixed-cube}. If \(g(1,0)\) appears
only once, flipping the sign there pairs masks with opposite
products. The average over masks vanishes. Otherwise some
\(a\ne0\) satisfies \(g(0,a)=0\), and the product is at most one.
For each such \(a\), extend \((0,a)\) to a basis. Its image is
uniform on \(G\), so this collision has probability \(1/n\).
A union bound and then Markov's inequality give
\begin{equation}\label{eq:cube-tail}
 \mathbb E_\sigma C_r(\sigma)\le (N-1)/n\le N/n,\qquad
 \Pr_\sigma\{\|\sigma\|_{U^r}>\lambda\}
 \le\frac{N}{n\lambda^N},\qquad \lambda=2^{-8N}.
\end{equation}

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \dx/\ttl in {0/{distinct images},7.1/{one zero direction}}{
 \begin{scope}[shift={(\dx,0)}]
 \node[tag] at (2.65,2.16) {\ttl};
 \draw[guide] (0,0) rectangle (1.45,1.45);
 \foreach \i/\j/\lab in {0/0/00,1.45/0/10,0/1.45/01,1.45/1.45/11}{
  \fill[Ocean] (\i,\j) circle (2.5pt);
  \node[font=\scriptsize,fill=white,inner sep=.5pt] at
    ({.28+.61*\i},{.23+.68*\j}) {\lab};}
 \draw[flow] (1.8,.725)--(3.02,.725) node[midway,above] {$\phi$};
 \end{scope}}
\draw[guide] (3.5,0)--(5.2,0)--(5.65,1.45)--(3.95,1.45)--cycle;
\foreach \i/\j/\sg in {3.5/0/+,5.2/0/-,3.95/1.45/+,5.65/1.45/-}{
 \fill[Ocean!12] (\i,\j) circle (6pt);
 \node[Ocean] at (\i,\j) {$\sg$};}
\draw[Ember,thick] (3.5,0) circle (8pt);
\node[below,Ember] at (3.5,-.3) {flip once};
\draw[guide] (10.7,.725)--(12.55,.725);
\foreach \i/\lab/\sg in {10.7/{00,01}/+,12.55/{10,11}/-}{
 \draw[Pine,thick,fill=Pine!8] (\i,.725) circle (7pt);
 \node[Pine] at (\i,.725) {$\sg$};
 \node[above,font=\scriptsize] at (\i,1.03) {\lab};
 \node[below] at (\i,.4) {$({\sg}1)^2$};}
\end{tikzpicture}
\captionof{figure}{Average the four signs of a square by first
fixing its affine image. On the left, changing the circled sign
negates the product. On the right the second direction vanishes,
so each image occurs twice. Counting possible collisions with the
image of \(00\) bounds the part that can escape cancellation.}
\label{fig:cube-collision}
\end{plate}

\leanlabel{Kashin/CubeMoment.lean \quad Averaging over independent signs}
\begin{Verbatim}
theorem cube_moment (X : Type) [AddCommGroup X] [Module K X] [Fintype X] (r : ℕ) :
    (𝔼 σ : X → Bool, cube r (fun x => if σ x then (1:ℝ) else -1)) ≤
      (2:ℝ)^r / Fintype.card X := by
\end{Verbatim}

\paragraph{Choosing the forms that isolate one sign.}
Return to \(A=\mathbb F_2^k\). Write \(e_a=(1,a)\),
\(P=\operatorname{span}\{e_b:b\in J\}\), \(j=\dim P\le r\) and
\(B=\{a:e_a\in P\}\). The lift is injective, so
\(J\subseteq B\) and \(|B|\le2^j\le N\).
Fix \(a_0\in B\). We seek \(r\) linear forms \(\chi_i\) that all
equal one on \(e_{a_0}\), while every other lift in \(B\) receives
a zero from some form. The reason for this choice is that the shift
\(g\mapsto g+\chi_i y\), where \((\chi_i y)(v)=\chi_i(v)y\),
moves the distinguished image by \(y\) but fixes the images where
\(\chi_i=0\).

Choose coordinates on \(P\), extend the coordinate forms to the
ambient space by completing a basis, and pad with zero forms to get
\(f_1,\ldots,f_r\). Let \(\pi(t,a)=t\). In \(\mathbb F_2\) set
\[
 \chi_i=f_i+\bigl(1-f_i(e_{a_0})\bigr)\pi .
\]
On the slice \(t=1\) this tests equality of the \(i\)-th coordinate
with that of \(e_{a_0}\). Distinct lifts in \(P\) differ in some
coordinate, which proves the separation property. Each padded form
becomes \(\pi\), so extra rounds keep the distinguished vertex.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset/\head/\cnt in {0/{\text{start}}/4,3.55/{\chi_1=x_1}/2,7.1/{\chi_2=x_2}/1,10.65/{\chi_3=\pi}/1}{
 \begin{scope}[shift={(\offset,0)}]
 \node[tag] at (.87,2.4) {$\head$};
 \draw[guide] (0,0) rectangle (1.75,1.55);
 \foreach \i/\j/\bits/\ord in {0/0/00/4,0/1.55/01/3,1.75/0/10/2,1.75/1.55/11/1}{
  \ifnum\ord>\cnt
   \draw[Slate!65] (\i-.12,\j-.12)--(\i+.12,\j+.12)
      (\i-.12,\j+.12)--(\i+.12,\j-.12);
  \else
   \ifnum\ord=1
    \draw[Ember,thick,fill=Ember!10] (\i,\j) circle (5pt);
    \fill[Ember] (\i,\j) circle (2pt);
   \else
    \fill[Ocean] (\i,\j) circle (3pt);
   \fi
  \fi
  \node[font=\scriptsize] at ({.36+.59*\i},{.28+.64*\j}) {\bits};}
 \end{scope}}
\foreach \x in {2.13,5.68,9.23}
 \draw[flow] (\x,.78)--++(1,0);
\foreach \x/\m in {.875/1,4.425/2,7.975/4,11.525/8}
 \node[below] at (\x,-.25) {$\m$};
\end{tikzpicture}
\captionof{figure}{Keep \(a_0=11\) on a square of lifted rank three.
A cross marks a factor removed by Cauchy--Schwarz. The first two
forms isolate \(11\). The last form keeps it and doubles the
number of copies once more. The numbers below count copies of
the distinguished function, ending with the eight factors of
a three-dimensional cube.}\label{fig:cube-forms}
\end{plate}

\begin{lemma}[Isolating a vertex]\label{lem:cube-isolate}
If \(|F_a(x)|\le1\) for \(a\in B\), \(x\in G\), then
\begin{equation}\label{eq:cube-isolate}
 \left|\mathbb E_g\prod_{a\in B} F_a(g e_a)\right|^{2^r}
 \le C_r(F_{a_0}).
\end{equation}
\end{lemma}
\begin{proof}
For a full \(r\)-cube the analogous estimate follows from the Cauchy--Schwarz--Gowers
inequality~\cite[Exercise 1.3.19]{tao}, since every other function
has uniformity norm at most one. We give the iteration directly on
the lifted vertices so that the number of rounds depends on their rank.

We prove the estimate without the absolute value for a current
set \(T\subseteq B\) containing \(a_0\) and any list of \(t\) forms
with the separation property on \(T\). The power is \(2^t\) and
the right side is \(C_t(F_{a_0})\). For \(t=0\) the separation
property forces \(T=\{a_0\}\). Since \(e_{a_0}\ne0\), the value
\(g e_{a_0}\) is uniform by basis extension. Thus the average is
exactly \(C_0(F_{a_0})\), which can be negative. This is why we
defer taking an absolute value until the end.

Let the first form be \(\chi\). Put \(T'=\{a\in T:\chi(e_a)=1\}\)
and write \(D(g)\) for the product on \(T\setminus T'\), \(Q(g)\)
for the product on \(T'\). Translation by \(\chi y\) permutes the
linear maps and fixes \(D\). Therefore
\[
 \mathbb E_g D(g)Q(g)=\mathbb E_g D(g)\,\mathbb E_y Q(g+\chi y).
\]
By Cauchy--Schwarz and \(|D|\le1\), the square of this expression is
at most
\begin{align*}
 \mathbb E_g\bigl(\mathbb E_y Q(g+\chi y)\bigr)^2
 &=\mathbb E_{g,y,h}Q(g+\chi y)Q(g+\chi(y+h))\\
 &=\mathbb E_h\mathbb E_g\prod_{a\in T'}
          \Delta_h F_a(g e_a).
\end{align*}
The first equality uses two independent shifts \(y,y+h\).
For the second, replace \(g+\chi y\) by a fresh uniform \(g\).
Every remaining image is translated by the same \(h\).

Raise this nonnegative upper bound to \(2^{t-1}\) and move the
power inside the average over \(h\) using the mean-power inequality
above. For each fixed \(h\), the new functions \(\Delta_h F_a\)
are still bounded by one in magnitude. The distinguished vertex
survives, and each other survivor must be separated by one of the
remaining forms since the first form took value one there.
The induction hypothesis bounds the resulting inner power by
\(C_{t-1}(\Delta_h F_{a_0})\). Averaging gives \(C_t(F_{a_0})\)
by definition. Taking \(T=B\), \(t=r\ge1\) restores the absolute
value because the final exponent is even.
\end{proof}

\paragraph{Replacing indicators one at a time.}
Assume \(\|\sigma\|_{U^r}\le\lambda\). For \(T\subseteq B\setminus J\)
let \(M(T)\) be the average over \(\phi\) of a product on \(B\).
Use \(H(\phi a)\) on \(J\), \(S(\phi a)\) on \(T\) and \(1/2\)
elsewhere. For \(a_0\in(B\setminus J)\setminus T\), the difference
\(M(T\cup\{a_0\})-M(T)\) replaces just one factor by
\(S(\phi a_0)-1/2=\sigma(\phi a_0)/2\).
By Lemma~\ref{lem:cube-isolate} its magnitude is at most
\(\lambda/2\), which we bound by \(\lambda\).
Starting at \(T=\varnothing\) and adding one vertex at a time gives
\[
 |M(B\setminus J)-M(\varnothing)|\le |B\setminus J|\lambda.
\]
Since \(SH=H\), the first endpoint also allows an extra factor \(S\)
on every vertex in \(J\). At the other endpoint, multiplying by
\(2^{|B|}\) cancels the halves outside \(J\). Consequently
\begin{equation}\label{eq:span-mix}
 \left|
  2^{|B|}\mathbb E_\phi\!
   \left[\prod_{a\in B\setminus J}S(\phi a)
         \prod_{a\in J}H(\phi a)\right]
  -2^{|J|}\mathbb E_\phi\prod_{a\in J}H(\phi a)
 \right|\le 2^N N\lambda .
\end{equation}
If \(B=J\) no replacement is needed. The argument is deterministic
on the cube event and imposes no independence between \(H\) and \(S\).

\needspace{9\baselineskip}
\leanlabel{Kashin/SpanWeight.lean \quad Removing the factors on the span}
\begin{Verbatim}
theorem local_discrepancy {J : Finset (V k)}
    (hr : 0 < r) (hj : rankJ J ≤ r) {σ : X → Bool} {ε : ℝ} (he : 0 ≤ ε)
    (hc : cube r (spin σ) ≤ ε^(2^r)) (H : X → Bool)
    (hH : ∀ x, H x = true → σ x = true) :
    |(𝔼 g, localWeight σ H J g) - (2:ℝ)^J.card * (𝔼 g, bits H g J)| ≤
      (2:ℝ)^(2^r) * ((2:ℝ)^r * ε) := by
\end{Verbatim}
In this declaration \texttt{σ} stores the positive set as a Boolean
function, \texttt{spin σ} is its sign function, and \(\varepsilon\)
is the chosen bound \(\lambda\). The factor \(2^{|B|}\) is included
in \texttt{localWeight}.

\subsection{One event for all low ranks}\label{sec:low-ranks}

For each admissible $k$ we control just two random variables,
\[
 C_r(\sigma),\qquad
 \Gamma=\sum_{J\subseteq A\,:\,\operatorname{rk}J\le r}\Gamma_J.
\]
This is a sum over subsets of the \emph{domain} of a trial. It is
small enough to estimate without counting any possible $H$ in the
much larger ambient space.

Indeed, choose a basis of the lifted span from $J$, pad to $r$ entries
with a blank symbol, and then choose $J$ inside its closure.
The ordered list has at most $(s+1)^r$ possibilities. Each closure has
at most $N=2^r$ points, so the total number of sets is at most
\[
 (s+1)^r2^N\le2^{(k+1)r+N}\le2^{2N}.
\]
For the last step use $(6r+1)r\le2^r$. It holds at $r=10$ and the
left side grows by a factor less than two in each subsequent step.
Since $d\ge N^4$, $N\ge1024$ and $k+1\le N$, we also have
\[
 k+12N\le v,\qquad k+1+24N\le m_0,\qquad r+N+8N^2\le d .
\]
Both terms in the bound of Lemma~\ref{lem:extension-cost} are at most
$2^{-12N}$. For the square root use $k+1\le 2^{k+1}$.
Consequently Markov's inequality and~\eqref{eq:cube-tail} give
\[
 \Pr(\Gamma>\lambda)\le \frac{2^{2N}\cdot2\cdot2^{-12N}}{\lambda}
 \le2^{-N},\qquad
 \Pr(C_r(\sigma)>\lambda^N)\le\frac{2^r}{n\lambda^N}\le2^{-N}.
\]
On the complementary event, apply~\eqref{eq:transport} with
$\Gamma_J\le\Gamma\le\lambda$, then~\eqref{eq:span-mix}.
The errors add to $2^N\lambda+2^NN\lambda$.
This proves~\eqref{eq:low-moments} for all these $J$ and \emph{all}
choices of $H\subseteq S$.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small]
\node[draw=Ink,rounded corners=2pt,fill=Mist!60,align=center,
 minimum width=2.4cm,minimum height=1cm] (draw) at (1.29,1.1) {draw $S$};
\node[draw=Ocean,rounded corners=2pt,fill=Ocean!6,align=center,
 minimum width=3.73cm,minimum height=1.02cm] (outside) at (5.54,1.98)
 {extensions outside $B$\\$\Gamma\le\lambda$};
\node[draw=Pine,rounded corners=2pt,fill=Pine!6,align=center,
 minimum width=3.73cm,minimum height=1.02cm] (inside) at (5.54,.22)
 {signs inside $B$\\$C_r(\sigma)\le\lambda^N$};
\node[draw=Ink,rounded corners=2pt,align=center,minimum width=2.97cm,
 minimum height=1.12cm] (event) at (9.86,1.1) {one event\\for each $k$};
\node[draw=Ember,rounded corners=2pt,fill=Ember!7,align=center,
 minimum width=2.46cm,minimum height=1.12cm] (holes) at (13.45,1.1)
 {choose any\\$H\subseteq S$};
\draw[flow] (draw.east)--(outside.west);
\draw[flow] (draw.east)--(inside.west);
\draw[flow] (outside.east)--(event.west);
\draw[flow] (inside.east)--(event.west);
\draw[->,very thick,Ember] (event.east)--(holes.west);
\end{tikzpicture}
\captionof{figure}{The two probability estimates depend only on
the random set. The holes enter through bounded factors after both
estimates have been made. No union bound over possible edits is needed.}
\label{fig:event-order}
\end{plate}

\needspace{9\baselineskip}
\leanlabel{Kashin/UniformTrial.lean \quad Before the holes are chosen}
\begin{Verbatim}
def Regular (k r : ℕ) (σ : SplitSpace v w → Bool) : Prop :=
  cube r (spin σ) ≤ (slack r)^(2^r) ∧ totalGap k r σ ≤ slack r

theorem regular_failure (h : Window d r k) :
    probability (allMasks (Board d)) (fun σ => ¬Regular k r σ) ≤
      2/(2:ℝ)^(2^r) := by
\end{Verbatim}

\subsection{Why stop inclusion--exclusion at a rank?}\label{sec:rank-stop}

Three distinct vertices of a binary cube can determine the fourth
vertex of a square. For example, an affine map satisfies
\[
 \phi(110)=\phi(000)+\phi(100)+\phi(010).
\]
Thus four hits of \(H\) need not cost four independent factors of
\(\alpha\). We will stop expanding a product only when we have
selected \(r\) independent lifted vertices. A dependent vertex
can be left inside its original factor, even in the signed product
where a hit changes \(+1\) to \(-1\).

For \(a\in A=\mathbb F_2^k\) write \(e_a=(1,a)\), and let
\(\operatorname{rk}J\) be the dimension of the span of the \(e_a\)
for \(a\in J\). For scalars \(z_a\) put \(z_J=\prod_{a\in J}z_a\),
with \(z_\varnothing=1\).

\begin{lemma}[Truncation by rank]\label{lem:rank-stop}
For \(0\le z_a\le1\), \(0\le u\le2\) and every integer \(r\ge0\),
\begin{equation}\label{eq:rank-stop}
 \left|\prod_{a\in A}(1-u z_a)-
   \sum_{\substack{J\subseteq A\\\operatorname{rk}J<r}}
      (-u)^{|J|}z_J\right|
 \le u^r\!
   \sum_{\substack{J\subseteq A\\|J|=\operatorname{rk}J=r}}z_J .
\end{equation}
\end{lemma}

\leanlabel{Kashin/Truncate.lean \quad Arbitrary lifts into a finite-dimensional space}
\begin{Verbatim}
theorem truncation (s : Finset A) (r : ℕ) (hz : ∀ i, z i ∈ Set.Icc (0:ℝ) 1)
    (hu : u ∈ Set.Icc (0:ℝ) 2) :
    |(∏ a ∈ s, (1-u*z a)) -
      ∑ J ∈ s.powerset with rank K e J < r, (-u)^J.card * ∏ a ∈ J, z a| ≤
    u^r * ∑ J ∈ powersetCard r s with rank K e J = r, ∏ a ∈ J, z a := by
\end{Verbatim}
Here the Lean variable \texttt{s} is a finite set. In our
application it is all of \(A\), whose cardinality we denote by \(s\).

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(.45,.2)}]
 \fill[Ocean!7] (0,0) rectangle (2.45,1.8);
 \draw[guide] (0,0) rectangle (2.45,1.8);
 \draw[guide] (.9,.85) rectangle (3.35,2.65);
 \foreach \x/\y in {0/0,2.45/0,0/1.8,2.45/1.8}
   \draw[guide] (\x,\y)--++(.9,.85);
 \foreach \x/\y/\bits/\side in {0/0/000/below,2.45/0/100/below,0/1.8/010/above}{
   \fill[Ocean] (\x,\y) circle (3pt);
   \node[\side,Ocean] at (\x,\y) {\bits};}
 \draw[Pine,very thick,fill=white] (2.45,1.8) circle (3.5pt);
 \node[above,Pine] at (2.45,1.85) {110};
 \fill[Ember] (.9,.85) ++(0,.12)--++(.12,-.12)--++(-.12,-.12)--++(-.12,.12)--cycle;
 \node[above left,Ember] at (.9,.85) {001};
\end{scope}
\begin{scope}[shift={(5.1,.1)}]
 \node[tag,anchor=west] at (0,2.85) {one branch, stopping rank $4$};
 \foreach \x/\bits/\rank in {0/000/1,1.5/100/2,3/010/3,4.5/110/3,6/001/4}{
  \node[font=\scriptsize] at (\x,2.2) {\bits};
  \node at (\x,.64) {$\rank$};}
 \foreach \x in {0,1.5,3,4.5} \draw[flow] (\x+.23,1.56)--++(1,0);
 \foreach \x in {0,1.5,3} \fill[Ocean] (\x,1.56) circle (3pt);
 \draw[Pine,very thick] (4.5,1.56) circle (3.5pt);
 \fill[Ember] (6,1.7)--(6.14,1.56)--(6,1.42)--(5.86,1.56)--cycle;
 \node[anchor=west] at (6.45,.64) {rank};
 \node[Ember,anchor=west] at (6.45,1.56) {stop};
 \node[Pine] at (4.5,-.07) {keep $1-u z_{110}$ intact};
\end{scope}
\end{tikzpicture}
\captionof{figure}{The three blue points span the shaded face
affinely. At the open circle the rank stays three, so the branch
keeps the whole factor. Selecting the orange diamond raises the
rank to four. The stopped term is bounded by \(u^4\) times the
product at the four filled points, regardless of the unread factors.}
\label{fig:rank-stop}
\end{plate}

\begin{proof}
Fix an order and scan the factors. The current subspace \(P\) is
the span of the lifts selected so far. Start with \(P=0\).
At a vertex whose lift is outside \(P\), split the factor into
the two terms \(1\) and \(-u z_a\). Only the second branch selects
\(a\) and enlarges \(P\). When \(e_a\in P\), retain \(1-u z_a\)
intact. Stop a branch as soon as \(\dim P=r\), leaving its unread
factors intact as well.

On a stopped branch, the selected set \(J\) consists of exactly
\(r\) independent lifts. It determines the branch uniquely, since
each split before stopping selects the current vertex precisely if
it belongs to \(J\). All intact factors have magnitude at most one.
The branch thus contributes at most \(u^r z_J\) in absolute value.
For \(r=0\) this applies immediately with the empty set.

On a branch that reaches the end below rank \(r\), expand the retained
factors. Each retained lift was already in the span at its turn, so
including it changes no later span. In particular every resulting
monomial has rank below \(r\). Conversely, to obtain any specified
\(J\) of rank below \(r\), choose according to membership in \(J\)
at every split and then in the retained factors. The running span
stays inside the span of \(J\), so this branch cannot stop early.
This recovers each required monomial exactly once. Summing the
absolute bounds for the stopped branches proves~\eqref{eq:rank-stop}.
\end{proof}

\subsection{Comparing avoidance with a signed cube average}\label{sec:rank-compare}

Recall that \(Z_a=H(\phi a)\), \(s=|A|\), and \(\phi\) is uniform
over all affine maps, including those with nontrivial kernel in the
linear part. Write
\[
 M_J=\mathbb E_\phi[W(\phi)Z_J],\qquad
 P_J=\mathbb E_\phi Z_J,\qquad
 Z_J=\prod_{a\in J}Z_a.
\]
The moment estimate~\eqref{eq:low-moments} bounds
\(\lvert M_J-2^{|J|}P_J\rvert\) by \(E_r\) for rank at most \(r\).
In particular it covers \(J=\varnothing\), where \(M_\varnothing
=\mathbb E W\). We will use only \(W\ge0\) and the moment estimates,
without normalizing \(W\).

\begin{proposition}[Positive weighted avoidance]\label{prop:rank-avoid}
Under~\eqref{eq:low-moments} and the preceding count of sets of rank
at most \(r\), if \(1\le r\le s\) and \(64\alpha s\le r\), then
\[
 \mathbb E_\phi\!\left[W(\phi)\prod_{a\in A}(1-Z_a)\right]>0 .
\]
\end{proposition}
\begin{proof}
Let \(\mathcal L\) consist of all subsets of rank below \(r\), and
let \(\mathcal B\) consist of sets with \(|J|=\operatorname{rk}J=r\).
For \(J\in\mathcal B\), the lifted vectors extend to a basis of
\(\mathbb F_2\times A\). A uniform affine map is the restriction of a
uniform linear map on this space to the slice \((1,a)\). The images
of a basis can be prescribed arbitrarily, each prescription defining
one linear map. Hence the \(r\) images in question are independent
and uniform, so \(P_J=\alpha^r\). In particular
\[
 M_J\le (2\alpha)^r+E_r\qquad(J\in\mathcal B).
\]

Denote the weighted average in the proposition by \(U\) and put
\(V=\mathbb E_\phi\prod_{a\in A}(1-2Z_a)\). Apply
Lemma~\ref{lem:rank-stop} pointwise with \(u=1\), multiply by the
nonnegative weight and average. Apply it again with \(u=2\) and
weight one. We obtain
\[
\begin{aligned}
 \left|U-\sum_{J\in\mathcal L}(-1)^{|J|}M_J\right|
     &\le |\mathcal B|\bigl((2\alpha)^r+E_r\bigr),\\
 \left|V-\sum_{J\in\mathcal L}(-2)^{|J|}P_J\right|
     &\le |\mathcal B|(2\alpha)^r .
\end{aligned}
\]
The factor two in the signed product is essential. It absorbs
\(2^{|J|}\) from the moment comparison, even when the cardinality
of a dependent set far exceeds its rank. The two sums therefore
differ by at most \(|\mathcal L|E_r\). The families are disjoint,
their union has rank at most \(r\) member by member, and
\(|\mathcal B|\le\binom{s}{r}\). With \(N=2^r\) the preceding
count gives
\begin{equation}\label{eq:rank-compare}
 |U-V|\le 2^{2N}E_r + 2\binom{s}{r}(2\alpha)^r .
\end{equation}
This is the specialization of \texttt{Kashin.Truncate.compare}
in \texttt{Kashin/Compare.lean}.

We now check that both errors together are strictly smaller than
the cube lower bound. Since \(E_r=2^N(1+N)2^{-8N}\),
\[
 2^{2N}E_r=(1+N)2^{-5N}\le2^{-4N}\le2^{-r-1},
\]
where \(1+N\le2^N\) and \(r+1\le2^r\). For the other term,
\[
 \binom{s}{r}(2\alpha)^r
 \le 16^{-r}\frac{(32\alpha s)^r}{r!}
 \le 16^{-r}\exp(32\alpha s)
 \le 16^{-r}\exp(r/2)\le8^{-r}.
\]
Here the exponential series dominates any one of its nonnegative
terms and \(\exp(1/2)\le\sum_{j\ge0}2^{-j}=2\).
Also \(\alpha\le1/64\), so
\((1-2\alpha)(1+4\alpha)\ge1\). Using
\(\exp(4\alpha)\ge1+4\alpha\) now gives
\[
 2\cdot8^{-r}+2^{-r-1}\le2^{-r}
 <\exp(-r/16)\le\exp(-4\alpha s)\le(1-2\alpha)^s .
\]
The strict step uses \(\exp(-1/16)\ge15/16>1/2\) and \(r\ge1\).
By the cube inequality \(V\ge(1-2\alpha)^s\). Consequently
\(U\ge V-|U-V|>0\).
\end{proof}

\leanlabel{Kashin/RankRemainder.lean \quad The strict comparison}
\begin{Verbatim}
theorem rank_remainder (s r : ℕ) (α : ℝ) (hr : 1 ≤ r) (hrs : r ≤ s)
    (ha : 0 ≤ α) (hc : 64*α*s ≤ r) :
    2*(s.choose r:ℝ)*(2*α)^r + 1/(2:ℝ)^(r+1) < (1-2*α)^s := by
\end{Verbatim}
The theorem \texttt{WalshRandom.chance\_pos} in
\texttt{Kashin/Holes.lean} combines this comparison with the
low-rank estimates and the cube inequality for the chosen weight.

\subsection{From weighted avoidance to the original mask}

\begin{proof}[Proof of Theorem~\ref{thm:survival}]
For fixed $k$ under independent signs, impose the two good events
of Section~\ref{sec:low-ranks}. Because $k\ge2r$, the condition
$r\le s$ of Proposition~\ref{prop:rank-avoid} holds.
Its positive average contains a positive summand. In that summand
the first components are distinct, every image point belongs to $S$,
and no image point belongs to $H$. The image is an affine $k$-flat.
A union bound over the at most $6r+1$ choices of $k$ proves the
independent assertion. Identifying $G$ with its two coordinate blocks
preserves the uniform distribution and all affine maps.

For the uniform half use monotonicity of the \emph{conclusion}.
If $S$ is enlarged to $S'$ and $H'\subseteq S'$ is admissible,
the flat for $H'\cap S$ inside $S$ still avoids $H'$.
Thus failure is a decreasing event. In a uniformly random ordering
of $G$, the initial $j$ points form a uniform $j$-set. The failure
probability at size $j$ is therefore nonincreasing in $j$.
Under independent signs at least half the probability is on sizes
$j\le n/2$, by symmetry. Averaging over these sizes shows that
failure at size $n/2$ has probability at most twice the independent
failure probability. In Lean the same monotonicity is proved by
counting adjacent pairs of nested sets of successive sizes.
\end{proof}

\needspace{9\baselineskip}
\leanlabel{Kashin/Resilience.lean \quad Transferring the full conclusion}
\begin{Verbatim}
theorem protect_half (hd : finrank K X = d) (h : 1 ≤ d) (r : ℕ) :
    probability (balanced X (2^d/2)) (fun σ => ¬Protect d r σ) ≤ 2*shieldError r := by
\end{Verbatim}
Here \texttt{shieldError} is $2(6r+1)2^{-2^r}$.

\subsection{Choosing the dimension after learning the budget}
\begin{proof}[Proof of Theorem~\ref{thm:edits}]
Intersect the event of Theorem~\ref{thm:survival} with that of
Theorem~\ref{thm:walsh-upper}. Their failure probabilities sum to at
most the bound in Theorem~\ref{thm:edits} under either law.
The upper bound in~\eqref{eq:worst} follows by squaring
$1/(\sqrt2\,\kappa_h)$. Keeping $\sigma$ itself gives the upper
bound in~\eqref{eq:best}.

\key{Every edited mask.} Fix $h$ and $\zeta\in\mathcal B_h(\sigma)$.
If $L_h=d$, Theorem~\ref{thm:walsh-any} supplies a monochromatic flat
of size strictly larger than $d/4$ in $\zeta$ itself. Otherwise take
$k=\lfloor\log_2 L_h\rfloor$, so $L_h/2<2^k\le L_h$.
Since $L_h>d\ge2^{4r}$ the lower constraint on $k$ holds. Also
\[
 L_h\le rd/64<2^r2^{4(r+1)}\le2^{6r},\qquad
 64\cdot2^k\le rd,\qquad 64h\,2^k\le rn .
\]
Delete from $S$ the at most $h$ points that have changed to minus.
Theorem~\ref{thm:survival} leaves an all-plus flat of size $2^k$.
In either case a monochromatic flat of size $s>L_h/4$ remains.
Lemma~\ref{lem:walsh-tone} gives $K_*^2\ge s/4>L_h/16$.

\key{Some edited mask.} For $h\le rd$, take $\zeta=\sigma$.
Since $L_0\ge\lfloor rd/64\rfloor$, the preceding argument at $h=0$
gives an integer $s$ with $4s>\lfloor rd/64\rfloor$.
Then $512s>2rd\ge rd+h$. If $h>rd$ instead, fix a linear
subspace of size $s=2^{\lfloor\log_2 h\rfloor}$ and change all its
minus signs to plus. This uses at most $s\le h$ edits and gives
$512s>rd+h$ as well. The same localized test now gives
$K_*^2>(rd+h)/2048$.
All choices were made inside the same mask event.
\end{proof}

\needspace{9\baselineskip}
\leanlabel{Kashin/EditedFlats.lean \quad One theorem for each sampling law}
\begin{Verbatim}
theorem resilience_all (hd : finrank F X = d) (hr : ScaleRange d r) :
    probability (allMasks X) (fun σ => ¬Resilient d r σ) ≤
      shieldError r + 1/(2:ℝ)^(2*d+4) := by

theorem resilience_half (hd : finrank F X = d) (hr : ScaleRange d r) :
    probability (balanced X (2^d/2)) (fun σ => ¬Resilient d r σ) ≤
      2*shieldError r + 1/(2:ℝ)^(d+3) := by
\end{Verbatim}

The failure bounds tend to zero. In \texttt{Kashin/EditLimit.lean}
this is proved for both laws with $r=\lfloor(\log_2 d)/4\rfloor$.
The order comparisons follow since $r\asymp\log d$ and taking the
maximum with $d$ absorbs the integer roundings. For $\alpha_*=\mu^2$
one has $K_*^2\le1/\alpha_*\le4K_*^2$, so the same two inequalities
hold for $1/\alpha_*$ with the upper constants multiplied by four.
This is \texttt{Resilient.max\_extrema} in \texttt{Kashin/EditMax.lean}.

The surviving flat also supplies the strict trajectory of
Proposition~\ref{prop:walsh-slow}, by modulation in the translated case.
In particular at $h=0$ the worst number of steps of the prescribed
schedule for relative norm error $0<\varepsilon\le1/2$ has order
$d\log d\,\log(1/\varepsilon)$ with high probability.
The upper bound follows from Section~\ref{sec:walsh-together}.
For the lower bound the same input works for every order of the steps.
\section{What does a quadratic mask cost?}\label{sec:quadratic}

Return to the four frequencies of Figure~\ref{fig:walsh-four}.
Write $\xi=(a,b,c,e)\in\mathbb F_2^4$ and take
$q(\xi)=ac+be+a$ with signs $\sigma_\xi=(-1)^{q(\xi)}$.
On the subspace $U=\{c=e=0\}$ the phase is $a$. Its signs are mixed,
yet multiplying by them only translates the localized test by one bit.
Both coordinate systems still see a signal on four sites.

\begin{plate}
\begin{tikzpicture}[x=.65cm,y=.65cm]
\foreach \dx/\name in {0/{Signs on $U$},8.6/{Sites of $z$},17.2/{Sites of $Pz$}}{
\begin{scope}[shift={(\dx,0)}]
\node[tag] at (1.5,1.37) {\name};
\foreach \j/\bits in {0/00,1/10,2/01,3/11}{
\node[font=\scriptsize] at (\j,.71) {\bits};
\node[font=\scriptsize] at (-.89,-\j) {\bits};
\foreach \k in {0,...,3}{\draw[guide] (\j-.48,-\k-.48) rectangle ++(.96,.96);}}
\end{scope}}
\foreach \j in {0,2}{
\fill[Ocean!13] (\j-.45,-.45) rectangle ++(.9,.9);
\node[Ocean] at (\j,0) {$+$};
\fill[Ember!14] (\j+.55,-.45) rectangle ++(.9,.9);
\node[Ember] at (\j+1,0) {$-$};}
\foreach \j in {0,...,3}{
\fill[Pine!14] (8.15,-\j-.45) rectangle ++(.9,.9);
\node[Pine] at (8.6,-\j) {$1$};
\fill[Pine!14] (17.75,-\j-.45) rectangle ++(.9,.9);
\node[Pine] at (18.2,-\j) {$1$};}
\draw[Ocean,thick] (-.48,-.48) rectangle (3.48,.48);
\draw[Pine,thick] (8.12,-3.48) rectangle (9.08,.48);
\draw[Pine,thick] (17.72,-3.48) rectangle (18.68,.48);
\node[align=center,Slate] at (5.72,-1.5) {synthesize\\$\mathbf1_U$};
\draw[flow] (12.6,-1.5)--(15.35,-1.5) node[midway,above] {$P$};
\node[below] at (1.5,-3.62) {$q|_U=a$};
\node[below] at (10.1,-3.62) {$U^\perp$};
\node[below] at (18.7,-3.62) {$1000+U^\perp$};
\end{tikzpicture}
\captionof{figure}{Columns index the first two bits and rows the last two.
Only the top row of the mask matters for $z=F^{\mathsf T}\mathbf1_U$.
The two negative signs move the column of ones from $00$ to $10$.
Thus $f(z)=g(z)=1$ and $\|z\|=2$.}
\label{fig:quadratic-shift}
\end{plate}

For a general binary frequency space $X$ of dimension $d$ put $n=2^d$.
Call $q:X\to\mathbb F_2$ quadratic if its polar form
\[
 L(x,y)=q(x+y)+q(x)+q(y)+q(0)
\]
is bilinear. This includes affine functions. The rank is that of
$x\mapsto L(x,\cdot)$ from $X$ to $X^*$. Write $P=F^{\mathsf T}D_\sigma F$
with just the signs of $q$. Multiplying them by an arbitrary additional
mask need not preserve the hypothesis.

\begin{theorem}[Quadratic signs]\label{thm:quadratic}
The rank of $L$ is even. Write it as $2r$ and put $s=2^{d-r}$. Then
\[
 \mu=\frac1{\sqrt s},\qquad \tau=\frac2{\sqrt s},\qquad
 K_*=\frac{\sqrt s}{2}\ge\frac{n^{1/4}}2 .
\]
If $s>2$, one unit input gives $\|x_t\|=(1-2/s)^t$ for every order of
sign steps, with no zero coordinates in either basis.
\end{theorem}
\needspace{7\baselineskip}
\leanlabel{Kashin/DualQuadratic.lean \quad Exact threshold, including equality}
\begin{Verbatim}
theorem quadratic_kashin (h : Polar mask L) {r : ℕ}
    (hr : finrank F (LinearMap.range L) = 2*r) :
    Decomposes (A V) (B mask) K ↔ Real.sqrt (2 ^ (finrank F V - r)) / 2 ≤ K := by
\end{Verbatim}
In Lean, \texttt{V} is $X$ and \texttt{F} is the two-element field.
The predicate \texttt{Polar} says
$\sigma_{x+y}\sigma_0=\sigma_x\sigma_y(-1)^{L(x,y)}$.
For the example above $L$ pairs the first bit with the third and the
second with the fourth. All four directions contribute to its rank, so
$s=4$, $K_*=1$ and each step halves the norm on the slow input.

\subsection{How rank bounds the concentration of a signal}

Let $R=\ker L$ be the radical, the set of $h$ for which $L(h,x)=0$
for every $x$. Temporarily put $S=\sqrt{n|R|}$, without assuming the rank
is even.
\begin{lemma}[Product of the two masses]\label{lem:quadratic-product}
For every real signal $z$ we have $\|z\|^2\le S f(z)g(z)$.
\end{lemma}
\begin{proof}
We first bound the entries of $P$. The spectrum used here is
classical, see \cite[Proposition 55, p.~194]{quadratic-carlet}. We give the
short computation to keep track of the normalizing factor.

For $\ell\in X^*$ write $W(\ell)=\sum_x(-1)^{q(x)+\ell(x)}$, so
$P_{uv}=W(u+v)/n$. In the square of the sum, group the two indices as
$x$ and $x+h$. Their phase difference is linear in $x$ up to a constant.
Hence
\[
 W(\ell)^2=\sum_{h\in X}(-1)^{q(h)+q(0)+\ell(h)}
                 \sum_{x\in X}(-1)^{L(h,x)}
          =n\sum_{h\in R}(-1)^{q(h)+q(0)+\ell(h)}.
\]
For $h\notin R$, translation by any $y$ with $L(h,y)=1$ cancels the inner
sum. On $R$ the remaining exponent is linear, so the last sum is either
zero or $|R|$. In particular $|P_{uv}|\le S/n$.

\begin{plate}
\begin{tikzpicture}[x=.67cm,y=.67cm]
\foreach \dx/\name in {0/{$q=0$},8/{$q=ac+a$},16/{$q=ac+be+a$}}{
\begin{scope}[shift={(\dx,0)}]
\node[tag] at (1.5,1.1) {\name};
\foreach \j in {0,...,3}{\foreach \i in {0,...,3}{
\draw[guide] (\j-.47,-\i-.47) rectangle ++(.94,.94);}}
\end{scope}}
\fill[Pine!16] (-.44,-.44) rectangle (.44,.44);
\node[Pine] at (0,0) {$1$};
\foreach \i in {0,1}{\foreach \j in {0,1}{
\fill[Pine!16] (8+\j-.44,-\i-.44) rectangle ++(.88,.88);
\node[Pine] at (8+\j,-\i) {$\frac12$};}}
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
\fill[Pine!16] (16+\j-.44,-\i-.44) rectangle ++(.88,.88);
\node[Pine] at (16+\j,-\i) {$\frac14$};}}
\foreach \dx/\rankval/\sval in {0/0/16,8/2/8,16/4/4}{
\node[below] at (\dx+1.5,-3.62) {rank $\rankval$, $S=\sval$};}
\draw[flow] (4,-1.5)--(6.9,-1.5);
\draw[flow] (12,-1.5)--(14.9,-1.5);
\end{tikzpicture}
\captionof{figure}{Absolute entries in column zero of $P$ for three masks
on the same sixteen sites. Each additional independent pair of bits halves
the nonzero magnitude and quadruples the number of nonzeros. The last
matrix has flat columns, yet the test in
Figure~\ref{fig:quadratic-shift} is concentrated in both bases.}
\label{fig:quadratic-spectrum}
\end{plate}

The multiplicative numerical-sparsity inequality
\cite[Theorem 2, (5)]{quadratic-blm} gives the needed product bound.
Here it follows immediately by expanding one factor of $Pz$:
\[
 \|z\|^2=\|Pz\|^2
 \le\|Pz\|_\infty\|Pz\|_1
 \le\frac{S}{n}\|z\|_1\|Pz\|_1=S f(z)g(z).
\]
\end{proof}
\needspace{7\baselineskip}
\leanlabel{Kashin/DualGauss.lean \quad The signal is stored in frequency coordinates}
\begin{Verbatim}
theorem Polar.uncertainty (h : Polar mask L) (x : Space V) :
    ‖x‖^2 ≤ flatSize L * mass (A V) x * mass (B mask) x := by
\end{Verbatim}
Here \texttt{flatSize L} is $S$. For unit $z$ the geometric mean
$\sqrt{f(z)g(z)}$ is at least $1/\sqrt S$. The maximum and the arithmetic
mean both dominate it, giving $\mu\ge1/\sqrt S$ and $\tau\ge2/\sqrt S$.
To attain both bounds, we need equal masses and equality in
Lemma~\ref{lem:quadratic-product}.

\subsection{Where equality and the slow input come from}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
We want the signs to act as a single translation on a large collection
of waves. On a subspace $U$ this happens when $q|_U$ is affine, equivalently
when $L$ vanishes on $U\times U$. Such a subspace is called totally
isotropic. Choose one maximal under inclusion. It contains $R$ because
any missing radical vector could be adjoined. Consider the restriction map
\[
 T:X\longrightarrow U^*,\qquad Tx=L(x,\cdot)|_U.
\]
Its kernel contains $U$. Conversely a vector of the kernel can be adjoined
to $U$ while preserving isotropy, since $L$ is symmetric and $L(x,x)=0$.
Maximality therefore gives $\ker T=U$. Every $Tx$ vanishes on $R$, so
$\operatorname{rank}T\le\dim U-\dim R$. Rank-nullity gives
\[
 d-\dim U\le\dim U-\dim R,\qquad |U|\ge\sqrt{n|R|}=S .
\]

Extend $q|_U+q(0)$ to a linear functional $\ell$ on $X$ by extending a
basis. On signals with spectrum in $U$, multiplication by the mask is
therefore translation by $\ell$ in physical coordinates, followed by the
common sign $\sigma_0$. In particular $z=F^{\mathsf T}\mathbf1_U$ has
$\|z\|^2=|U|$ and $f(z)=g(z)=1$ by the computation in
Lemma~\ref{lem:walsh-tone}. The product bound forces $|U|\le S$.
Thus $|U|=S$, and the normalized $z$ attains both radii.
The equality $2\dim U=d+\dim R$ makes
$\operatorname{rank}L=2(d-\dim U)$ even. Consequently $S=s=2^{d-r}$,
and Proposition~\ref{prop:dual} gives $K_*=\sqrt s/2$.
The lower bound follows from $|R|\ge1$.

For the trajectory, multiply the entire mask by $(-1)^{\ell(\xi)}$.
It becomes constant on $U$, so Proposition~\ref{prop:walsh-slow} applies.
Undoing this change just permutes the coordinates of the second basis,
even on signals with spectrum outside $U$. Coordinate permutations preserve
the mean absolute value and permute all admissible sign choices. They
therefore leave the set of possible residual updates unchanged.
\end{proof}

\needspace{7\baselineskip}
\leanlabel{Kashin/QuadraticSlow.lean \quad A common input for every schedule}
\begin{Verbatim}
theorem quadratic_trajectory (h : Polar σ L) {r : ℕ}
    (hr : finrank F (LinearMap.range L) = 2*r)
    (hs : 2 < (2:ℝ) ^ (finrank F X - r)) :
    Slow σ (2 ^ (finrank F X - r)) := by
\end{Verbatim}

\begin{plate}
\begin{tikzpicture}[x=.71cm,y=.59cm]
\foreach \dx/\m/\a/\b/\lab in
 {0/1.50/3/-1/{$x_0$},7.6/.75/1.5/.5/{$x_1$},15.2/.375/.75/-.25/{$x_2$}}{
\begin{scope}[shift={(\dx,0)}]
\draw[guide] (-.5,0)--(4.3,0);
\node[anchor=west,tag] at (-.53,3.7) {\lab};
\draw[fill=Pine!23,draw=Pine,thick] (-.32,0) rectangle (.32,\a);
\foreach \j in {1,2,3}{\draw[fill=Ocean!16,draw=Ocean,thick]
  (\j-.32,0) rectangle (\j+.32,\b);}
\draw[Ember,dashed,thick] (-.48,\m)--(3.62,\m);
\node[anchor=west,Ember] at (3.64,\m) {\footnotesize $\m$};
\end{scope}}
\draw[flow] (4.5,2.5)--(6.65,2.5);
\draw[flow] (12.1,2.5)--(14.25,2.5);
\end{tikzpicture}
\captionof{figure}{The four coset values for the quadratic mask in Section~\ref{sec:quadratic}, before
unit normalization. Subtract each dashed level in the coordinate's own
sign. The backgrounds $-1,1/2,-1/4$ alternate, and all magnitudes halve.
Using the second basis only permutes the bars before and after the step.}
\label{fig:quadratic-slow}
\end{plate}

\section{What the two bounds decide}\label{sec:conclusion}
For a Walsh pair $[I\ P_\sigma]$ in dimension $n=2^d$, a random mask
typically costs $\Theta(\sqrt{d\log d})$ in the uniform Kashin constant.
This order without changes follows from earlier flat and sampling
estimates. The more demanding choice is to let someone see every sign
and then try to improve the mask. Even the best $O(n/d)$ changes leave
the same order with high probability. The proof uses a single event
on which joint hits are controlled for every deletion set. Its
inclusion--exclusion argument stops at the rank of the selected
vertices, precisely where their images can still be counted independently.

Increasing the cost is easier. Recoloring one flat suffices. For every
budget $h$ the largest achievable squared constant has order
$d\log d+h$. Beyond the $n/d$ scale the bounds here for the minimum
can differ. In particular we obtain only
\[
 c\sqrt d\ \le\ \min_{\sigma} K_*(P_\sigma)\
 \le\ C\sqrt{d\log d}
\]
for unrestricted choice of the Walsh partition. The same two bounds
hold if one restricts the minimum to balanced partitions.
The exact quadratic formula of Theorem~\ref{thm:quadratic} rules out
a quadratic mask achieving the random order for large $d$.

For any orthogonal pair, repeating two sign steps in each basis gives
absolutely convergent factors with normalized amplitude at most
$3K_*\|x\|$. There is no constant bound relative to the best
decomposition of the given $x$, even when the sign choices are unique.
The sharp leading exponents for squared residual per block are
$2\tau^2/H^2$ and $8\mu^2/H^2$ in their respective small-radius
limits. These constants are for a pair chosen along with the example.
The Walsh result determines an order of convergence for random masks.
It does not identify these leading constants for the Walsh basis.
All amplitudes and residuals here concern real arithmetic before
rounding either factor.

\needspace{12\baselineskip}
\subsection{Formal statements and reproducibility}
The accompanying Lean project uses Lean 4.37.1 and Mathlib at
\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{revision \texttt{58f6e1abecd1}}.
The full identifier is pinned in the project file.
In the source archive enter \texttt{anc/}, which contains
\texttt{lean-toolchain} and \texttt{lakefile.toml}. With Lean's
toolchain manager and Git installed, run
\begin{Verbatim}
lake update
lake exe cache get
lake build
lake env lean Kashin/Audit.lean
\end{Verbatim}
The standalone proof archive starts in this same directory.
The last command prints axiom dependencies. The checked results use
only propositional extensionality, classical choice and quotient
soundness. To reproduce the typeset article, run
\texttt{latexmk -pdf main.tex} at the top of the full source archive.
All drawings are included as vector instructions.

\begin{center}
\small
\begin{tabular}{@{}p{.42\linewidth}p{.53\linewidth}@{}}
\toprule
Question & Entry points under \texttt{Kashin/}\\
\midrule
Exact amplitude and one block & \texttt{Dual}, \texttt{StepPair}, \texttt{StepBlock}, \texttt{StepAmplitude}\\
The two limiting factors and reversal & \texttt{Limit}, \texttt{LimitReverse}\\
All switches and sharp exponents & \texttt{Rate}, \texttt{WindowRepeatExp}, \texttt{PeakSharp}\\
Pointwise comparison & \texttt{PointNoTies}\\
Flats, slow inputs and two mask laws & \texttt{AffineSlow}, \texttt{MaskProbability}, \texttt{Sharp}\\
Prediction under adaptive edits & \texttt{HitBound}, \texttt{RobustUpper}\\
Low ranks and surviving flats & \texttt{TransportMean}, \texttt{Compare}, \texttt{Holes}, \texttt{Resilience}\\
Extrema and their probabilities & \texttt{EditedFlats}, \texttt{EditLimit}, \texttt{EditMax}\\
Quadratic masks & \texttt{DualQuadratic}, \texttt{QuadraticSlow}\\
\bottomrule
\end{tabular}
\end{center}

\key{Scope of verification.}
The code proves the finite inequalities and limit statements identified
in the text. For example, the orders in Section~\ref{sec:results}
are expressed through the explicit finite bounds and convergence
of the failure probabilities. The decimal approximations, comparisons
with prior work and explanatory pictures are human-readable parts of
the article. Source comparisons concern the cited versions and do not
establish absence of other predecessors.

\key{Responsibility and process.}
Ivan Litvak initiated the research and supplied the computing resources.
Codex generated and refined the mathematical constructions and proofs,
checked the cited texts, wrote and ran the Lean development, and
produced the exposition, diagrams and typesetting.
The usage figures in the abstract measure a subset of proof work,
including concurrently executed tasks. They exclude the main writing
session and the exploratory work that led to the results.
Ivan Litvak is the responsible submitting contributor. There has
been no human mathematical review.

\end{document}